\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=black,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}

\newtheorem{cor}[thm]{Corollary}

\newtheorem{question}[thm]{Question}

\newtheorem{introthm}{Theorem}

\theoremstyle{remark}

\title{Continuous families of complex Hadamard matrices}
\author{Banica and Astra}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We study the complex Hadamard matrices over $C(X)$, with $X$ being a compact space. For a Di\c t\u a product of two Fourier matrices, let $G_E$ be the quantum group generated by the fibers with parameter in $E$. We determine $G_W$ for every connected parameter subtorus $W$. On a translate $E=Q_0W$, a fiber satisfies $G_Q=G_E$ exactly when its projection to each moving rational Fourier component has infinite order. We compute intersections of these groups, their finite specializations at roots of unity and the limiting Jones moments as the phase order and tensor degree grow together. For general Hadamard factors we determine the orbitals and give equations for the common fixed spaces in each tensor degree. We also study mixed partition functions, wildness on the Karlsson circles, fluxes, glow, deformations and the thermodynamics of measured families.
\end{abstract}
\begingroup
\color{magenta}\hypersetup{linkcolor=magenta}
\setlength{\parskip}{0pt}\addtolength{\baselineskip}{1pt}
\renewcommand{\addvspace}[1]{}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

A complex Hadamard matrix of order $N$ is a square matrix $H=(h_{ij})$ whose entries are phases and whose rows are pairwise orthogonal. With $\mathbb T=\{z\in\mathbb C:|z|=1\}$, these conditions read
\[
 h_{ij}\in\mathbb T,\qquad HH^*=NI_N.
\]
The Fourier matrix of a finite cyclic group is an example in every order. Put $w=e^{2\pi i/N}$ and number its rows and columns from $0$ to $N-1$. Then
\[
 F_N=(w^{ij})_{i,j=0}^{N-1},\qquad
 \sum_{j=0}^{N-1}w^{ij}\overline{w^{kj}}=N\delta_{ik}.
\]
Here the entrywise quotient of rows $i$ and $k$ is again a row of $F_N$, namely row $i-k$ modulo $N$. For an arbitrary Hadamard matrix the quotients need no longer be rows of the matrix. Their mutual positions give invariants going back to the spin model construction of Jones \cite{jo1}. The associated subfactor has Jones index $N$ \cite{jindex}, and its higher relative commutants form the spaces of its planar algebra \cite{jplanar}.

To see what an invariant must respect, recall that one may permute the rows and columns of $H$ and multiply each of them by a phase. These operations define equivalence of Hadamard matrices. They allow us to make the first row and column equal to $1$, a choice called dephasing. The simplest expressions in the entries on which all the phases cancel are the products around a rectangle,
\[
 \phi_{ik;jl}=h_{ij}\bar h_{kj}h_{kl}\bar h_{il}.
\]
The set of these phases is Haagerup's invariant \cite{haag}. A permutation simply relabels the rectangles. For $F_N$ we have $\phi_{ik;jl}=w^{(i-k)(j-l)}$. For a matrix depending continuously on a parameter, each rectangle gives a continuous phase function. We can now compare its values at different parameters while following the same rows and columns.

In order $4$, the catalogue of Tadej and \.Zyczkowski \cite{tz} gives the following one-parameter family up to equivalence,
\[
 F_4^q=\begin{pmatrix}
 1&1&1&1\\1&-1&1&-1\\1&q&-1&-q\\1&-q&-1&q
 \end{pmatrix},\qquad |q|=1.
\]
We have $F_4^q(F_4^q)^*=4I_4$. At $q=1$ we obtain the Walsh matrix, and at $q=i$ the cyclic Fourier matrix, up to permutations. Taking $q$ to be the coordinate on $\mathbb T$ gives a single matrix over $C(\mathbb T)$. More generally a continuous function $q:X\to\mathbb T$ gives a family $x\to F_4^{q(x)}$ on $X$.

Throughout, $X$ is a compact space. A complex Hadamard matrix of order $N$ over $C(X)$ is a matrix $H$ satisfying
\[
 H=(H_{ij})\in M_N(C(X)),\qquad |H_{ij}|=1,\qquad HH^*=NI_N .
\]
We write $H_N^x=(h_{ij}^x)$ for its value at $x$. In names such as $F_8^{ab}$ the subscript gives the size and the superscript lists the parameters.

To compare $H$ and $K$ on $X$, we allow a fixed pair of permutations $\sigma,\tau\in S_N$ and continuous phases $\alpha_i,\beta_j:X\to\mathbb T$. Family equivalence means that
\[
 k_{ij}^x=\alpha_i(x)\beta_j(x)h_{\sigma(i)\tau(j)}^x
 \qquad (x\in X,\ 1\leq i,j\leq N).
\]
The distinction between family and fiber equivalence is visible on the interval $[-1,1]$. At every $t$ we have $F_4^{e^{it}}\sim F_4^{e^{i|t|}}$, since $F_4^q\sim F_4^{\bar q}$. To conjugate the parameter, order the rows as $3,4,1,2$ and dephase the columns. Nevertheless the 2 paths are inequivalent. On the second path every rectangle phase has the same value at $-t$ and $t$. On the first path, $\phi_{31;21}(t)=e^{it}$ distinguishes these 2 points for $0<t\leq1$.

To remove the dependence on the labeling, let $\Gamma$ be a bipartite multigraph. Give each edge $e$ a sign $\epsilon_e=\pm1$ and a parameter $x_e$ among $x_1,\ldots,x_s$. With $i_e,j_e$ the labels at the ends of $e$, put
\[
 S_\Gamma(H;x_1,\ldots,x_s)=
 \sum_{\text{vertex labelings}}\prod_{e\in E(\Gamma)}
       (h_{i_e j_e}^{x_e})^{\epsilon_e}.
\]
We call $\Gamma$ balanced if at each vertex the signs of each color sum to zero. The phases then cancel, and the sum over labels removes the permutations \cite{spin}.

\begin{introthm}
For two families $H,K$ of the same order on $X$ we have
\[
 H\sim K\quad\Longleftrightarrow\quad
 S_\Gamma(H;x_1,\ldots,x_s)=S_\Gamma(K;x_1,\ldots,x_s)
\]
for every balanced $\Gamma$ and every choice of parameters. On a connected real analytic manifold, real analytic families satisfying $H_N^x\sim K_N^x$ at every $x$ are equivalent as families.
\end{introthm}

To associate a quantum group to $H$, fix $x\in X$ and a row $j$ of $H_N^x$. Divide each row $i$ entry by entry by row $j$. This multiplies column $r$ by the phase $\bar h_{jr}^x$, preserving orthogonality. After normalization the resulting rows form an orthonormal basis of $\mathbb C^N$. Its vectors and the projections onto their lines are
\[
 v_{ij}(x)=N^{-1/2}(h_{ir}^x\bar h_{jr}^x)_{r=1}^N,\qquad
 P_{ij}(x)=v_{ij}(x)v_{ij}(x)^* .
\]
With $i$ fixed and $j$ varying we also get a basis, since $v_{ij}(x)=\overline{v_{ji}(x)}$. Thus in each row and each column of $P=(P_{ij})$ the projections are mutually orthogonal and sum to $I_N$. Such a matrix is called a magic unitary. In Woronowicz's theory of compact matrix quantum groups \cite{woro}, the algebra of Wang's quantum permutation group $S_N^+$ \cite{wangfinite} is generated by the entries of a universal magic unitary $u$. Sending these generators to our projections gives a representation
\[
 \pi_H:C(S_N^+)\to M_N(C(X)),\qquad \pi_H(u_{ij})=P_{ij}.
\]
The Hopf image of $\pi_H$ is the algebra $C(G_H)$, where $G_H\subset S_N^+$ is the quantum group associated to $H$. We write $G_x$ for the group of the representation evaluated at $x$. A family of order $N$ is wild when $G_H=S_N^+$. For $k\geq1$ write $P_k(H)=\operatorname{Fix}(u^{\otimes k}|_{G_H})$ and $c_k(H)=\dim P_k(H)$. The fiber spaces and dimensions are given by
\[
 P_k(x)=\ker(I-T_k(x)),\qquad c_k(x)=\dim P_k(x),\qquad
 T_k(x)_{i,j}=N^{-1}Tr(P_{i_1j_1}(x)\ldots P_{i_kj_k}(x)).
\]

The group $G_H$ is generated by the $G_x$. Its fixed tensors are therefore the vectors common to all the spaces $P_k(x)$. Taken in all degrees $k$, these spaces of common tensors determine $G_H$ by Tannaka--Krein duality \cite{worotan}.

Our main example is the Di\c t\u a product with the formal parameters of \cite{formal}. Fix finite abelian groups $A,B$ of orders $m,n$ and their Fourier matrices $F_m^A,F_n^B$. The parameter matrix has $Q_{0b}=Q_{i0}=1$, leaving the torus $P=\mathbb T^{(m-1)(n-1)}$. Put
\[
 H_{mn}^Q=F_m^A\otimes_Q F_n^B,\qquad
 (H_{mn}^Q)_{ia,jb}=(F_m^A)_{ij}(F_n^B)_{ab}Q_{ib}.
\]
Write $G_E$ for the quantum group on a compact $E\subset P$, so $G_P$ is the group of the full family. Write $c_k(E)$ for the dimension of the space of tensors of degree $k$ fixed by $G_E$. For $F_4^q$ we have $m=n=2$ and $P=\mathbb T$. Take an auxiliary phase $z$ with Haar probability measure $dz$ on $\mathbb T$. The phase matrix and the Gram matrix of its rows are
\[
 Z=\begin{pmatrix}1&1\\1&z\end{pmatrix},\qquad
 ZZ^*=\begin{pmatrix}2&1+\bar z\\1+z&2\end{pmatrix}.
\]
For instance, the dimension in degree $2$ is the average
\[
 c_2(\mathbb T)=\frac14\int_{\mathbb T}Tr((ZZ^*)^2)\,dz
 =\frac14\int_{\mathbb T}(8+2|1+z|^2)\,dz=3,
\]
since $\int_{\mathbb T}z\,dz=0$. Here $Tr$ is the ordinary matrix trace.

For a connected subtorus $W\subset P$, start with each array $(Q_{i,-b})$ for $Q\in W$. Translate its row and column indices by all elements of $A\times B$ and dephase after each translation. The column reversal is the convention of Section 2. Under entrywise multiplication the resulting arrays generate a torus $\widetilde W$, a finite product of images of $W$. Its points $Z$ are $m\times n$ matrices with first row and column equal to $1$. For a winding circle we use a single phase $z$ and write
\[
 W=\{Q(z):z\in\mathbb T\},\qquad Q_{ib}(z)=z^{a_{ib}}.
\]
The integer exponents satisfy $a_{0b}=a_{i0}=0$ and are not all zero. Their greatest common divisor is the number of times the parametrization runs around $W$.

\begin{introthm}
Let $W,W'\subset P$ be connected subtori through $1$. Their quantum groups, with the given labeling, satisfy
\[
 G_W=G_{W'}\quad\Longleftrightarrow\quad\widetilde W=\widetilde{W'}.
\]
For every $k\geq1$ the dimension of the common fixed space is
\[
 c_k(W)=\frac1{mn}\int_{\widetilde W}Tr((ZZ^*)^k)\,dZ,
\]
where $dZ$ is Haar probability measure on $\widetilde W$. Every $W$ of positive dimension contains a winding circle with group $G_W$. More generally, for a compact $E\subset P$ and a point $Q_0\in E$ we have $G_E=G_{Q_0D}$, where $D=\overline{\langle QQ_0^{-1}:Q\in E\rangle}$. Thus the smallest closed coset containing $E$ gives the same quantum group as $E$.
\end{introthm}

On $F_4^q$ every root of unity gives a finite group and every other phase gives the full formal group. For several parameters the question is which combinations of phases should be tested. The arithmetic distinction recalls the specialization of the Drinfeld--Jimbo quantum groups \cite{drinfeld,jimbo} at roots of unity \cite{lus}.

Group the pairs $(\chi,\psi)\in\widehat A\times\widehat B$, $\chi,\psi\ne1$, into Galois orbits $O$. Fourier projection of the angles of $Q$, modulo their projected integral periods, gives $\pi_O(Q)\in P_O$ with $\dim P_O=|O|$. For $E=Q_0W$ put $S(W)=\{O:\pi_O(W)\ne\{1\}\}$. Write $P_O[\infty]$ for the torsion points of $P_O$. We write $\mathbb Z_N$ additively for the residues modulo $N$ and multiplicatively for the $N$-th roots of unity, identifying $j$ with $e^{2\pi i j/N}$. Thus $\mathbb T[\infty]=\bigcup_{N\geq1}\mathbb Z_N$ is the group of all roots of unity.

\begin{introthm}
On a translated subtorus $E=Q_0W$ we have, for $Q\in E$,
\[
 G_Q=G_E\quad\Longleftrightarrow\quad
 \pi_O(Q)\notin P_O[\infty]\quad\text{for every }O\in S(W).
\]
On a winding circle through $1$, every phase outside $\mathbb T[\infty]$ gives the group $G_W$ of the winding and every root of unity gives a finite group. On a translate one may independently prescribe a class $\xi_O\mathbb T[\infty]$ of exceptional phases for each moving $O$. For $|O|>1$ one may also prescribe the empty set.
\end{introthm}

For example, take $F_2\otimes_Q F_4$ with free parameter row $(1,z,\eta,1)$, where $\eta\notin\mathbb T[\infty]$. Then $G_Q=G_P$ exactly when $z/\eta\notin\mathbb T[\infty]$. In particular every root of unity for $z$ gives $G_P$. In the same product, take in turn the free rows $(1,z,1,z)$ and $(1,z,z,1)$, giving circles $C_1,C_2$. Their only common point is $1$, and yet
\[
 \langle G_{C_1},G_{C_2}\rangle=G_P,\qquad
 |G_{C_1}\cap G_{C_2}|=16,\qquad |G_1|=8.
\]
We have $G_{C_1},G_{C_2}\subsetneq G_P$.

For a winding through $1$, let $L$ be the free abelian group of exponents in its Gram integral. There is an integer $b\geq1$ such that at every root of order $h$ with $\gcd(h,b)=1$ this group becomes $L/hL$. The first extra Jones vector occurs at a degree linear in $h$. On the scale $k/h^2\to s>0$, the normalized $k$th moment tends to a lattice theta series. Section 6 identifies its quadratic form with a relative fourth glow moment.

Outside the Fourier products, consider Karlsson's chart $K_6^{uv}$ with $u=e^{ix}$, $v=e^{iy}$. Its center is $F_6$ and its axes are Fourier deformations. Write $K_r(t)$ for the restriction to $(x,y)=r(\cos t,\sin t)$.

\begin{introthm}
Let $0<r<\pi/2$. Every infinite set of angles on $K_r$ generates $S_6^+$. In each degree $k$ only finitely many angles have more fixed vectors than $S_6^+$. For all sufficiently small $r>0$ the second dimension is
\[
 c_2(K_r(t))=
 \begin{cases}
 4 & t\in(\pi/2)\mathbb Z,\\
 2 & t\notin(\pi/2)\mathbb Z .
 \end{cases}
\]
Thus in degree $2$ the exceptional angles are exactly the $4$ intersections with the Fourier axes.
\end{introthm}

The distinction from Di\c t\u a products already appears at $k=2$. In a common block labeling of sizes $m,n\geq2$, the 3 functions $1$, $\delta_{ih}\delta_{ac}$ and $\delta_{ih}$ on pairs $((i,a),(h,c))$ are independent fixed vectors. On the Karlsson circle, four profile entries account for the disappearance of the extra vectors off the axes. Analytic uniqueness then applies in higher degrees. For $N\geq4$ the fixed spaces of $S_N^+$ have dimensions $Cat_k=\binom{2k}{k}/(k+1)$, so wildness means $c_k=Cat_k$ at every degree. The first two tests are $c_2=2$ and $c_3=5$.

At order $8$ we use the regular classification of \cite{regular}. In a regular matrix each quotient of distinct rows splits into rotated cycles of roots of unity. The superscripts in the following charts give the independent phases, and $t$ outside parentheses denotes transposition.

\begin{introthm}
The equality $(c_2,c_3)=(2,5)$ holds on
\[
 F_8^{abcd},\quad(F_8^{abcd})^t,\quad F_8^{ab},\quad
 (F_8^{ab})^t,\quad K_8^{ab},\quad M_8^a .
\]
It holds on the diagonal circles of the 4 Fourier charts, on $b=a^2$ in $K_8^{ab}$, and on every infinite subset of these circles or of $M_8^a$.
\end{introthm}

The slope matters already in degree $2$. On $b=a$ the family $K_8^{ab}$ has $4$ orbitals, of sizes $(8,8,16,32)$. On $b=a^2$ it has only the diagonal and its complement, of sizes $(8,56)$. Among the $3$ regular five-parameter charts the second dimensions are $4,3,3$. The $2$ with second dimension $3$ have different orbital sizes, $(8,24,32)$ and $(8,8,48)$.

For independent Haar phases $a_i,b_j$ put $\Omega_x=\langle H_N^x b,a\rangle$ and $M_k(x)=E(|\Omega_x|^{2k})$. The first varying absolute moment has degree $8$ on the family $F_4^q$ and degree $12$ on the Haagerup circle. For a probability measure $\mu$ on $X$ put
\[
 Z_x(s)=\sum_{k\geq0}\frac{M_k(x)}{(k!)^2}s^k,\qquad
 p_{\rm a}=\frac1N\log\int_X Z_x\,d\mu,\qquad
 p_{\rm q}=\frac1N\int_X\log Z_x\,d\mu .
\]
On the Karlsson chart the varying part of $M_4$ is determined by the doubled rectangle $R_2=\sum_{ikjl}\phi_{ik;jl}^2$.

\begin{introthm}
For $0<r<\pi/2$, the maximizers of $M_4(K_r(t))$ are $t\in(\pi/2)\mathbb Z$. With uniform angular measure on this circle,
\[
 6(p_{\rm a}-p_{\rm q})=D(r)s^8+O_r(s^9),\qquad
 D(r)=9r^8/16+O(r^{10})\quad(r\to0),
\]
where $D(r)>0$ for every such $r$.
\end{introthm}

Finally, $(P_{ij})_{ab}=\phi_{ij;ab}/N$ supplies a local weight with four indices. The same rectangles that enter the glow thus give the first vertex weights in the passage from spin models to vertex models \cite{jo1}.

The paper is organized as follows. Section 1 constructs the quantum group associated to $H$ and the mixed partition functions. Sections 2--5 treat Di\c t\u a products, their parameter tori, intersections and specializations at roots of unity. Sections 6 and 7 study Jones moments, winding energy and general Hadamard factors. Section 8 compares circles in the Karlsson and regular order-$8$ families. Section 9 samples phase tori by Galois conjugates and by circles in angle coordinates. Section 10 determines where regular partial matrices on such a circle can acquire another row. Section 11 compares the annealed and quenched pressures, and Section 12 studies deformations, winding energy and vertex weights.

\section{Hadamard families and Jones spaces}

Let $X$ be a compact space. A Hadamard matrix of order $N$ over $C(X)$ is a matrix $H=(H_{ij})$ such that
\[
 H_{ij}\in C(X,\mathbb T),\qquad HH^*=NI_N.
\]
Write $H_N^x=(h_{ij}^x)=(H_{ij}(x))$. Thus the letter names the matrix, the subscript gives its order and the superscript records its parameters. Examples include the prime-order deformations of Petrescu \cite{pet} and the tensor deformations of Di\c t\u a \cite{dit}. For parametrizations see Tadej \cite{tadtalk}, and for equivalence algorithms at one point see \"Osterg{\aa}rd and Valtonen \cite{ov}.

On a fixed $X$ our equivalence relation is
\[
 K_{ij}(x)=a_i(x)b_j(x)H_{\sigma(i),\tau(j)}(x),
 \qquad a_i,b_j\in C(X,\mathbb T),\quad(\sigma,\tau)\in S_N^2 .
\]
The same $(\sigma,\tau)$ acts at every $x$. This is automatic for continuous permutations when $X$ is connected. On a disconnected base the convention lets us compare the same wires across different components.

With the labels fixed, the rectangle fluxes remove the continuous row and column phases. Indeed,
\[
 \phi_{ik;jl}(x)=h_{ij}^x\overline{h_{kj}^x}h_{kl}^x\overline{h_{il}^x},
 \qquad D(H)_{ij}=\phi_{i1;j1}.
\]
Multiplication by $a_i=\bar H_{i1}$ on row $i$ and by $b_j=H_{11}\bar H_{1j}$ on column $j$ gives $D(H)$, whose first row and column are $1$. Thus two families differ by continuous diagonal phases exactly when their labeled rectangles agree on $X$.

To allow permutations as well as phase changes, we sum over the row and column labels. Using the same label at a vertex for every parameter lets us compare different fibers. Take a finite signed bipartite multigraph $\Gamma$ with row vertices $V$ and column vertices $W$. Write $v(e),w(e)$ for the ends of an edge. Assign each edge a parameter $x_e$ from a finite list in $X$, and let $h_e(i,j)$ be $h_{ij}^{x_e}$ for a positive edge and $\bar h_{ij}^{x_e}$ for a negative edge. Define
\[
 S_\Gamma(H;x_1,\ldots,x_m)=
 \sum_{i:V\to\{1,\ldots,N\}}\ \sum_{j:W\to\{1,\ldots,N\}}
 \prod_{e}h_e(i(v(e)),j(w(e))).
\]
Here the subscripts on the left enumerate the parameter colors. Keeping the graph and its edge coloring fixed gives a continuous function on $X^m$. At each vertex and in each color require as many positive as negative incident edges. Then continuous phases cancel, and common permutations simply relabel the sum. With 1 color these are the graph invariants of \cite{spin}. Even their complete collection with 1 color tests only pointwise equivalence.

\begin{thm}
We have $H\sim K$ if and only if $S_\Gamma(H)=S_\Gamma(K)$ for all balanced colored graphs, as functions of their parameters. If $H\not\sim K$, there exist $\Gamma$ and $x_1,\ldots,x_s$ with
\[
 S_\Gamma(H;x_1,\ldots,x_s)\ne S_\Gamma(K;x_1,\ldots,x_s),
 \qquad s\leq 1+2\nu(N!),
\]
where $\nu(n)$ counts prime factors with multiplicity.
\end{thm}
\begin{proof}
Fix $m$ distinct parameters. The compact group consisting of independent row and column phases at the $m$ parameters and simultaneous row and column permutations acts on the list of $m$ matrices. Invariant polynomials in the entries and their conjugates separate its orbits. Indeed, separate 2 disjoint compact orbits by a continuous function, approximate it uniformly on their union by polynomials, and average over the group.

Averaging a monomial over the phase tori kills it unless it is balanced in each color. Averaging a surviving monomial over the 2 permutations gives a constant multiple of a sum over injective labelings on each side. Inclusion-exclusion on pairs of vertices of the same type expresses the latter as a linear combination of unrestricted graph sums on quotient graphs. Identifying vertices preserves balance in each color. Equality of all mixed sums therefore gives a simultaneous pair of permutations on each finite set of points.

Let $G=S_N^2$ act on dephasings by permuting and then dephasing. The set
\[
 E_x=\{g\in G:g\cdot D(H_N^x)=D(K_N^x)\}
\]
is empty or a coset of $\operatorname{Stab}_G(D(H_N^x))$. If the cosets share an element $g$, their intersection is $g$ times the intersection of their stabilizing subgroups. If $\bigcap_x E_x=\emptyset$, successively choose $x_j$ so that $F_j=F_{j-1}\cap E_{x_j}\subsetneq F_{j-1}$, starting with $F_0=G$. As long as $F_j\ne\emptyset$, the ratio $|F_{j-1}|/|F_j|$ is an integer greater than $1$. Their product divides $(N!)^2$, so at most $2\nu(N!)$ such steps and one final point suffice. The graph sums separate the 2 orbits on these samples. If $g\in\bigcap_xE_x$, applying $g$ makes the dephasings agree everywhere, and the first row and column supply the continuous gauges.
\end{proof}

When row and column labels are identified, the gauge action is conjugation. A change of basis is now $H_N^x\to D(x)P H_N^x P^*D(x)^*$, with $D$ diagonal unitary and $P$ fixed. The appropriate graphs have a single vertex set, signed directed edges, and weight $H_{ij}$ or $\bar H_{ij}$ along an edge $i\to j$. At each vertex and in each color require zero signed outflow minus signed inflow. In particular every positively oriented cycle is balanced.

\begin{thm}
The balanced colored directed graph sums classify continuous families for monomial conjugacy. For the one-color directed cycle $C_k$ we have
\[
 S_{C_k}(H)=Tr(H^k),
\]
and the characteristic polynomial $\det(tI-H)$ belongs to $C(X)[t]$.
\end{thm}
\begin{proof}
For finitely many distinct samples, average the coordinate monomials over independent diagonal conjugations at the samples and a common permutation. The surviving monomials have exactly the stated balances. Inclusion-exclusion removes the condition that different vertices have different labels, as in the bipartite proof. Compact orbit separation thus gives a single permutation that works on these samples, and the finite intersection argument gives one for all of $X$. With it applied write $r_{ij}(x)=(K_N^x)_{ij}/({H'}_N^x)_{ij}$. Pointwise diagonal conjugacy says $r_{ij}=d_i\bar d_j$, so $d_i=r_{i1}$ is a continuous choice with $d_1=1$. Finally a cycle of length $k$ evaluates to $Tr(H^k)$, and Newton's identities give the characteristic polynomial.
\end{proof}

For the original row and column equivalence there is a stronger conclusion on analytic paths.

\begin{prop}
Let $H,K$ be real analytic on a connected real analytic manifold $X$. If
\[
 H_N^x\sim K_N^x\qquad(x\in X),
\]
then $H\sim K$ on $X$, with a single pair $(\sigma,\tau)\in S_N^2$.
\end{prop}
\begin{proof}
For $g\in S_N^2$ put $X_g=\{x:g\cdot D(H_N^x)=D(K_N^x)\}$. These finitely many closed analytic sets cover $X$. Some $X_g$ has interior, so the real analytic identity theorem gives $X_g=X$. The paths $F_4^{e^{it}}$ and $F_4^{e^{i|t|}}$ will illustrate the role of analyticity.
\end{proof}

To construct the Jones spaces over $X$, we use the row quotients at all parameters in the same copy of $\mathbb C^N$. Write $P_{ij}(x)$ for the orthogonal projection onto the line spanned by the entrywise quotient $(H_N^x)_i/(H_N^x)_j$ of 2 rows. With either index fixed, these projections are mutually orthogonal and sum to the identity. The universal magic unitary $u$ therefore gives a representation
\[
 \pi_H:C(S_N^+)\longrightarrow M_N(C(X)),\qquad \pi_H(u_{ij})=P_{ij}.
\]
The Hopf image of $\pi_H$ is the algebra $C(G_H)$ \cite{hopf}. Here $G_H$ is the smallest compact quantum subgroup of $S_N^+$ for which $\pi_H$ factors through the quotient $C(S_N^+)\to C(G_H)$. This construction includes the formal parameter models of \cite{formal}. We call the family wild when $G_H=S_N^+$.

\begin{prop}
For a continuous family $H$ we have
\[
 G_H=\langle G_x:x\in X\rangle,\qquad P_k(H)=\bigcap_{x\in X}P_k(x)
\]
for every $k\geq1$.
\end{prop}
\begin{proof}
For a compact quantum subgroup $K\subset S_N^+$ let $J_K$ be the kernel of $C(S_N^+)\to C(K)$. Point evaluation gives
\[
 \ker\pi_H=\bigcap_{x\in X}\ker\pi_{H_N^x},\qquad
 J_K\subset\ker\pi_H\ \Longleftrightarrow\ G_x\subset K\quad\text{for all }x\in X.
\]
Taking the smallest such $K$ gives $G_H$. Apply this characterization to the quantum stabilizer of $v\in(\mathbb C^N)^{\otimes k}$: it contains $G_H$ exactly when $v\in P_k(x)$ for every $x$.
\end{proof}

A probability measure can be used to compute the common fixed space.

\begin{prop}
If $\mu$ is a probability measure with $\operatorname{supp}\mu=X$, then
\[
 P_k(H)=\ker\left(I-\int_X T_k(x)\,d\mu(x)\right)
\]
at every tensor degree $k$.
\end{prop}
\begin{proof}
For any full-support probability measure $\mu$ on $X$, form the continuous matrices
\[
 T_k(x)_{i,j}=tr\big(P_{i_1j_1}(x)\ldots P_{i_kj_k}(x)\big),\qquad
 \overline T_k=\int_X T_k(x)\,d\mu(x),
\]
where $tr=Tr/N$. We know $0\leq T_k(x)\leq I$ and $\ker(I-T_k(x))=P_k(x)$ by \cite{spin}. In particular
\[
 \langle (I-\overline T_k)v,v\rangle
 =\int_X\|(I-T_k(x))^{1/2}v\|^2\,d\mu(x).
\]
The integrand is continuous. If it is positive at some point, it is bounded below by a positive constant on a neighborhood of positive measure. Hence the integral vanishes exactly when $v\in\bigcap_xP_k(x)$.
\end{proof}

There are 2 natural dimension questions in this construction.

\begin{prop}
The function $x\to c_k(x)$ is upper semicontinuous, and the spaces $P_k(x)$ form a vector bundle on each constant-dimension locus. Moreover,
\[
 P_k(H)=\bigcap_{j=1}^sP_k(x_j)
\]
for some $x_1,\ldots,x_s\in X$ with $s\leq N^k$.
\end{prop}
\begin{proof}
Put $B(x)=I-T_k(x)$. The set $\{x:c_k(x)\geq d\}$ is closed: it is cut out by the minors of size $N^k-d+1$ of $B(x)$ for $1\leq d\leq N^k$. At constant rank a nonzero maximal minor gives local frames for $\ker B(x)$. For the common space start with $V_0=(\mathbb C^N)^{\otimes k}$. Whenever $V_j\ne P_k(H)$, take a vector in $V_j$ outside the common fixed space. Some $x_{j+1}$ detects this vector, giving
\[
 V_{j+1}=V_j\cap P_k(x_{j+1})\subsetneq V_j.
\]
Each step lowers $\dim V_j$ by at least $1$, so $V_s=P_k(H)$ for some $s\leq N^k$. This argument works on every compact base.
\end{proof}

In the second tensor power the calculation reduces to connectivity.

\begin{prop}
Let $\Gamma_x$ be the profile graph on ordered row pairs and put $\Gamma_X=\bigcup_{x\in X}\Gamma_x$ on the same vertex set. Then
\[
 c_2(H)=|\pi_0(\Gamma_X)|,
\]
where $\pi_0$ denotes the set of connected components.
\end{prop}
\begin{proof}
At level $2$, $T_2(x)$ is a positive symmetric stochastic matrix and its entries are squared moduli of profile entries. With $i=(a,c)$ and $j=(b,d)$ the formula is
\[
 T_2(x)_{ac,bd}=N^{-3}\left|\sum_l h_{al}^x\bar h_{bl}^x\bar h_{cl}^x h_{dl}^x\right|^2 .
\]
The fixed vectors of $T_2(x)$ are constant on the components of its support graph. Imposing this at every $x$ makes them constant on each component of $\Gamma_X$, giving the family orbital count \cite{spin}. In higher degrees full support gives two distinct trace formulas:
\[
 \lim_{r\to\infty}Tr(\overline T_k^{\,r})=c_k(H),\qquad
 \lim_{r\to\infty}\int_X Tr(T_k(x)^r)\,d\mu(x)=\int_Xc_k(x)\,d\mu(x).
\]
The first power integrates $r$ independent parameters. The second uses the same $x$ in all $r$ factors.
\end{proof}

\section{Di\c t\u a products and their quantum groups}

Fix Hadamard factors $U,V$ and vary the phase array $Q$ in the Di\c t\u a product $U\otimes_QV$ \cite{dit}. For a closed set $E$ in its parameter torus $P$ we have
\[
 G_Q\subset G_E\subset G_P\qquad(Q\in E).
\]
When are these inclusions equalities? For Fourier factors we will compute all 3 groups from characters of $P$.

For finite abelian groups $A,B$ of sizes $m,n$, write $F_m^A,F_n^B$ for their character tables. Their tensor product has a continuous deformation
\[
 (H_{mn}^x)_{ia,jb}=(F_m^A)_{ij}(F_n^B)_{ab}Q_{ib}(x),\qquad i,j\in A,\quad a,b\in B .
\]
For Hadamard factors $U,V$ of sizes $m,n$ we denote the same construction by $D_{mn}^{U,V;Q}=U\otimes_Q V$. Summing a row scalar product first over $j$ and then over $b$ gives orthogonality. We can dephase $Q$ globally. This includes the full torus of formal parameters \cite{formal}, its subtori, and arbitrary continuous pullbacks.

Recall the block relation from \cite{spin}. In a common labeling $H_{ia,jb}=K_{ij}(L_i)_{ab}$, the quotient of rows $(i,a),(h,c)$ is $(K_i/K_h)\otimes((L_i)_a/(L_h)_c)$. At fixed $a$, the second factors for $c=1,\ldots,n$ form an orthogonal basis. Hence
\[
 \sum_c P_{ia,hc}=\operatorname{Proj}(K_i/K_h)\otimes I_n .
\]
The sum is independent of $a$. Thus $G_H\subset S_n^+\wr_*S_m^+$. For $m,n\geq2$, the constant vector, the diagonal indicator and the indicator of equal outer labels give $3$ independent common fixed vectors in degree $2$.

The Haar law of the main character $\chi=\sum_i u_{ii}$ of the family group has moments $\dim P_k(H)$. Call this the rooted law of the family. A probability measure on $X$ also gives a mixture of the rooted laws of the fibers, whose moments are $\int c_k(x)\,d\mu(x)$. The difference can be seen with only 2 fibers.

\begin{prop}
There is a family $H$ on $X=\{0,1\}$ with
\[
 \mu_{H_4^x}=\mu_{(H_4^x)^t}\qquad(x=0,1),
\]
where $\mu$ denotes the rooted law, yet $c_2(H)\ne c_2(H^t)$.
\end{prop}
\begin{proof}
Number the rows of $F_4$ by $0,1,2,3$ and put $a=(0\,1\,2\,3)$, $p=(0\,1)$. For the family $(F_4,pF_4)$ the 2 fiber groups are $\langle a\rangle$ and $\langle b\rangle$ with $b=pap^{-1}$. These are distinct, since $b(0)=2$ while $a^{\pm1}(0)\in\{1,3\}$. The group $\langle a,b\rangle$ is transitive, and $ba^{-1}$ is a $3$-cycle fixing one point. The point stabilizer is therefore transitive on the 3 other points. Hence $c_2(H)=2$.

After transposition the 2 matrices differ by a column permutation. This conjugates all row-quotient projections by the same unitary, preserving the kernel of the representation. Both fibers now give the same cyclic translation group, so $c_2(H^t)=4$.
\end{proof}

We use $F_N^A=(\chi(a))_{a\in A,\chi\in\widehat A}$ for the Fourier matrix of $A$, $F_N$ for the cyclic Fourier matrix, and $W_{2^r}=F_{2^r}^{\mathbb Z_2^r}$ for the Walsh matrix. The row labels on $F_N^A$ carry the translation action of $A$.

The formal parameters in the matrix model of \cite{formal} range over the full torus of Di\c t\u a phases. We now keep the Fourier factors fixed and allow their dephased parameter $Q$ to run over a compact subset $E$ of that torus. The generic Fourier Hopf image was computed in \cite{bbfour}, and the quotient at a single $Q$ was computed in \cite{higher} using Bichon's quotient data \cite{bich}. We recall the scalar calculation in a form which also records the embedding in $S_{mn}^+$.

Write $x^j y^d$ for the basis element $(j,d)$ of the group ring of $A\times B$, where $j\in A$, $d\in B$. Let $I_A,I_B$ denote the augmentation ideals, the integer arrays of sum zero. Put
\[
 T=I_A\otimes I_B,\qquad t_{ic}=(x^i-1)(y^c-1),\qquad
 \Gamma=T\rtimes B .
\]
Here conjugation by $c\in B$ multiplies $T$ by $y^{-c}$ in the group ring. The elements $t_{ic}$ with $i,c\ne0$ form an integer basis of $T$, the arrays with zero row and column sums. Equivalently, $\Gamma$ is generated by copies $c^{(i)}$ of $B$ indexed by $i\in A$, with all words of total $B$-degree zero commuting. Thus $C^*(\Gamma)$ is a quotient of the free product of $|A|$ copies of $C^*(B)$ in Wang's construction \cite{wangfree}. In this description $t_{ic}=(-c)^{(0)}c^{(i)}$, and $A$ acts by translating the copies. The formal Hopf algebra is the crossed coproduct $C^*(\Gamma)\rtimes C(A)$ with this action \cite{bbfour,higher}.

Use additive angles in $\mathbb R/\mathbb Z$, setting $e^{2\pi i\theta_{jd}(Q)}=Q_{-j,d}$. This convention requires no choice of logarithm. For $r\in T$, let $F_Q=r*\theta(Q)$, with $*$ the group convolution on $A\times B$. Define
\[
 b_{he}(r,Q)=\exp\big(2\pi i[F_Q(0,e)-F_Q(h,e)]\big)
       \qquad(h\in A,\ e\in B).
\]
These are characters of the parameter torus as functions of $Q$. In the Fourier basis of the outer factor $r$ acts by the diagonal entries $b_{he}$ on the block indexed by $h$. Indeed for $t_{ic}$ the exponent expands as
\[
 \theta_{-i,e-c}-\theta_{-i,e}-\theta_{0,e-c}+\theta_{0,e}
 -\theta_{h-i,e-c}+\theta_{h-i,e}+\theta_{h,e-c}-\theta_{h,e},
\]
where the $2$ terms with first index $0$ vanish by dephasing. This is the row-quotient action of $(-c)^{(0)}c^{(i)}$ in \cite{higher}, and the formula extends by multiplication. An element of nonzero $B$-degree shifts $e$ and cannot be scalar on a block.

\begin{thm}\label{dita-hull}
Fix $Q_0\in E$. The quotient datum of $G_E$ is
\[
 R_E=\{r\in T:b_{he}(r,Q)=b_{h0}(r,Q_0)\ \ (h\in A,e\in B,Q\in E)\},
 \qquad \Phi_E(r)(h)=b_{h0}(r,Q_0).
\]
Thus $C(G_E)=C^*(\Gamma/R_E)\rtimes_{\Phi_E}C(A)$, with relations $r\otimes1=1\otimes\Phi_E(r)$ for $r\in R_E$. Moreover $G_E=G_{Q_0D}$ for $D=\overline{\langle QQ_0^{-1}:Q\in E\rangle}$.
\end{thm}
\begin{proof}
Every Fourier block occurs, so the representation is faithful on $C(A)$. At a single $Q$, Bichon's quotient datum is $(R_Q,\Phi_Q)$, with $\Phi_Q$ recording the scalar on each block \cite{higher,bich}. A word $r$ defines a relation over $E$ exactly when
\[
 r\in\bigcap_{Q\in E}R_Q,\qquad
 \Phi_Q(r)=\Phi_{Q_0}(r)\quad(Q\in E).
\]
Conjugation by $\Gamma$ leaves block scalars unchanged, so the resulting subgroup is normal. The quotient-datum identity expresses the scalar of an $A$-translate as a quotient of two block scalars, giving $A$-stability. The remaining character identities hold by evaluation at $Q_0$. This gives the largest quotient datum common to the evaluations. By Bichon's theorem the corresponding quotient algebra is their Hopf image.

For $r\in R_{Q_0}$ put $K(r)=\bigcap_{h,e}\ker b_{he}(r,\cdot)$. This is a closed subgroup of the parameter torus, and the remaining conditions say $QQ_0^{-1}\in K(r)$ for all $Q\in E$. Equivalently $D\subset K(r)$. Hence the lattice and the character are the same on $E$ and $Q_0D$.
\end{proof}

For the main character this gives an integral over an explicitly specified compact abelian group. We take $\widehat{T/R_E}$ with Haar probability, put $t_{0b}=t_{i0}=0$ in additive lattice notation, and set $Z_{ib}(\gamma)=\gamma(t_{ib}+R_E)$.

\begin{thm}\label{dita-gram}
With $Z_{ib}(\gamma)=\gamma(t_{ib}+R_E)$, the Jones dimensions are
\[
 c_k(E)=\frac1{mn}\int_{\widehat{T/R_E}}Tr((ZZ^*)^k)\,d\gamma
 \qquad(k\geq1)
\]
for Haar probability $d\gamma$. We have $|G_E|<\infty$ exactly when $[T:R_E]<\infty$, and then $|G_E|=mn[T:R_E]$.
\end{thm}
\begin{proof}
In the crossed coproduct $\chi=(\sum_{i,c}c^{(i)})\otimes\delta_0$. Write $h$ for the Haar state. For a word $g\in\Gamma$, the Haar formula in \cite{higher} gives
\[
 h(g\otimes\delta_0)=
 \begin{cases}\Phi_E(g)(0)/m=1/m&g\in R_E,\\0&g\notin R_E.\end{cases}
\]
Thus $h(\chi^k)$ counts words of total $B$-degree zero whose lattice exponent lies in $R_E$, with weight $1/m$.

For such a word put $d_s=c_1+\ldots+c_s$, so $d_0=d_k=0$. The letter $c_s^{(i_s)}$ contributes $t_{i_s,-d_{s-1}}-t_{i_s,-d_s}$. Character orthogonality turns membership of the sum in $R_E$ into its Haar integral over $\widehat{T/R_E}$. We may average over all $n$ choices of starting column: changing the starting column translates the exponent, and $R_E$ is translation invariant. The row and column sums now give $Tr((ZZ^*)^k)$ after reversing the column labels. Finally the quotient has a basis indexed by $\Gamma/R_E$ and $A$ \cite{bich}, giving $mn[T:R_E]$ when the index is finite.
\end{proof}

In the dephasing of $F_4^q$ used in the introduction, $q=1$ gives the Walsh matrix $W_4$. The phases $q,-q,\bar q,-\bar q$ give equivalent fibers.

\begin{thm}
On the circle $F_4^q$ we have
\[
 c_k(E)=\frac{1}{2}\binom{2k}{k}\quad (|E|=\infty),\qquad
 c_k(q)=4^{k-1}\quad(q^4=1)
\]
for every $k\geq1$.
\end{thm}
\begin{proof}
Every infinite $E$ is a uniqueness set for Laurent polynomials in $q$, so it gives the full circle model. The 2 eigenvalues of $ZZ^*$, for $Z=\left(\begin{smallmatrix}1&1\\1&z\end{smallmatrix}\right)$, are $2\pm|1+z|$. With $z=e^{2it}$ their contributions have equal integrals after the absolute value is removed. Thus
\[
 c_k=\frac{1}{2}\int_{\mathbb T}(1+w)^k(1+\bar w)^k\,dw
     =\frac{1}{2}\sum_{j=0}^k\binom{k}{j}^2
     =\frac{1}{2}\binom{2k}{k}
\]
for Haar probability $dw$. At $q=\pm1$ the fiber is equivalent to the Walsh table and at $q=\pm i$ to $F_4$, giving $4^{k-1}$ in both cases.
\end{proof}

At finite torsion parameters of this circle the closed phase group is generated by $q^4$ \cite{bcf}. If it has order $h$, replace the integral over $z$ by the average over the $h$-th roots. Thus every finite-order case is computed by the same $2\times2$ matrix, including the first jump $c_4=36$ when $q$ has order $8$.

Order $4$ already shows why the scalar character in Theorem \ref{dita-hull} has to be retained. For a compact set $E$ of phases of $F_4^q$, take $q_0\in E$. Let $h$ be the least positive integer with
\[
 q_0^{4h}=1,\qquad (q/q_0)^{2h}=1\quad(q\in E),
\]
and set $h=\infty$ when there is none. For the generator $t$ of $T=\mathbb Z$ the nontrivial block of $t^j$ has eigenvalues $q^{2j},q^{-2j}$ up to order, by \cite{higher}. Thus $R_E=h\mathbb Z$ and $\Phi_E(t^h)=(1,q_0^{2h})$ for finite $h$, with group order $4h$. Infinite $h$ gives the full formal group. For example $E=\{1,i\}$ gives the dihedral group of order $8$. The 2 fibers are respectively the regular Klein group and a regular $4$-cycle. The Klein subgroup of double transpositions is normal in $S_4$, and its intersection with the cyclic group is the subgroup of order $2$. They generate the stated classical group. Each scalar fiber has $R_Q=\mathbb Z$, whereas their union has $R_E=2\mathbb Z$.

There is a way to see the group on a torus without first diagonalizing an integer matrix. Translate the row and column labels in $A\times B$, and dephase the array again after each translation. The smallest parameter torus invariant under these translations will determine the quantum group. To include finite sets and translations of a torus we first give the integral form of this construction.

Use additive notation momentarily. Regard a phase array in turns as an element of
\[
 P=(\mathbb R/\mathbb Z)^{A\times B}/\{u(j)+v(d)\}.
\]
An array has a unique dephasing in this quotient. Pair it with $r\in T$ by summing $r_{jd}$ times its angles; the zero margins make the pairing well defined. It identifies $P$ with $\widehat T$. Put $\theta^\vee(j,d)=\theta(-j,-d)$, using the angles $\theta_{jd}$ of the quotient formula. For a parameter subset $D$ write $C(D)$ for the closed subgroup of $P$ generated by all translates of all its arrays $\theta^\vee$. For a connected subtorus $W$, this gives $C(W)=\widetilde W$ in the notation of the introduction, since $e^{2\pi i\theta^\vee(j,d)}=Q_{j,-d}$. The 2 index reversals in the angle variables come from convolution. For a translation-invariant compact group $C\subset P$ write
\[
 I_A C=\sum_{a\in A}(1-\tau_a)C,\qquad
 I_B C=\sum_{b\in B}(1-\tau_b)C ,
\]
with $\tau$ denoting translation of the indicated labels. Each sum is a compact subgroup, since it is a finite sum of compact groups. For a lattice $R\subset T$, its annihilator $R^{\perp}$ consists of the characters $Z\in P=\widehat T$ satisfying $Z(r)=1$ for every $r\in R$. The Gram variables of Theorem \ref{dita-gram} have joint Haar law on $R_E^{\perp}$.

\begin{thm}\label{dita-closure}
Let $E=Q_0D$ with $D\subset P$ a closed subgroup. The compact group in the Gram integral satisfies
\[
 R_E^{\perp}=I_A C(D)+I_AI_B C(\{Q_0\}),\qquad
 (R_E^{\perp})^0=C(E)^0.
\]
For a connected subtorus $W$ through $1$ we have $R_W^{\perp}=C(W)$ and $\Phi_W=1$. Hence $G_W=G_{W'}$ exactly when $C(W)=C(W')$ in the reflected coordinates.
\end{thm}
\begin{proof}
Writing $\tau_{h,e}f(j,d)=f(j-h,d-e)$ gives
\[
 (r*\theta)(h,e)=\langle r,\tau_{h,e}\theta^\vee\rangle .
\]
For a parameter difference in $D$, the family relation requires equality of the entries at $(0,e)$ and $(h,e)$ for every $h,e$. This annihilates all arrays $(1-\tau_h)\tau_e\theta^\vee$. Their translates in the first index are already generated, since $\tau_a(1-\tau_h)=(1-\tau_{a+h})-(1-\tau_a)$. These arrays therefore generate $I_A C(D)$. At $Q_0$ it suffices that the block be scalar, so one further takes the difference between $e$ and $0$. The arrays tested there generate $I_AI_B C(\{Q_0\})$ by the same translation identity in both indices. Taking annihilators gives the formula.

The sum of all $A$-translates of any array depends only on its second index, hence is zero in $P$. Consequently $m C\subset I_A C\subset C$ for any invariant $C$, by summing $(1-\tau_a)c$. Likewise $n C\subset I_B C$. We have $C(E)=C(D)+C(\{Q_0\})$ by taking parameter differences. The computed group thus lies between $mn C(E)$ and $C(E)$, which have the same identity component. For a connected $W$, $C(W)$ is a finite sum of translated subtori, hence itself connected. Multiplication by $m$ is surjective there and gives $I_A C(W)=C(W)$. The block scalars at $1$ are all $1$. Conversely the embedded quotient determines its lattice, and its annihilator recovers $C(W)$.
\end{proof}

In particular the parameter torus produced by the translations is itself a model of the original group: returning from $\theta^\vee$ to $\theta$ reverses both labels and preserves every rational Fourier orbit, so it leaves an invariant connected torus unchanged in these angle coordinates. The operation on connected subtori is idempotent and preserves their joins.

For example the translates of a single free entry generate all dephased directions. One coordinate circle therefore recovers the full torus group.

At finite parameters the factors $I_A,I_B$ in the theorem must be retained. Only the primes dividing $mn$ can distinguish $R_E^{\perp}$ from $C(E)$, since their quotient is finite and killed by $mn$. The scalar character in Theorem \ref{dita-hull} then specifies the embedding even when two compact groups of Gram variables coincide.

The role of the 2 augmentation ideals is visible if we interchange the 2 Fourier factors. At any scalar point the term $I_A I_B$ is symmetric in $A,B$. For a family the difference subgroup contributes $I_A$ in one orientation and $I_B$ in the other.

\begin{cor}\label{dita-transpose}
Write $E^t=\{Q^t:Q\in E\}$ for the transposed parameters, using $F_n^B,F_m^A$ in the reverse order. Then
\[
 \operatorname{rank}L_{E^t}=\operatorname{rank}L_E
\]
for any compact $E$, where $L_E=T/R_E$. We also have $\mu_{E^t}=\mu_E$ for connected $E$, or more generally for $E=Q_0D$ with $\gcd(|C(D)/C(D)^0|,mn)=1$.
\end{cor}
\begin{proof}
Transposing $Q$ interchanges the 2 reflected angle arrays up to transposition followed by reversal of both index sets. These operations only permute Gram rows and columns or transpose the Gram matrix. We may therefore compare the compact groups in Theorem \ref{dita-closure} in the same coordinates. The scalar term is symmetric.

Under the coprimality assumption multiplication by both $m$ and $n$ on $C(D)$ is surjective, so both augmentation images are the entire $C(D)$. The Gram law is unchanged since $ZZ^*$ and $Z^*Z$ have the same nonzero eigenvalues. The smallest closed coset of a connected set has connected difference subgroup, giving the first assertion. Without coprimality the 2 compact groups still have the same identity component by the theorem. Their dimensions give the rank assertion.
\end{proof}

Take $(A,B)=(\mathbb Z_2,\mathbb Z_3)$ and let one entry vary over $D=\{1,-1\}$. The translates of its coordinate array span $C(D)=P[2]\simeq\mathbb Z_2^2$. The outer translation acts by $-1$, hence trivially on $P[2]$. It follows that $I_A C(D)=0$. Reversing the factors makes the outer order $3$ invertible on $C(D)$. The Gram group in this orientation consists of the dephased sign arrays
\[
 \begin{pmatrix}1&1\\1&\epsilon\\1&\eta\end{pmatrix},
 \qquad \epsilon,\eta\in\{1,-1\}.
\]
Thus $|G_D|=2\cdot3=6$, whereas $|G_{D^t}|=3\cdot2\cdot4=24$. At each of the 2 individual points transposition preserves the rooted law \cite{higher}. Taking the 2 points together distinguishes the orientations.

\section{Fourier components and exceptional parameters}

Let $W\subset P$ be a $d$-dimensional subtorus and fix $Q^0\in P$. Choosing circle coordinates $z=(z_1,\ldots,z_d)$ on $W$ gives
\[
 Q_{ij}(z)=Q^0_{ij}\prod_{s=1}^d z_s^{a_s(i,j)},\qquad
 \beta_s(j,b)=a_s(-j,b).
\]
The exponent arrays are dephased, and convolving $r$ with $\beta_s$ now takes place over the integers. Write $R_{Q^0}$ for the scalar relation lattice of the single matrix at the origin of the parametrization.

\begin{thm}\label{dita-support}
For $E=Q^0W$ with winding arrays $\beta_s$ we have
\[
 R_E=R_{Q^0}\cap\{r\in T:r*\beta_s=0,\ 1\leq s\leq d\},
 \qquad \Phi_E=\Phi_{Q^0}|_{R_E}.
\]
At $Q^0=1$, $R_1=T$ and $\Phi_E=1$. Two such subtori give the same embedded group exactly when the unions of their mixed Fourier supports agree.
\end{thm}
\begin{proof}
Set $v_s=r*\beta_s$. The block entry at $(h,e)$ is its value at $Q^0$ times $\prod_s z_s^{v_s(0,e)-v_s(h,e)}$. It is constant exactly when $v_s(h,e)=v_s(0,e)$ for every $h,e,s$. Since $\sum_h v_s(h,e)=0$, this says $v_s=0$.

At $Q^0=1$ all scalar characters are trivial. On the mixed pairs $(\chi,\psi)$, convolution becomes multiplication:
\[
 \widehat{r*\beta_s}(\chi,\psi)
 =\widehat r(\chi,\psi)\widehat\beta_s(\chi,\psi).
\]
Thus $\widehat r$ vanishes on the union of the supports. Each support is Galois invariant, so intersecting the resulting rational kernel with $T$ recovers a full lattice in it. Different supports give different lattices and hence different embedded quotients.
\end{proof}

There is a finite classification despite the infinitely many subtori. Use the Galois action on character values in the cyclotomic splitting field of $A\times B$.

\begin{cor}\label{dita-circles}
Let $\mathrm{Orb}$ be the set of mixed Galois orbits. The connected subtori through $1$, including $\{1\}$, give $2^{|\mathrm{Orb}|}$ embedded groups. Every support $S\ne\emptyset$ is realized by a winding circle. For $E=Q^0W$ with $\dim W=d>0$, there are finitely many proper rational subspaces $V_j\subset\mathbb Q^d$ such that
\[
 G_{Q^0W_v}=G_E\qquad\big(v\in\mathbb Z^d-\textstyle\bigcup_j V_j\big),
\]
where $W_v$ is the circle of slope $v$ in $W$.
\end{cor}
\begin{proof}
Let $S$ be a union of mixed orbits. The inverse Fourier transform of the indicator of $S$ is rational by Galois invariance. Clear denominators to get an integer array $b$ and dephase it by $b_{ij}-b_{i0}-b_{0j}+b_{00}$. This leaves the mixed coefficients unchanged. Reflect the first index to obtain a circle with support $S$ whenever $S\ne\emptyset$.

On a given torus the winding of slope $v$ has array $\beta_v=\sum_sv_s\beta_s$. At an active pair its coefficient vanishes exactly when $\sum_s v_s\widehat\beta_s(\chi,\psi)=0$. In a rational basis of the cyclotomic field this defines a proper rational subspace. Finitely many such subspaces cannot cover $\mathbb Z^d$, and dividing a good slope by its common divisor does not affect its support. At a translate the additional lattice and character at $Q^0$ are the same for both families.
\end{proof}

The coset theorem applies here also to connected compact parameter images with no group structure. Indeed the subgroup generated by their differences from a base point is connected: it is the union of the finite products of a connected set and its inverse, all containing $1$. Its closure is a connected closed subgroup of a torus, hence a subtorus. In particular a path can generate a quotient which none of its individual parameters realizes.

There is a largest torus for each support $S$. The mixed Fourier map is injective on dephased arrays: an element of its kernel has the form $f(i)+g(b)$ and vanishes on the first row and column. The dimensions agree, so the map is an isomorphism over $\mathbb Q$ onto the mixed summand. In particular
\[
 V_S=\{\beta:\widehat\beta(\chi,\psi)=0\text{ outside }S\},\qquad
 \dim_{\mathbb Q}V_S=\sum_{O\in S}|O|,
\]
where the arrays in $V_S$ are rational and dephased. Exponentiating the corresponding real plane gives the largest connected torus with support $S$. For $S\ne\emptyset$ extend a winding of full support $S$ to a rational basis of $V_S$. Its successive spans realize the same $G_S$ in every dimension from $1$ to $\dim V_S$.

The simplest full circle is obtained by freeing just one entry $Q_{i_0 b_0}$, $i_0,b_0\ne0$. Indeed its exponent array is a point mass and its Fourier transform vanishes nowhere. Thus any one free entry gives the full formal Hopf image even if the other entries have been fixed arbitrarily. Every infinite set of phases on the circle still works, by the Laurent fixed-vector equations in a single variable.

When the fixed entries are all $1$, every phase of infinite order works individually: being scalar on all blocks would impose integral powers of the phase equal to $1$, hence exponent zero for every block difference. The integer array $r*\beta$ would then be a sum of a row and a column function with zero margins, hence zero. Since $\beta$ is a point mass, $r=0$.

For $A=\mathbb Z_2$, identify $T$ with $I_B$ by $t_{1b}=e_b-e_0$, where $e_b$ is the coordinate basis of $\mathbb Z[B]$. For $B=\mathbb Z_n$, the Galois orbits are indexed by the divisors $d>1$ of $n$. On a winding circle $q_b=z^{a_b}$, $a_0=0$, the orbit of order $d$ occurs precisely when the cyclotomic polynomial $\Phi_d(X)$ does not divide $\sum_b a_bX^b$. Thus we have $2^{\tau(n)-1}$ embedded images through the identity, where $\tau(n)$ is the number of divisors. In particular every nonconstant winding for prime $n$ gives the full formal model. This agrees with Bichon's scalar prime-order criterion \cite{bich}.

Turn first to the question suggested by the order $4$ circle. Which combinations of the parameters have to be roots of unity for the group to change? At order $4$ there is just one such test. At higher order there is one torus for each rational Fourier component, and the tests on these tori are independent up to a finite covering.

Write $P$ for the dephased parameter torus. Its angles, in turns and with the reflection $j\to-j$ in the first index as above, form the quotient $V/\Lambda$, where $V$ consists of real dephased arrays and $\Lambda$ of integral ones. Write $\mathrm{Orb}$ for the Galois orbits of mixed character pairs.

For $O\in \mathrm{Orb}$ let $e_O$ be the Fourier projection onto this orbit. Its kernel as a convolution operator has rational coefficients: its entries are sums of conjugate roots of unity divided by $mn$. The rational space $K_O=e_O\mathbb Q[A\times B]$ is a field, since evaluation at a representative pair identifies it with the field generated by the values of that pair. In particular every nonzero element of $K_O$ acts invertibly on $e_O\mathbb R[A\times B]$. Define
\[
 P_O=e_OV/e_O\Lambda,\qquad \pi_O:P\to P_O,\qquad
 I(Q)=\{O:\pi_O(Q)\text{ has infinite order}\}.
\]
Thus $\pi_O(Q)$ is torsion precisely when the projected angles are rational modulo their lattice. These definitions are independent of the lifts of the angles.

\begin{prop}\label{dita-isogeny}
The homomorphism
\[
 \pi=(\pi_O)_O:P\longrightarrow\prod_{O\in \mathrm{Orb}}P_O
\]
is onto with finite kernel, and $\dim P_O=\lvert O\rvert$. For each $S\subset \mathrm{Orb}$ there is $Q\in P$ with $I(Q)=S$.
\end{prop}
\begin{proof}
The kernel of the mixed Fourier projection consists of arrays $f(j)+g(b)$. If the first row and column vanish, such an array is zero. Both spaces have dimension $(m-1)(n-1)$, so the projection is a rational isomorphism. The image of $\Lambda$ has finite index in the product of its projected lattices. Passing to angle tori proves the assertion. Choosing a torsion or an infinite-order coordinate independently on each factor gives every $I(Q)$.
\end{proof}

We can now read the change from a parameter space to a point directly on these tori. For a connected subtorus $W\subset P$ put $S(W)=\{O:\pi_O(W)\ne1\}$, where $1$ denotes the identity subgroup. Write $G_E$ for the embedded quantum group and $L_E=T/R_E$ for its abelian group of exponents. A rank below means the dimension after tensoring an abelian group with $\mathbb Q$.

\begin{thm}\label{dita-strata}
For $Q\in E=Q_0W$ we have
\[
 \operatorname{rank}L_E=\sum_{O\in S(W)\cup I(Q_0)}|O|,\qquad
 \operatorname{rank}L_Q=\sum_{O\in I(Q)}|O|.
\]
Thus $G_Q=G_E$ exactly when $S(W)\subset I(Q)$. The rank loss at $Q$ is $\sum_{O\in S(W)-I(Q)}|O|$.
\end{thm}
\begin{proof}
Choose real lifts $\theta$ of the angles at $Q$. An integral array $r$ belongs to the saturation of $R_Q$ if and only if all anchored mixed differences of $r*\theta$ are rational. Indeed the scalar relations say that these finitely many differences vanish modulo the integers after multiplication by a common denominator. The array $r*\theta$ has zero margins. On zero-margin arrays the mixed differences determine the array by a rational inverse, obtained by subtracting row and column means and adding the total mean. Thus the condition is precisely $r*\theta\in\mathbb Q[A\times B]$, as in the scalar calculation of \cite{higher}.

On orbit $O$ the test is $r_O\theta_O\in K_O$. For $r_O\in K_O^\times$ this is equivalent to $\theta_O\in K_O$, since $r_O^{-1}\in K_O$. Thus $r_O$ must vanish on the infinite-order components and is unrestricted on the others in the rational relation space. On $Q_0W$ we must also impose $r_O=0$ for $O\in S(W)$. Counting the remaining components gives the 2 ranks.

If no moving component becomes torsion, any integral relation at $Q$ must vanish on all of $S(W)$. Its block entries are consequently constant on $E$, so its scalar character at $Q$ also works everywhere on $E$. Hence the integral quotient data agree, including their characters. If a moving component becomes torsion the displayed ranks are different, so equality of embedded groups is impossible.
\end{proof}

This describes the exceptional parameters themselves. On $E$, the part contributed by $O$ is $\pi_O^{-1}(P_O[\infty])\cap E$, where $P_O[\infty]$ denotes the set of all torsion points. It is empty if the coset $\pi_O(E)$ has no torsion point. Otherwise it is a countable union of translates of the kernel of $\pi_O|_W$, of codimension $\dim\pi_O(W)$ in $W$. Indeed one takes the inverse image of each torsion point in the image coset. Each level has Haar measure zero when $O$ moves. If one such level exists, their union is dense in $E$: the torsion points of the image subtorus are dense and a surjective torus homomorphism is open. Thus density of exceptional parameters can coexist with a full-measure set of generic parameters.

\begin{cor}\label{dita-circle-strata}
Let $z\to Q(z)$ parametrize a nonconstant winding $W$ through $1$. Then
\[
 z\notin\mathbb T[\infty]\ \Longrightarrow\ G_{Q(z)}=G_W,\qquad
 z\in\mathbb T[\infty]\ \Longrightarrow\ |G_{Q(z)}|<\infty .
\]
On a translate the exceptional phases form a union of classes $\xi_O\mathbb T[\infty]$, at most one for each moving orbit $O$.
\end{cor}
\begin{proof}
For each moving $O$ the circle homomorphism $f_O:W\to P_O$ has finite kernel. Thus $f_O(z)$ is torsion exactly when $z$ is torsion. If $\xi$ is one solution on the translate, then
\[
 \pi_O(Q_0)f_O(z)\in P_O[\infty]
 \quad\Longleftrightarrow\quad f_O(z/\xi)\in P_O[\infty]
 \quad\Longleftrightarrow\quad z/\xi\in\mathbb T[\infty].
\]
This gives the exceptional coset whenever a solution exists. At $Q\in P[h]$ we have $hT\subset R_Q$. Finiteness now follows from Theorem \ref{dita-gram}.
\end{proof}

There is a useful finiteness consequence even for compact parameter sets with infinitely many components. The Fourier family group $G_E$ is finite exactly when $E$ is a finite set of torsion points of $P$. Indeed a common denominator works for a finite set of torsion points. Conversely take the smallest closed coset containing $E$, using Theorem \ref{dita-hull}. If its identity component has positive dimension, restriction to any one component coset already gives positive rank. A closed subgroup of a finite dimensional torus has finitely many components. Thus in the finite-group case this coset is finite, and every point of $E$ is torsion by the point formula and the finite kernel in Proposition \ref{dita-isogeny}.

For two cyclic prime orders the tests take an elementary form. When $m=p$ and $n=q$ are distinct primes, the Chinese remainder theorem makes all mixed pairs one orbit. Thus every parameter with even one entry of infinite order gives the full formal group. On any nonconstant connected family the same is true of its common group. This recovers the appropriate prime cases of \cite{higher,bich} and explains the absence of an intermediate infinite group here. The situation already changes for two equal primes.

\begin{prop}\label{dita-lines}
For $A=B=\mathbb Z_p$, $p$ prime, put $D_{s,t}=\prod_{i+sb=t}Q_{ib}$ and
\[
 S_Q=\{s\in\mathbb F_p^\times: D_{s,t}/D_{s,0}\notin\mathbb T[\infty]
                      \text{ for some }t\in\mathbb F_p\}.
\]
Then $\operatorname{rank}L_Q=(p-1)|S_Q|$. All ranks $0,p-1,\ldots,(p-1)^2$ occur, and $G_Q=G_P$ exactly at rank $(p-1)^2$.
\end{prop}
\begin{proof}
The mixed pairs of additive characters with a fixed nonzero ratio of frequencies form one orbit of length $p-1$. The Fourier coefficients on this line are the nonconstant Fourier coefficients of the sums of angles along $i+sb=t$. Reflection in the first index only permutes the slopes. The projection is rational precisely when all differences of these sums are rational: the projection subtracts their mean, and the inverse reconstruction divides by $p$. Exponentiation gives the stated tests. Choose which projected points are torsion by Proposition \ref{dita-isogeny}. At full rank the subgroup $R_Q$ of the free abelian group $T$ has rank zero, so it is zero.
\end{proof}

For $p=3$, write the 2 free rows of $Q$ as $(1,a,b)$ and $(1,c,d)$. The 2 triples of line products are $(ad,c,b)$ and $(bc,d,a)$ up to their ordering. An orbit disappears when the ratios within its triple are all roots of unity. Thus an order $9$ point can have rank $0,2$ or $4$. For example, at $(a,b,c,d)=(z,z^2,z^2,z)$ the triples are
\[
 (ad,c,b)=(z^2,z^2,z^2),\qquad (bc,d,a)=(z^4,z,z).
\]
The only ratio to test in the second triple is $z^3$. For $z$ of infinite order exactly one orbit contributes, so the point and its circle both have rank $2$.

For $F_2\otimes_Q F_4$ there is an especially transparent translated circle. Write the free row as $(1,z,\eta,1)$, with $\eta$ fixed of infinite order. The order-$2$ Fourier coefficient of its angle row tests $\eta/z$, and the order-$4$ pair tests the 2 phases $\eta$ and $z$. A component disappears when all phases in its test are torsion. Since $\eta$ has infinite order, the order-$4$ pair survives for every $z$. The rank is therefore
\[
 \operatorname{rank} L_Q=
 \begin{cases}2&z\in\eta\mathbb T[\infty],\\3&z\notin\eta\mathbb T[\infty].\end{cases}
\]
Every ordinary root of unity for $z$ gives the full group on this particular circle. On an untranslated circle all moving components become torsion together. Translation can separate them.

One can run the specialization problem in reverse. Keep the winding directions fixed, prescribe where the group should drop, and ask whether a single translate realizes the prescription. For a moving orbit $O$, let $f_O:W\to P_O$ denote the restriction of $\pi_O$ and put
\[
 K_O^{\rm tor}=\{w\in W:f_O(w)\text{ has finite order}\}.
\]
This notation denotes a subgroup of the parameter space. It can be dense, indeed $K_O^{\rm tor}$ contains every torsion point of $W$. This subgroup describes the shape of the exceptional set for the component; the base point of the translate determines its position.

\begin{thm}\label{dita-prescribe}
For a moving orbit $O$, put $E_O(Q_0)=\{w\in W:\pi_O(Q_0w)\in P_O[\infty]\}$. As $Q_0$ varies, its possible values are
\[
 w_O K_O^{\rm tor}\quad(w_O\in W),\qquad
 \text{and also }\emptyset\quad\text{if }f_O(W)\ne P_O .
\]
One can prescribe these sets independently for all moving $O$, together with arbitrary $\pi_O(Q_0)$ on the remaining orbits.
\end{thm}
\begin{proof}
If $w_0$ is any exceptional point for $O$, then $\pi_O(Q_0w)$ is torsion precisely when $f_O(w w_0^{-1})$ is torsion. This proves the shape assertion. For a prescribed coset represented by $w_O$, set the $O$ coordinate of the base point to $f_O(w_O)^{-1}$. To omit an exceptional set, choose instead a base coordinate whose image in $P_O/f_O(W)$ has infinite order; such a coordinate exists in every positive dimensional quotient torus. Conversely if $f_O(W)=P_O$, every translate contains a point with trivial $O$ component.

The finite covering of Proposition \ref{dita-isogeny} is onto the product of all the $P_O$. Hence these independent choices of base coordinates, together with the prescribed values on the fixed components, have a simultaneous lift $Q_0$.
\end{proof}

For a winding circle every $K_O^{\rm tor}$ is precisely $\mathbb T[\infty]$ in its circle coordinate, since the nonconstant $f_O$ has finite kernel. On a translate one can therefore prescribe one class $\xi_O\mathbb T[\infty]$ for each moving orbit, making the classes coincide or separating them at will. An orbit of size greater than $1$ can also be made to have no exceptional phase at all, since a circle cannot cover its higher dimensional component torus. For an orbit of size $1$ an exceptional class is compulsory. At a chosen class the rank drop is the sum of the sizes of exactly the orbits assigned to it.

Here are the tests in the 2 order $8$ products, written in the entries themselves. For $F_2\otimes_Q F_4$ let $(1,a,b,c)$ be the second parameter row and put $u=b/(ac)$. The following table records the rank of the abelian exponent group at a point. A pair is called torsion when both its entries are roots of unity.
\[
 \begin{array}{c|cc}
     & (b,a/c)\text{ torsion} & (b,a/c)\text{ of infinite order}\\ \hline
 u\text{ torsion}&0&2\\
 u\text{ of infinite order}&1&3
 \end{array}
\]
Indeed the Fourier coefficient at $-1$ tests $u$, and the real and imaginary parts at $i$ test $b$ and $a/c$. The rank-$3$ entry is exactly the full formal group and rank $0$ means that the group is finite. At the 2 intermediate ranks the block presentation gives the finite part and scalar signs. On the coordinate circle $a=z$ the order-$2$ test must have an exceptional class, whereas we may move the order-$4$ test completely off torsion by fixing $b$ at infinite order.

For $F_2\otimes_Q W_4$, on the other hand, there are three real mixed character pairs, each its own orbit. In a labeling of the Walsh table their three tests are
\[
 \frac a{bc},\qquad \frac b{ac},\qquad \frac c{ab}.
\]
Each test contributes $1$ exactly at a value of infinite order. Fix $a=z$, $b=\alpha$, $c=\gamma$, where $\alpha,\gamma$ are independent modulo roots of unity, meaning that $\alpha^i\gamma^j$ is torsion only at $(i,j)=(0,0)$. The 3 exceptional classes are then
\[
 (\alpha\gamma)\mathbb T[\infty],\qquad
 (\alpha/\gamma)\mathbb T[\infty],\qquad
 (\gamma/\alpha)\mathbb T[\infty] .
\]
They are disjoint, and the rank drops from $3$ to $2$ on each class. Alternatively, fixing $b=c=1$ makes all 3 exceptional classes coincide at the roots of unity, where the rank drops directly to $0$. The full formal Gram law is the same for the cyclic and Walsh inner factors; their possible patterns on translated circles distinguish them. More generally, if $A,B$ are elementary abelian $2$-groups, a one-entry winding meets $(m-1)(n-1)$ one-dimensional components. The theorem permits any assignment of that many exceptional phase classes, with the multiplicity at a class giving the exact rank loss there.

At order $6$ put $w=e^{2\pi i/3}$. The 2 possible orders of the Fourier factors give 2 tori, each with phases $r,s\in\mathbb T$. We first put $F_3$ on the inside, so that the phases multiply columns of an $F_3$ block. Reversing the factors puts them on columns of $F_2$ blocks.
{
\small\setlength{\arraycolsep}{3.2pt}
\[
D_6^{F_2,F_3;Q}=\begin{pmatrix}
1&1&1&1&1&1\\
1&w&w^2&1&w&w^2\\
1&w^2&w&1&w^2&w\\
1&r&s&-1&-r&-s\\
1&wr&w^2s&-1&-wr&-w^2s\\
1&w^2r&ws&-1&-w^2r&-ws
\end{pmatrix}.
\]
}
The free phases occur in the last $3$ rows, in the same column positions in both halves of the matrix.

\begin{thm}
For $F_2\otimes_Q F_3$, every nonconstant connected dephased parameter family $E$ satisfies
\[
 G_E=G_P.
\]
Its first $4$ Jones dimensions are $(c_1,c_2,c_3,c_4)=(1,4,18,86)$.
\end{thm}
\begin{proof}
The closed coset generated by $E$ has positive dimension. There is only one mixed orbit for $(\mathbb Z_2,\mathbb Z_3)$, so $R_E=0$. In the Gram integral of \cite{bcf} let $S=1+u+v$ for independent Haar phases $u,v$. Then
\[
 ZZ^*=\begin{pmatrix}3&\bar S\\ S&3\end{pmatrix},\qquad
 c_k=\frac{1}{6} E\big((3+|S|)^k+(3-|S|)^k\big).
\]
Taking constant terms for $1\leq k\leq4$ gives $1,4,18,86$, equivalently the kagome walk counts.
\end{proof}

Reversing the factors now gives 3 blocks of size 2. In the same parameters the matrix is
{
\small\setlength{\arraycolsep}{3.2pt}
\[
D_6^{F_3,F_2;Q}=\begin{pmatrix}
1&1&1&1&1&1\\
1&-1&1&-1&1&-1\\
1&r&w&wr&w^2&w^2r\\
1&-r&w&-wr&w^2&-w^2r\\
1&s&w^2&w^2s&w&ws\\
1&-s&w^2&-w^2s&w&-ws
\end{pmatrix}.
\]
}
The adjacent pairs of rows now correspond to the $3$ outer labels.

\begin{thm}
For the full torus we have
\[
 c_k(F_3\otimes_Q F_2)=c_k(F_2\otimes_{Q^t}F_3)
\]
at every $k$. Every pullback of the first family preserves $3$ blocks of size $2$.
\end{thm}
\begin{proof}
The displayed blocks give the wreath product factorization. The formal trace integrals agree since $Tr((ZZ^*)^k)=Tr((Z^*Z)^k)$ for $k\geq1$, and dephased Haar phase arrays transpose into one another. The quantum groups of the 2 generic orientations are distinct by \cite{bcf}. Corollary \ref{dita-transpose} gives the same equality for each connected compact parameter family with its factors reversed.
\end{proof}

At a generic point of the first torus the maximal abelian cover of $K_{2,3}$ gives the honeycomb incidence matrix. The rooted law has an atom $2/3$ at 0 and the remaining part is obtained by translating and reflecting the radial distribution of the 3-step planar walk about $3$. Torsion parameters replace the infinite cover by finite quotients, including the cube, Heawood and Pappus examples of \cite{bcf}.

\section{Generation and intersection of torus groups}

In order $8$ consider $F_2\otimes_Q F_4$. Write the nonconstant row of $Q$ as $(1,q_1,q_2,q_3)$. For a winding $(q_1,q_2,q_3)=(z^a,z^b,z^c)$ the 2 Fourier tests are
\[
 -a+b-c\ne0,\qquad -b+i(a-c)\ne0 .
\]
They correspond to the rational orbit of $-1$ and the conjugate pair $i,-i$, respectively. For instance the coordinate circle $(z,1,1)$ passes both tests. To see the effect of combining parameter spaces, consider the 2 circles
\[
 C_1=(z,1,z),\qquad C_2=(z,z,1).
\]
They meet only at $(1,1,1)$. Their union is a connected parameter space with two loops.

\begin{thm}\label{dita-bouquet}
For $F_2\otimes_Q F_4$ we have $G_{C_1\cup C_2}=G_P$, while $G_x$ is a proper quantum subgroup of $G_P$ for every $x\in C_1\cup C_2$. The common Jones dimensions are
\[
 \begin{array}{c|rrrr}
 E&c_1&c_2&c_3&c_4\\ \hline
 C_1&1&6&40&280\\
 C_2&1&5&28&169\\
 C_1\cup C_2&1&5&28&167
 \end{array}
\]
in the first $4$ degrees.
\end{thm}
\begin{proof}
The first circle has only the $-1$ component, so $R_{C_1}$ is generated by $e_0-e_2$ and $e_1-e_3$. The second has only the $i,-i$ component, so $R_{C_2}$ is generated by $e_0-e_1+e_2-e_3$. Their intersection is zero and both block characters are trivial. Thus each entire circle, and hence each fiber on it, generates a proper quotient. Both circles together impose no lattice relation.

The corresponding dephased Gram rows on the dual quotients are $(1,U,1,U)$, $(1,U,UV,V)$ and $(1,U,V,W)$, with the distinct letters independent Haar phases. Inserting the row sum $S$ into $E((4+|S|)^k+(4-|S|)^k)/8$ gives the table. For example the respective values of $E|S|^4$ are $96,36,28$. The rooted law of the union therefore already differs from that of each loop in the displayed degrees.
\end{proof}

A connected family may have no single fiber with its group. We can nevertheless determine exactly how many fibers are needed. More generally a compact family can generate an infinite group even if every one of its fibers is finite. The distinction can be read on the same component tori.

For a compact set $E\subset P$ with $E\ne\emptyset$ put
\[
 S_\infty(E)=\{O:|\langle\pi_O(Q):Q\in E\rangle|=\infty\}.
\]
An orbit can belong to $S_\infty(E)$ even if every $\pi_O(Q)$ is torsion: their orders may be unbounded.

\begin{thm}\label{dita-finite-generators}
Let $E\subset P$ be compact, with $E\ne\emptyset$. Then $\operatorname{rank}L_E=\sum_{O\in S_\infty(E)}|O|$, and
\[
 G_E=G_F\ \text{for some finite }F\subset E
 \quad\Longleftrightarrow\quad
 S_\infty(E)=\bigcup_{Q\in E}I(Q).
\]
Thus each active orbit must have an infinite-order witness in $E$.
\end{thm}
\begin{proof}
The translation-invariant closed group $C(E)$ of Theorem \ref{dita-closure} has the same identity component as $R_E^{\perp}$. Its Lie algebra is a rational translation-invariant subspace, a sum of distinct mixed fields over $\mathbb Q$ after choosing its rational form. On component $O$ this Lie algebra is zero or the whole real space of $K_O$, since $K_O$ has no nontrivial translation-invariant rational subspace. The projection of $C(E)$ there is finite exactly when the original projected parameters generate a finite subgroup: translations act by finitely many automorphisms, and a finite sum of finite subgroups is finite. The fixed index reversals preserve each orbit. This proves the rank formula.

If $F$ is finite and every $\pi_O(Q)$, $Q\in F$, is torsion, then $\langle\pi_O(F)\rangle$ is finite. Thus every active orbit must occur at infinite order in a generating sample. Conversely, choose one witness per active orbit, adding a base point if the sample would be empty. The rank formula gives $R_E\subset R_F$ with $[R_F:R_E]<\infty$.

If $r\in R_F-R_E$, some block equation fails at a point $Q\in E$. Adjoining $Q$ gives $R_E\subset R_{F\cup\{Q\}}\subsetneq R_F$, so the remaining index drops by a factor of at least $2$. After at most $\lfloor\log_2[R_F:R_E]\rfloor$ further points we have lattice equality. The common base point then gives character equality as well.
\end{proof}

For a connected $E$, let $Q_0W$ be its smallest closed coset. A component moves on $W$ precisely when it takes more than one value on $E$. Its image there is connected and has more than one point, and hence is uncountable: a real continuous distance function from one of its points already takes an interval of values. A torus has only countably many torsion points. Thus every moving component has a witness in $E$. In this case the preceding bound simplifies to an exact criterion with no further points to adjoin.

\begin{cor}\label{dita-witnesses}
Let $E$ be connected and compact, with $S(W)\ne\emptyset$. For a finite set $F\subset E$ with $|F|\geq1$ we have
\[
 G_F=G_E\quad\Longleftrightarrow\quad S(W)\subset\bigcup_{Q\in F}I(Q).
\]
A set of at most $|S(W)|$ fibers suffices. For each support $S\ne\emptyset$, the bound is attained on a connected union of $|S|$ winding circles.
\end{cor}
\begin{proof}
If $F$ generates $G_E$, the rank formula forces each moving component to occur in some $I(Q)$ with $Q\in F$. Conversely, under this condition every $r\in R_F$ satisfies $r_O=0$ for $O\in S(W)$. Its block entries are constant on $Q_0W$, and evaluation at any $Q\in F$ gives their character. Hence $(R_F,\Phi_F)=(R_E,\Phi_E)$.

For sharpness take $E=\bigcup_{O\in S}W_O$ with $W_O$ a circle of support $\{O\}$ from Corollary \ref{dita-circles}. These circles share $1$, and $G_E=G_S$. Since $|I(Q)|\leq1$ for every $Q\in E$, at least $|S|$ points are needed.
\end{proof}

In order $8$ this gives a sharper form of the 2-circle example. A single infinite-order parameter on each loop suffices, and no choice of a single fiber works. In contrast, the compact parameter set $\{1\}\cup\{\exp(2\pi i/j):j\geq2\}$ on any one-entry circle has the full formal group. Its only accumulation point is $1$. All its fibers are finite and any finite selection generates a finite group. This supplies two distinct mechanisms by which a family can have a larger quantum group than each of its fibers. The compact countable example also explains why the connectedness hypothesis in the finite bound matters.

We next compare the groups on two subtori. Write $G_S$ for the embedded group of a subtorus through $1$ with active Fourier orbits $S\subset \mathrm{Orb}$. Such a group has trivial block character. In this section $S$ denotes a set of whole orbits, and we write
\[
 R_S=T\cap\bigoplus_{O\notin S} K_O,\qquad L_S=T/R_S.
\]
Thus $L_S$ is free abelian. The empty support gives the regular translation group $A\times B$ of the undeformed table. The full support gives the formal group. Between them there are two different operations we can perform on a pair of groups: generate a quantum subgroup from both, or take their intersection inside $S_{mn}^+$. The former reads off a union of supports. For the latter, integral arithmetic intervenes.

\begin{thm}\label{dita-meet}
For supports $S,U$ of subtori through $1$ we have
\[
 G_S\subset G_U\ \Longleftrightarrow\ S\subset U,\qquad
 \langle G_S,G_U\rangle=G_{S\cup U}.
\]
The intersection contains $G_{S\cap U}$ and has quotient datum $(R_S+R_U,1)$. More precisely,
\[
 0\longrightarrow D\longrightarrow T/(R_S+R_U)
 \longrightarrow L_{S\cap U}\longrightarrow0,\qquad
 D=R_{S\cap U}/(R_S+R_U).
\]
Here $D$ is the full torsion subgroup of the middle term, $|D|<\infty$ and $mnD=0$.
\end{thm}
\begin{proof}
In the common presentation $\Phi=1$, so the relations are $r=1$ for $r$ in the specified lattice. Consequently
\[
 G_S\subset G_U\ \Longleftrightarrow\ R_U\subset R_S
 \ \Longleftrightarrow\ S\subset U.
\]
The relations common to both groups form $R_S\cap R_U=R_{S\cup U}$. To intersect the groups we impose both sets of relations, hence use $R_S+R_U$. This sum is stable under both actions and its character is trivial.

Over $\mathbb Q$ the sum of the 2 kernels is the kernel for $S\cap U$. To control denominators put $M=mn$ and $e=\sum_{O\notin S}e_O$, using just the mixed orbits. The coefficients of $Me$ are rational algebraic integers, by the formula for a Fourier idempotent as a sum of characters. Thus $Me$ preserves $T$. For $r\in R_{S\cap U}$ we have
\[
 Mr=(Me)r+M(1-e)r\in R_S+R_U.
\]
Indeed the second summand only has components in $S$ outside $U$. This proves the bound, and $L_{S\cap U}$ is torsion-free by saturation of its defining lattice.
\end{proof}

In particular two disjoint supports generate groups with a finite intersection of order $mn|D|$. Rationally they have no common moving component, but their integral lattices can have a nontrivial common quotient. The example of the 2 loops in order $8$ computes both operations on the same pair of quantum groups.

For the circles $C_1,C_2$ of Theorem \ref{dita-bouquet}, start with $I_{\mathbb Z_4}$ and divide by $e_0-e_2,e_1-e_3$. The result is freely generated by $e_1-e_0$, and $e_0-e_1+e_2-e_3$ becomes $-2(e_1-e_0)$. Hence the intersection has exponent group $\mathbb Z_2$ and order $16$. Each individual torus is infinite, their join is the full formal quantum group, and their intersection still properly contains the undeformed translation group of order $8$. The parameter circles themselves intersect just at the undeformed point.

For $A=\mathbb Z_2$ and $B=\mathbb Z_n$ we can compute these intersections by taking the greatest common divisor over $\mathbb Q$ and then retaining the integer remainder information. Write $\Phi_d$ for the $d$th cyclotomic polynomial, and
\[
 P_n(X)=1+X+\ldots+X^{n-1},\qquad f_S(X)=\prod_{d\in S}\Phi_d(X)
\]
for a set of divisors $d>1$ of $n$. As before the divisor $d$ labels the mixed orbit belonging to the primitive $d$th roots.

\begin{prop}\label{dita-resultant}
Put $g=f_{S\cap U}$, $a=f_S/g$, $b=f_U/g$. The exponent group of $G_S\cap G_U$ is the additive group $L=\mathbb Z[X]/(f_S,f_U)$, with
\[
 \operatorname{rank}L=\deg g,\qquad
 L_{\rm tor}\simeq\mathbb Z[X]/(a,b),\qquad |L_{\rm tor}|=|\operatorname{Res}(a,b)|.
\]
The resultant has absolute value $1$ if either polynomial is a unit.
\end{prop}
\begin{proof}
Multiplication by $X-1$ identifies $\mathbb Z[X]/P_n$ with the augmentation ideal inside $\mathbb Z[X]/(X^n-1)$. Vanishing at all the roots of $f_S$ means divisibility by $f_S$ in $\mathbb Z[X]$, by monic division. This identifies the 2 relation lattices with the 2 principal ideals modulo $P_n$. Since $f_S$ divides $P_n$, their sum gives exactly the first quotient displayed in the statement.

Reduction modulo $g$ maps this quotient onto $\mathbb Z[X]/g$, a free abelian group of dimension $\deg g$. Its kernel consists of multiples of $g$ modulo $(ga,gb)$ and is identified by cancellation with $\mathbb Z[X]/(a,b)$. If $a$ is nonconstant, this last quotient is the cokernel of multiplication by $b$ on $\mathbb Z[X]/a$. Its determinant is the product of $b$ at the roots of the monic polynomial $a$, which gives the asserted order. The polynomials $a,b$ have disjoint roots.
\end{proof}

For $n=p^t$, choose singleton orbits $p^i,p^j$ with $1\leq i<j\leq t$. Modulo $\Phi_{p^i}$ one has $X^{p^{j-1}}=1$, hence
\[
 \Phi_{p^j}(X)=1+X^{p^{j-1}}+\ldots+X^{(p-1)p^{j-1}}\equiv p .
\]
Thus the 2 infinite circle groups have a finite common quantum subgroup with exponent group $(\mathbb Z_p)^{\phi(p^i)}$ and order $2n p^{\phi(p^i)}$. To see several different intersections within one fixed parameter torus, take $n=6$. The singleton supports $2$ and $3$ give just the undeformed group because $\Phi_3(-1)=1$. The supports $2$ and $6$ have an intersection of order $36$ because $\Phi_6(-1)=3$. For $3$ and $6$ the quotient by $\Phi_3$ turns $\Phi_6=X^2-X+1$ into $-2X$, with $X$ a unit, giving exponent group $(\mathbb Z_2)^2$ and intersection order $48$. All 3 pairs have disjoint supports.

The finite ambiguity in the intersection has a geometric interpretation. Use the reflected angle convention of Section 2 to identify the dephased parameter torus with $\widehat T$ by $\langle r,\theta\rangle=\sum_{ib}r_{ib}\theta_{ib}$ in turns. This is a perfect integral pairing, since pairing $t_{ib}$ with a dephased array reads off its $(i,b)$ entry. Let $W_S$ be the largest connected parameter torus with support $S$.

\begin{cor}\label{dita-dual}
We have $\widehat{L_S}=W_S$ in the reflected coordinates. The Gram integral for $G_S\cap G_U$ uses Haar measure on $W_S\cap W_U$, where
\[
 (W_S\cap W_U)^0=W_{S\cap U},\qquad
 (W_S\cap W_U)/W_{S\cap U}\simeq\widehat D
\]
with $D$ as in Theorem \ref{dita-meet}.
\end{cor}
\begin{proof}
The pairing with $T$ kills all row and column terms. Distinct orbit spaces are orthogonal since each Galois orbit is closed under conjugation. Thus $W_S=R_S^{\perp}$: saturation makes this annihilator connected. Now $(R_S+R_U)^{\perp}=W_S\cap W_U$, and dualizing the sequence of Theorem \ref{dita-meet} gives the component group.
\end{proof}

This duality also identifies a distinction at the common parameters. In order $8$ the maximal parameter tori for our two supports are $(z,1,z)$ and $q_2=q_1q_3$. They meet in the undeformed point and $(-1,1,-1)$. At the second point the matrix differs from the undeformed table by the row permutation $(i,a)\to(i,a+2i)$ of $\mathbb Z_2\times\mathbb Z_4$. This is a group automorphism, so it leaves the embedded regular translation group invariant. Consequently the group generated by their common parameter values still has order $8$, whereas the common quantum subgroup of the 2 torus models has order $16$.

Translation of just one of these loops also changes the answer. Put $C_2(\eta)=(z,\eta z,1)$ and $v=e_0-e_1+e_2-e_3$. For $d=o(\eta^4)<\infty$, the relation lattice is $d\mathbb Zv$ and $\Phi(dv)=(1,\eta^{2d})$. Indeed the single surviving direction acts in the second block by the alternating phases $\eta^{2},\eta^{-2}$ up to their order, as in \cite{higher}. For $o(\eta^4)=\infty$ the lattice is zero. In the finite case the first extra moment occurs at degree $4d$, with excess $\binom{2d}{d}^2/2$ by Theorem \ref{dita-shortest}. In particular $C_2(1)$ and $C_2(i)$ have identical rooted laws in every degree, and opposite block signs on $v$. Their union retains $2\mathbb Zv$ with trivial sign. Thus its first extra moment above the full torus is at degree $8$, even though each of its components already differs at degree $4$.

There are further ways to obtain the full Gram law within a small neighborhood. On the $2$-phase Fourier torus of order $6$, the curve with angles $(r\cos t,r\sin t)$ has the full kagome law for every $r>0$ by Theorem \ref{circle-test}. Here the undeformed tensor product at its center has the finite translation group.

Taking $F_3$ in both positions gives the triangular lattice family of order 9.
{
\small\setlength{\arraycolsep}{3.2pt}
\[
D_9^{F_3,F_3;Q}=\begin{pmatrix}1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 & 1\\ 1 & w & w^2 & 1 & w & w^2 & 1 & w & w^2\\ 1 & w^2 & w & 1 & w^2 & w & 1 & w^2 & w\\ 1 & q_{1} & q_{2} & w & wq_{1} & wq_{2} & w^2 & w^2q_{1} & w^2q_{2}\\ 1 & wq_{1} & w^2q_{2} & w & w^2q_{1} & q_{2} & w^2 & q_{1} & wq_{2}\\ 1 & w^2q_{1} & wq_{2} & w & q_{1} & w^2q_{2} & w^2 & wq_{1} & q_{2}\\ 1 & q_{3} & q_{4} & w^2 & w^2q_{3} & w^2q_{4} & w & wq_{3} & wq_{4}\\ 1 & wq_{3} & w^2q_{4} & w^2 & q_{3} & wq_{4} & w & w^2q_{3} & q_{4}\\ 1 & w^2q_{3} & wq_{4} & w^2 & wq_{3} & q_{4} & w & q_{3} & w^2q_{4}\end{pmatrix}.
\]
}
The dephased parameter array has $4$ independent entries $q_1,\ldots,q_4$.

\begin{thm}
For $F_3\otimes_Q F_3$ there are $4$ embedded groups on subtori through $1$. The full model has
\[
 (c_1,c_2,c_3,c_4)=(1,5,29,181),
\]
and $F_3\otimes_Q F_3\sim F_9$ at $Q_{ab}=e^{2\pi iab/9}$.
\end{thm}
\begin{proof}
Simultaneous conjugation on the $4$ mixed character pairs has $2$ orbits, represented by $(w,w)$ and $(w,\bar w)$. Corollary \ref{dita-circles} gives the count. The full phase torus gives the constant term of $Tr((ZZ^*)^k)/9$, with $Z$ dephased of size $3$ by $3$; evaluation through degree 4 gives the values above \cite{bcf,higher}. The common block indicator survives under every restriction. The cyclic specialization is the usual mixed-radix factorization of the Fourier exponent.
\end{proof}

\section{Specialization at roots of unity}

Burstein \cite{bur} described the group-type subfactors associated to twisted tensor products of Fourier matrices of finite abelian groups. For the quantum group, fix a winding $W$ through $1$. At an infinite-order phase its group is $G_W$, while at $z\in\mathbb T[\infty]$ the group $G_z$ is finite. We now compute $|G_z|$ as a function of $h=\operatorname{ord}(z)$. The Smith form of one integer matrix will give all the orders at once.

Write the parameter array as $Q_{ib}(z)=z^{a(i,b)}$, let $\beta(j,b)=a(-j,b)$, and for $r\in T$ put $v=r*\beta$. Define an integer linear map $M_\beta:T\to\mathbb Z^{(m-1)(n-1)}$ by
\[
 (M_\beta r)_{he}=v(h,e)-v(h,0)-v(0,e)+v(0,0),\qquad h,e\ne0.
\]
Put $R=\ker M_\beta$, $L=T/R$ and $\rho=\operatorname{rank}L$. Write $d_1,\ldots,d_\rho$ for the positive Smith invariant factors of $M_\beta$. Thus in suitable integral bases the nonzero part of the map is diagonal with entries $d_j$, where $d_j$ divides $d_{j+1}$. In the following the phase has order $h$, including the choice $h=1$.

\begin{thm}\label{dita-smith}
On the winding circle the generic relation lattice is $R$. At a primitive $h$th root the exponent group is
\[
 T/R_h\simeq\bigoplus_{j=1}^\rho\mathbb Z_{\,h/\gcd(h,d_j)},\qquad
 |G_h|=mn\prod_{j=1}^\rho \frac h{\gcd(h,d_j)} .
\]
If $h$ is coprime to all $d_j$, then $R_h=R+hT$, the block character is trivial, and $T/R_h=L/hL$. In this case the entire cyclic parameter set $\mathbb Z_h$ generates the same embedded group as one primitive root.
\end{thm}
\begin{proof}
For $v=r*\beta$ the margins vanish, so $M_\beta r=0$ exactly when $v=0$. At $z=e^{2\pi i u/h}$, with $\gcd(u,h)=1$, the scalar test gives
\[
 r\in R_h\ \Longleftrightarrow\ uM_\beta r=0\bmod h
 \ \Longleftrightarrow\ M_\beta r=0\bmod h .
\]
Hence $T/R_h=\operatorname{im}(M_\beta\bmod h)$. Smith form gives the cyclic summands, and Theorem \ref{dita-gram} gives the order. The block character on $r\in R_h$ takes the value $z^{v(0,0)-v(j,0)}$ at $j$, recording the embedding even at exceptional primes.

At coprime orders the diagonal presentation gives $R_h=R+hT$. An element of $R$ has $v=0$, and $hT$ acts by $1$ throughout $\mathbb Z_h$. Consequently the character is trivial and the same relations work at all the $h$th roots; the primitive root supplies the converse.
\end{proof}

For each winding the order therefore equals $mn h^\rho$ times a periodic function of $h$. Its period divides the largest $d_j$ when $\rho>0$. There is a direct finite-field version which avoids Smith reduction when only prime orders are in question. Take $p$ not dividing $mn$ and use the roots of unity of the factor groups in $\overline{\mathbb F}_p$. The differences map $v\to(v(h,e)-v(h,0)-v(0,e)+v(0,0))$ is an isomorphism on zero-margin arrays in characteristic $p$, since one can divide by $m,n$ when centering. Fourier transform in this field is also invertible. Thus
\[
 |G_p|=mn\,p^{\,\rho_p},\qquad
 \rho_p=\#\{(\chi,\psi):\chi,\psi\ne1,\ \widehat\beta(\chi,\psi)\ne0
                     \text{ in }\overline{\mathbb F}_p\}.
\]
An active complex component can lose some of its Fourier coordinates after reduction. For example take $A=\mathbb Z_2$, $B=\mathbb Z_4$ and free parameter row $(1,z,z^2,1)$. The characteristic-zero tests at $-1,i,-i$ are all nonzero. Modulo $5$, the parameters have winding polynomial $X+2X^2$. Of the primitive fourth roots $2,3$ in $\mathbb F_5$, the first is a zero and the second is not. The root $-1$ survives. Hence the group has order $8\cdot5^2$ at a primitive fifth root, although the winding has generic rank $3$ and $5$ is coprime to the matrix order. This prime exception comes from the winding itself.

Fix a prime $l$ coprime to every $d_j$. At $h=l^j$ we have $R_h=R+l^jT$, $\Phi_h=1$ and $T/R_h=L/l^jL$. Since $\bigcap_{j\geq1}l^jL=0$, the increasing groups $G_{l^j}$ generate $G_W$. In each degree $k$ the spaces $P_k(G_{l^j})$ decrease to $P_k(W)$ and stabilize in finite dimension. This gives a finite-group approximation for every support realized by a winding.

For several independent winding parameters one may specialize them all to the finite subgroup of $h$th roots. Here the block scalar has to agree with the value at the identity, so one obtains a slightly different integer map. If the exponent arrays are $\beta_s$, set
\[
 (N r)_{sje}=(r*\beta_s)(0,e)-(r*\beta_s)(j,e)
\]
for all $s,j,e$. On the finite parameter grid, all relations have trivial block character. A relation $r$ holds precisely when every entry of $Nr$ vanishes modulo $h$, since the coordinates of the grid can be varied separately. The resulting exponent group is the image of $N$ modulo $h$, so its invariant factors follow from the same Smith formula. Over $\mathbb Q$ its kernel is the lattice kernel of the full torus after scalar extension. At orders coprime to its nonzero Smith factors this construction too gives $L/hL$. In particular two distinct windings, or a torus and one circle within it, with the same support give exactly the same embedded finite quantum group for all orders coprime to the 2 finite lists of invariant factors. For a single primitive specialization use $M_\beta$ for its list. This comparison uses $L=T/R$ in its given presentation, so it identifies the fundamental actions as well as the group orders.

Finite parameter sets already distinguish the group generated by a matrix at one primitive root from the group generated by its conjugates and the undeformed table. The calculation on the entire parameter grid is especially simple. Denote by $P[h]$ the dephased arrays with entries in $\mathbb Z_h$. We multiply these entries as phases. In the exponent group below we add their exponents modulo $h$.

\begin{thm}\label{dita-grid}
Let one free entry run through $\mathbb Z_h$, fixing every other entry at $1$. This cyclic family generates exactly the embedded quantum group of the full grid $P[h]$. Its block character is trivial, its exponent group is
\[
 (\mathbb Z_h)^{(m-2)(n-1)}
 \ \oplus\ 
 (\mathbb Z_{h/\gcd(h,m)})^{n-1},
\]
and its order is $mn\,h^{(m-1)(n-1)}/\gcd(h,m)^{n-1}$.
\end{thm}
\begin{proof}
The translates of a point mass include all point masses, whose classes generate the quotient of phase arrays by row and column terms. Hence the translation closure of the cyclic parameter subgroup is precisely $P[h]$. Theorem \ref{dita-closure} now gives the same annihilator for both families and trivial scalars for both.

To compute $I_A P[h]$, write $U_A=\mathbb Z[A]/\mathbb Z\sum_{a\in A}a$, and define $U_B$ in the same way. The ordinary integral lattice of phase arrays modulo row and column terms is $U_A\otimes U_B$. Both factors are free, and reduction modulo $h$ identifies this lattice with $P[h]$ by sending an array to its angles divided by $h$. In $U_A$ the image of the augmentation ideal has cyclic quotient of order $m$: all $a$ are identified and their sum becomes $m$ times a single generator. Its inclusion thus has Smith factors $1$ with multiplicity $m-2$, and $m$ once. Tensoring with the $n-1$ free directions of $U_B$ and reducing modulo $h$ gives the displayed group for $I_A P[h]$. A finite abelian group has the same invariant factors as its dual, which is the exponent group. The order follows.
\end{proof}

The dependence on the outer size $m$ accounts for the 2 different answers in order $6$. More generally the orders of the 2 full grids in reversed orientations agree exactly when $\gcd(h,m)^{n-1}=\gcd(h,n)^{m-1}$. On passing to the full connected parameter torus the distinction disappears in every rooted moment. For a finite subgroup the distinction can persist even when each point in one orientation has the same rooted law as its transposed parameter point.

Instead of fixing a winding, we can fix the phase order and count all the possible groups on the grid. Even two formal models with the same Gram law can have different distributions of the orders of their quantum groups at these parameters. Choose a prime $l$ not dividing $mn$ and a primitive $l$th root $w_l$. Write $Q_{ib}=w_l^{a(i,b)}$. Its reflected exponent array $\beta$ is now a dephased matrix over $\mathbb F_l$. Work with the character pairs of $A,B$ in $\overline{\mathbb F}_l$. The map
\[
 (\chi,\psi)\ \longrightarrow\ (\chi^l,\psi^l)
\]
permutes the mixed pairs. Write $\mathrm{Orb}_l$ for its orbits, and $f_O=|O|$. These orbits can be smaller than the rational orbits which govern continuous subtori.

\begin{thm}\label{dita-gridcount}
Put $r(Q)=\log_l(|G_Q|/(mn))$ on the grid $P[l]$. The polynomial counting the fibers of each order is
\[
 \sum_{Q\in P[l]} t^{r(Q)}
       =\prod_{O\in \mathrm{Orb}_l}
                   \big(1+(l^{f_O}-1)t^{f_O}\big).
\]
There are exactly $2^{|\mathrm{Orb}_l|}$ distinct embedded fiber groups on the grid. Each is determined by the list of nonvanishing mixed Fourier components of its exponent array. The proportion of points generating the group of the whole grid is $\prod_O(1-l^{-f_O})$.
\end{thm}
\begin{proof}
Over $\mathbb F_l$, double centering removes the row and column terms because $l\nmid mn$. Conversely, anchoring a mixed array at the first row and column gives the unique dephasing with that mixed part. The finite Fourier transform therefore identifies the space of dephased exponents with
\[
 \prod_{O\in \mathrm{Orb}_l}\mathbb F_{l^{f_O}} .
\]
One field value determines the coefficients on its orbit by Frobenius, and Fourier inversion gives an array over $\mathbb F_l$. Thus uniform counting on the full grid makes these field coordinates independent and uniform.

The scalar relation at the point is exactly $r*\beta=0$ on this mixed summand modulo $l$: after taking anchored differences the inverse centering is valid since $mn$ is a unit. Its kernel is zero in each field where the coordinate of $\beta$ is nonzero and is the whole field elsewhere. Moreover all scalar block phases are trivial, since the centered product is zero. Thus the embedded group is specified by its support; two supports give distinct inverse-image lattices in $T$. A field coordinate has one zero value and $l^{f_O}-1$ nonzero values. Multiplying the counts proves the polynomial. By Theorem \ref{dita-grid}, full support gives the group of the complete grid, of order $mn\,l^{(m-1)(n-1)}$.
\end{proof}

For $F_2\otimes_Q F_4$ and $l=3$ the Frobenius orbits have sizes $1,2$, while for $F_2\otimes_Q W_4$ they all have size $1$. Thus the generating polynomials are respectively
\[
 1+2t+8t^2+16t^3,\qquad 1+6t+12t^2+8t^3.
\]
In each example the number of grid points is $27$ and the group of the full grid has order $216$. It is generated by one fiber at $16$ parameters in the cyclic case and at $8$ in the Walsh case. At primes $l=1\bmod4$ the 2 counting polynomials coincide, since all fourth roots then lie in $\mathbb F_l$. At every prime $l=3\bmod4$ the full proportions are $(1-1/l)(1-1/l^2)$ and $(1-1/l)^3$, respectively. Passing to the full connected parameter torus erases this distinction from the rooted law.

For a prescribed subtorus $W$, its finite grid is a subspace of the full grid over $\mathbb F_l$. The field coordinates need no longer be independent. There is still an exact count using only dimensions of projections. Let $V$ denote the image of $W[l]$ under the Fourier coordinates of Theorem \ref{dita-gridcount}, let $d=\dim W$, and let $S_V$ be the set of fields on which $V$ has nonzero projection. For $J\subset S_V$ let $d_J=\dim_{\mathbb F_l} \operatorname{pr}_J V$.

\begin{cor}\label{dita-subcount}
On $W[l]$ the number of generating fibers is
\[
 \#\{Q\in W[l]:G_Q=G_{W[l]}\}
 =\sum_{J\subset S_V}(-1)^{|J|}l^{d-d_J}.
\]
Their proportion is at least $1-|S_V|/l$. Hence a generating fiber exists for $l>(m-1)(n-1)$ with $l\nmid mn$.
\end{cor}
\begin{proof}
All block characters are trivial, and intersecting relation lattices takes the union of supports. For $O\in S_V$ put $Z_O=\{Q\in W[l]:\pi_O(Q)=0\}$, using the field coordinate on the grid. A single $Q$ generates exactly when $Q\notin\bigcup_O Z_O$. Since $|\bigcap_{O\in J}Z_O|=l^{d-d_J}$, inclusion-exclusion gives the count. Each $Z_O$ has proportion at most $1/l$, which gives the lower bound also when $S_V$ is empty.
\end{proof}

One can also keep the residue characteristic fixed and let the phase order be $l^a$. For clarity we give the complete grid formula. It shows which effects persist through all powers of a good prime.

\begin{prop}\label{dita-powers}
For a positive integer $a$ and $l$ prime to $mn$, put $r_a(Q)=\log_l(|G_Q|/(mn))$ on $P[l^a]$. Then
\[
 \sum_{Q\in P[l^a]}t^{r_a(Q)}
 =\prod_{O\in \mathrm{Orb}_l}
       \left(1+\sum_{j=1}^a
          (l^{j f_O}-l^{(j-1)f_O})t^{j f_O}\right).
\]
There are $(a+1)^{|\mathrm{Orb}_l|}$ distinct embedded groups on this grid. The proportion generating the whole grid is the same as for $a=1$.
\end{prop}
\begin{proof}
Put $D=\mathbb Z_{l^a}$. The mixed group ring over $D$ decomposes into factors indexed by the same Frobenius orbits. Here is a direct justification. The projections onto the fields modulo $l$ are orthogonal idempotents. In a commutative ring idempotents lift uniquely across a nilpotent ideal: if $e^2-e$ vanishes modulo $l^j$, correct $e$ modulo $l^{j+1}$ using the inverse of $2e-1$, which is a unit. Induction lifts the orthogonal idempotents and their sum. Each factor is a direct summand of a free $D$-module and is free of rank $f_O$. Indeed a lift of a residue basis spans by successive reduction in powers of $l$; applied to all the factors together these lifts are a basis since their reduction is invertible. Every nonzero element of a factor is $l^{a-j}$ times a unit for a unique $1\leq j\leq a$: in a free basis factor out the highest common power of $l$, then use that every nonzero residue in the field is invertible and the kernel of reduction is nilpotent.

Multiplication by such an element has image of size $l^{j f_O}$ and kernel $l^j$ times the factor. There are exactly $l^{j f_O}-l^{(j-1)f_O}$ elements of this type. Zero gives image of size $1$. Double centering is invertible on the mixed tests over $D$ just as over the field. Thus the independent truncated valuations specify the relation lattice and the character is trivial. Summing the choices proves the formula. A point generates the entire grid precisely when every chosen element is a unit, which is already decided modulo $l$.
\end{proof}

At a prime dividing the size of the Fourier factors the field decomposition used in the counting theorem can disappear entirely. We give one class where the largest possible fiber and its frequency are still explicit. Take cyclic groups of orders $m=p^a$ and $n=p^b$ for the same prime $p$, and use parameters of order dividing $p$. Set $u=x-1$, $v=y-1$. The group ring in this characteristic is
\[
 B_p=\mathbb F_p[u,v]/(u^m,v^n),
\]
since $(1+u)^m=1+u^m$ and likewise for $v$. Regard the dephased reflected exponent array $\beta$ as an element of $B_p$ in the original group basis.

\begin{thm}\label{dita-bad}
Let $m=p^a,n=p^b$ and $Q\in P[p]$. Then $|G_Q|=mn\,p^{d(Q)}$ with $d(Q)=\dim_{\mathbb F_p}(u^2v^2\beta B_p)$. For $m,n>2$,
\[
 \max_Q d(Q)=(m-2)(n-2),\qquad
 \Pr\{d(Q)=(m-2)(n-2)\}=1-1/p
\]
under uniform counting measure. If $\min(m,n)=2$, every fiber has order $mn$. If $m>2$, exactly $2$ fibers are needed to generate $G_{P[p]}$.
\end{thm}
\begin{proof}
Reduction of $T$ in the group ring is $uvB_p$; the natural injection survives reduction since the zero-margin arrays have an integral complement. For a residue array $F$, vanishing of every anchored mixed difference is equivalent to $uv F=0$. Indeed consecutive differences in the 2 cyclic indices are zero exactly when differences between any pair of rows are constant in the column, by summation around the cycles. Thus the image of the scalar relation test on $T$ has dimension $\dim u^2v^2\beta B_p$. Applying the group order formula gives the first assertion.

For $m,n>2$ the dimension is that of $(\beta)$ in $\mathbb F_p[u,v]/(u^{m-2},v^{n-2})$. It attains $(m-2)(n-2)$ exactly when $\beta$ is a unit, that is, $\beta(0,0)\ne0$. In the original group basis $\beta(0,0)$ is the sum of the dephased exponents. This is a nonzero linear functional, uniform on $\mathbb F_p$ for the full grid, hence nonzero with probability $(p-1)/p$. At $m=2$ or $n=2$ the ideal $u^2v^2\beta B_p$ vanishes.

By Theorem \ref{dita-grid} the exponent dimension on the full grid is $(m-2)(n-1)$. For $m>2$ it strictly exceeds the largest dimension at a point, including when $n=2$.

On the other hand take the undeformed table and a point with just one coordinate a primitive $p$th root. Their smallest closed parameter coset is the entire cyclic subgroup on that coordinate. Theorem \ref{dita-grid} gives the full grid group there, so these 2 fibers suffice.
\end{proof}

For $m=n=p=3$ there are $81$ parameters. At $27$ of them the group has order $9$, and at $54$ it has order $27$. The group generated by the grid has order $81$. This illustrates the difference between good primes, where the complete grid always has a single generating point, and the common prime in these 2 cyclic groups, where the second point contributes information that is absent from every individual group order.

Finite subgroups on that same circle allow an exact comparison with the full formal model. We take all the other entries equal to $1$. Write $g_h(a)=h/\gcd(h,a)$.

\begin{thm}\label{dita-torsion}
Let the one free phase $z$ have order $h$, and put $g_h(a)=h/\gcd(h,a)$. Then
\[
 |G_z|=mn\,h^{(m-2)(n-2)}g_h(m)^{n-2}g_h(n)^{m-2}g_h(mn).
\]
If $\gcd(h,mn)=1$, we have $(R_z,\Phi_z)=(hT,1)$, $|G_z|=mn\,h^{(m-1)(n-1)}$, and
\[
 c_k(z)-c_k(P)=
 \begin{cases}0&1\leq k<2h,\\(m-1)(n-1)&k=2h,\end{cases}
\]
where $P$ is the full parameter torus.
\end{thm}
\begin{proof}
Write the phase as $e^{2\pi i u/h}$ with $u$ invertible modulo $h$. Identify the subgroup of $\mathbb R/\mathbb Z$ generated by $1/h$ with $\mathbb Z_h$ by sending $j/h$ to $j$. In these coordinates $F_Q$ is $u$ times a translate of $r$ modulo $h$. A block is scalar at every $h'\in A$ precisely when all anchored mixed differences of this array vanish. Translation on $T$ and multiplication by $u$ are invertible modulo $h$. On one augmentation ideal the difference map sends $v$ to $(v_j-v_0)_{j\ne0}$. Its matrix on the basis $e_j-e_0$ is $I+J$, of size $m-1$ on $A$. Its cokernel is cyclic of order $m$: the image consists of the vectors whose coordinate sum is divisible by $m$, since $v_0$ equals minus that sum divided by $m$. The analogous statement holds on $B$. The mixed difference map is their tensor product. Integer changes of basis thus give a diagonal presentation with entries $1,m,n,mn$ of respective multiplicities $(m-2)(n-2),n-2,m-2,1$. Reduction modulo $h$ gives the index of the relation lattice and proves the order formula. In the coprime case this map detects every entry of $r$ modulo $h$, so the lattice is $hT$ and its block phases are $1$.

Expand the Gram trace of Theorem \ref{dita-gram} in closed alternating walks of length $2k$ starting on the $A$ side. The signed edge counts $v_{ib}$ have zero margins. Their character exponent $\sum_{ib}v_{ib}t_{ib}$ is therefore the array $v$ itself. The full torus retains $v=0$, and the finite model retains $v\in hT$.

A nonzero zero-margin integer array has positive mass at least $2$. Equality requires an oriented rectangle with entries $1,-1,1,-1$. Since a walk has only $k$ positive steps, a new contribution needs $k\geq2h$. At $k=2h$ the walk goes around one rectangle $h$ times, with no cancelling steps. Each rectangle has $2$ orientations and $2$ starting rows. Thus
\[
 c_{2h}(z)-c_{2h}(P)
 =\frac{4}{mn}\binom m2\binom n2=(m-1)(n-1),
\]
where the factor $1/(mn)$ comes from the normalized Gram trace.
\end{proof}

In the coprime case the entire cyclic parameter set of $h$th roots has the same quotient as one primitive root: each fiber relation for $hT$ has scalar $1$ throughout the set, and the primitive root forces precisely $hT$. Thus, even using only finite parameter sets, one recovers any prescribed initial segment of the formal law with an exact first discrepancy.

The preceding finite groups describe an untranslated winding. On a translated circle the exceptional fibers can themselves be infinite. Fix the translate and an exceptional point $Q_*$ on it, and use this point as the origin of the parametrization, so that $Q(z)=Q_* z^a$ entrywise. Let $R_*$ be its point lattice and $R$ the common lattice on the circle. Put $\delta=\operatorname{rank}L_E-\operatorname{rank}L_{Q_*}>0$. By Theorem \ref{dita-strata}, every $Q(\zeta)$ with $\zeta$ a root of unity has the same rank as $Q_*$. The question is what varies along this entire exceptional class.

\begin{thm}\label{dita-exclass}
There is an integer $b\geq1$ depending on the marked circle such that for every primitive $h$th root $\zeta$, $(h,b)=1$, the relation lattice and the exponent group satisfy
\[
 R_{Q(\zeta)}=R+hR_*,\qquad
 0\longrightarrow(\mathbb Z_h)^\delta\longrightarrow L_{Q(\zeta)}
      \longrightarrow L_{Q_*}\longrightarrow0 .
\]
The block character is the restriction of the character at $Q_*$ to this lattice. For any prime $l$ not dividing $b$, the embedded groups at primitive $l^j$th roots form an increasing sequence which generates $G_E$. Every one of them has strictly smaller exponent rank than $G_E$.
\end{thm}
\begin{proof}
The saturation $U$ of $R_*$ in $T$ depends only on the list of components where $\pi_O(Q_*)$ is torsion. Multiplication by a torsion array preserves this list, so any relation at $Q(\zeta)$ already belongs to $U$. On $U$ the anchored mixed differences at $Q_*$ take values in a finite group: some multiple of $U$ belongs to $R_*$. Take the exponent of $U/R_*$ as a first factor of $b$. The corresponding differences at $z^a$ are $uM_\beta/h$ in turns when $\zeta=e^{2\pi i u/h}$. Since the 2 groups of denominators are coprime, the 2 sets of differences cancel only when they vanish separately. Thus a relation must belong to $R_*$ and satisfy $M_\beta r=0$ modulo $h$.

Over the integers the kernel of $M_\beta$ on $R_*$ is $R$. Include its nonzero Smith factors on this domain in $b$. The resulting modular kernel is $R+hR_*$, proving the first formula. The quotient $R_*/R$ is free of rank $\delta$ because it is the image of an integer matrix. Reduction modulo $h$ and the natural map onto $T/R_*$ give the exact sequence.

On $R$ all winding exponents of block entries vanish; on $hR_*$ they are multiples of $h$. Hence the remaining block character agrees with the one at $Q_*$. As $h$ runs through powers of $l$ the lattices decrease to $R$ and the characters agree on their overlaps. This gives containment of the embedded groups and identifies the quotient datum on their join. Its character on $R$ is exactly the family character.
\end{proof}

In the order $8$ example $(z,\eta,1)$, mark $z=\eta$. All points $z=\eta\zeta$ in the exceptional class have rank $2$, and the generic rank is $3$. At good orders $h$ the abelian exponent group at $\eta\zeta$ maps onto that at $\eta$ with cyclic kernel of order $h$. Thus the rank deficit is constant everywhere on this dense exceptional set, while the finite part of the group keeps changing. An increasing sequence of these rank-$2$ groups generates the rank-$3$ group of the circle. On a circle through $1$ the same limiting construction starts with finite groups.

At any fixed tensor degree the infinitely many possible changes have a finite description. On the winding with base point $Q_0$, take a signed circulation $v$ of a closed bipartite walk of length $2k$. Its block-scalar equations have the form
\[
 z^{(M_\beta v)_{je}}=c_{je}(v),\qquad
 c_{je}(v)=\exp\!\left(-2\pi i
 [F_{Q_0}(j,e)-F_{Q_0}(j,0)-F_{Q_0}(0,e)+F_{Q_0}(0,0)]\right).
\]
Changing the angle lifts leaves these congruences unchanged. If all the integer exponents vanish, the solution set is empty or the whole circle. Otherwise let $g$ be their greatest common divisor. For any one solution $z_0$, the remaining solutions form $z_0\mathbb Z_g$, by B\'ezout's identity. Each contributing walk can therefore be found by a finite enumeration on the graph.

\begin{prop}\label{dita-level}
Let $W_k$ be the closed walks of length $2k$ starting on the $A$ side and let $v(w)$ be the circulation of $w$. On any translated winding $E$,
\[
 c_k(Q)-c_k(E)=\frac1{mn}\#\{w\in W_k:v(w)\in R_Q-R_E\}.
\]
The exceptional phases form the union of the finite solution cosets above for the walks with $v(w)\notin R_E$.
\end{prop}
\begin{proof}
A circulation $v$ contributes at $Q$ exactly when $v\in R_Q$. If its tests hold identically then $v\in R_{Q_0}$ and $M_\beta v=0$. The zero margins imply $v*\beta=0$, so $v\in R_E$. Subtracting the Gram integrals thus retains precisely the walks with $v\in R_Q-R_E$. Each has a finite solution set, and there are only finitely many walks in degrees $1,\ldots,k$.
\end{proof}

The finite sets at fixed degree and the dense torsion classes describe two different orders of quantification. Given a degree, a small arc avoiding a finite list has its generic Jones space throughout; equality of dimensions suffices because the common space is contained in every fiber space. Given the circle, every neighborhood of an exceptional point also contains infinitely many exceptional points, with the first differing degree unbounded there. Indeed any open interval meeting a torsion class contains infinitely many members, and the union of the exceptions in finitely many degrees is finite.

\section{Jones moments and winding energy}

Let $A=\mathbb Z_2$, $|B|=n$ and $R=R_E\subset I_B$. In the notation of Section 3, put $Z_b=\gamma(e_b-e_0+R)$. The Gram eigenvalues and the unrestricted moments are
\[
 \lambda_\pm=n\pm\Big|\sum_b Z_b\Big|,\qquad c_k^{\rm form}=c_k(R=0).
\]
Which $k$ first distinguishes $R$ from the formal model?

\begin{thm}\label{dita-shortest}
If $R\ne0$, the first $k$ with $c_k(E)>c_k^{\rm form}$ is $k=\min_{0\ne v\in R}\sum_b|v_b|$. Write this minimum as $2j$. The excess in that degree is
\[
 c_{2j}(E)-c_{2j}^{\rm form}
 =\frac1n\sum_{\substack{v\in R\\\|v\|_1=2j}}
       \frac{(j!)^2}{\prod_b v_b^+!\,v_b^-!},
\]
where $v_b^+=\max(v_b,0)$ and $v_b^-=\max(-v_b,0)$.
\end{thm}
\begin{proof}
Expanding $|\sum_b Z_b|^{2l}$ gives pairs of words with content vectors $a,b'$ of mass $l$. Character orthogonality keeps exactly $v=a-b'\in R$. We have $\sum_b v_b=0$ and $\|v\|_1\leq 2l$. If $l=j$ and $v\ne0$, minimality forces equality, hence $a=v^+$ and $b'=v^-$. The numbers of orders of these 2 contents are $j!/\prod_b v_b^+!$ and $j!/\prod_b v_b^-!$. In $\lambda_+^k+\lambda_-^k$ the odd powers cancel. At $k=2j$ the top power has coefficient $2$, which becomes $1/n$ after Gram normalization.
\end{proof}

Orient the edges of the complete bipartite graph on $A,B$ from $A$ to $B$. The signed traversal count of a closed walk is a circulation:
\[
 T=\{(v_{ib})\in\mathbb Z^{A\times B}:
             \textstyle\sum_i v_{ib}=0,\ \sum_b v_{ib}=0
             \ \text{in each column and row}\}.
\]
The edges in the first row and first column form a spanning tree, and the remaining edges give the fundamental cycles $t_{ib}$. Thus $L_E=T/R_E$ is the group of covering translations and $\widehat{L_E}$ is the group of Gram variables. We will use the length of a walk to locate the first change in the moments.

If $v$ is a nonzero circulation, write $b(v)$ for the number of connected components of its support as a graph on the incident vertices only. Put
\[
 d(v)=\frac{1}{2}\sum_{ib}|v_{ib}|+b(v)-1 .
\]
This number retains the cost of joining disconnected parts of the circulation. It gives a formula which works for all sizes of both Fourier factors.

\begin{thm}\label{dita-flow}
Suppose two Fourier models on the same pair of factors have relation lattices $R\subsetneq R'$. The first degree at which their Jones dimensions differ is
\[
 k=\min_{v\in R'-R}d(v).
\]
In this degree the model with lattice $R'$ has the larger dimension, irrespective of the block characters.
\end{thm}
\begin{proof}
A walk $w$ of length $2k$ starting on the $A$ side gives a signed edge count $v(w)\in T$. Its Gram contribution is $\int_{\widehat{T/R}}\gamma(v(w)+R)\,d\gamma=\delta_{v(w)+R,0}$. Thus the first discrepancy is the length of the shortest contributing walk with $v(w)\in R'-R$, measured in pairs of steps. We compute this length for each $v\ne0$.

Give edge $(i,b)$ its prescribed orientation and multiplicity $|v_{ib}|$. The resulting directed multigraph is balanced, with an Euler circuit on each of its $b(v)$ components. Connecting them requires at least $b(v)-1$ additional pairs of opposite traversals. Conversely every component meets both parts of the complete bipartite graph. Join the components along a tree and traverse each new edge in both directions. The resulting Euler circuit has length $\sum_{ib}|v_{ib}|+2(b(v)-1)=2d(v)$ and may start on the $A$ side.
\end{proof}

For $m=2$, the 2 rows of the circulation are negatives of one another and its support is connected. This recovers the shortest-relation expression of Theorem \ref{dita-shortest}. In a larger square order we can lose one rational component and compute both the degree and the size of the first jump explicitly.

\begin{cor}\label{dita-prime-jump}
Let $p$ be prime and let $W$ be a subtorus through $1$ of $F_p\otimes_Q F_p$ with exactly one inactive mixed orbit. Then
\[
 c_k(W)=c_k(P)\quad(1\leq k<p),\qquad c_p(W)-c_p(P)=p-1,
\]
where $P$ is the full parameter torus.
\end{cor}
\begin{proof}
By Proposition \ref{dita-lines}, its relation lattice consists of arrays $v_{ib}=u_{i+sb}$ on the omitted slope, where $u_t\in\mathbb Z$ and $\sum_tu_t=0$. Reversal of an index only relabels the graph. The half mass of such a nonzero array is at least $p$. At equality $u$ has a single $1$ and a single $-1$. The 2 corresponding lines are perfect matchings, and alternating between them translates the row index by a nonzero field element. Their union is consequently a single cycle of length $2p$. There are $p(p-1)$ ordered choices of the 2 lines and $p$ possible starting rows for each. The Gram normalization divides the count by $p^2$, giving $p-1$.
\end{proof}

For $p=3$ this gives $c_3=31$ in place of $29$, consistently with the triangular example of \cite{bcf}. For $p=5$ the first discrepancy is in degree $5$ with excess $4$, for any of the 4 possible omitted slopes. These examples compare two infinite groups as soon as $p>2$.

We can compare the first new moment with the order of the root on every winding, including windings with nonzero generic relations. For the quotient $\pi:T\to L$ of that winding give $L\otimes\mathbb R$ the norm
\[
 |w|_*=\min_{\pi(v)=w}\frac{1}{2}\sum_{ib}|v_{ib}|,
 \qquad v\in T\otimes\mathbb R ,
\]
where $\pi$ also denotes its real extension. Write $\alpha=\min_{0\ne w\in L}|w|_*$. This number is positive for a nonconstant winding. Its unit ball is the linear image of a rational polytope, so the norm is rational on lattice points.

\begin{thm}\label{dita-stable}
For $h$ coprime to the nonzero Smith factors of a nonconstant winding let $k_*(h)$ be the first degree at which a primitive $h$th root has more Jones vectors than the circle. There is a constant $C$ depending only on the quotient lattice such that
\[
 h\alpha\ \leq\ k_*(h)\ \leq\ h\alpha+C
\]
for every such $h$. In particular the first discrepancy grows linearly with slope $\alpha$.
\end{thm}
\begin{proof}
The new circulations have image in $hL$ and nonzero there as elements of $L$, by Theorem \ref{dita-smith}. For such a circulation $v$ the half mass is at least $h\alpha$. Conversely choose a shortest $w$ in the quotient norm and a real lift $v_0$ attaining the minimum; the minimum is attained by compactness of bounded norm balls. Take an integral lift $u$ of $w$. The vector $h(v_0-u)$ lies in the real span of $R$, and can be approximated there by an element $r_h\in R$ within a fixed covering radius, independently of $h$. Then $hu+r_h$ has image $hw$ and half mass at most $h\alpha+C_0$. Its support has at most $\min(m,n)$ components. The formula for $d(v)$ in Theorem \ref{dita-flow} completes the upper bound.
\end{proof}

When $R=0$, a shortest nonzero circulation is an oriented rectangle of half mass $2$ and has connected support. In this case $k_*(h)=2h$ exactly. More generally the quotient norm, which determines the first discrepancy, and the quadratic form governing moments at the upper spectral edge measure different features of the same exponent lattice.

The asymptotic question gives another way of reading the variation. The fixed-parameter edge expansion in \cite{bcf} applies to a Gram torus with any finite number of components. For the family its dimension is the rank in Theorem \ref{dita-strata}. Thus each moving orbit which becomes torsion removes $|O|/2$ from the exponent of $k$ in the denominator of $c_k$. There is a second limit in which the order of the phase and the tensor degree both go to infinity. It describes the transition from the finite models to the single formal law.

Fix a nonconstant winding circle $W$ through $1$ and a basis of its free exponent group $L\simeq\mathbb Z^\rho$. Write $b_{ij}\in\mathbb Z^\rho$ for the image of $t_{ij}$ in this basis. For $x\in\mathbb R^\rho$ form the dephased real matrix $B(x)_{ij}=\langle b_{ij},x\rangle$. Write $P_m=I-J_m/m$, $P_n=I-J_n/n$ for the centering projections, with $J$ the all-one matrix. Define the positive quadratic form
\[
 D(x)=\frac{\|P_m B(x)P_n\|_{\rm HS}^2}{mn}.
\]
It is positive definite since a dephased sum of a row and a column function vanishes, and the $b_{ij}$ span the exponent group. The resulting lattice theta series does not depend on the chosen integral basis.

\begin{thm}\label{dita-theta}
Let $c_k(h)$ be the Jones dimensions at a primitive $h$th root on the winding, and $c_k(W)$ the common dimensions on the circle. Let $h$ tend to infinity through orders coprime to the nonzero Smith factors of Theorem \ref{dita-smith}. For positive integers $k$ with $k/h^2\to s>0$ we have
\[
 \frac{h^\rho c_k(h)}{(mn)^{k-1}}\ \longrightarrow\
       \sum_{v\in\mathbb Z^\rho}e^{-4\pi^2s D(v)},\qquad
 \frac{h^\rho c_k(W)}{(mn)^{k-1}}\ \longrightarrow\
       \frac1{(4\pi s)^{\rho/2}\sqrt{\det D}} .
\]
Here $\det D$ refers to the matrix of the form in the chosen lattice basis.
\end{thm}
\begin{proof}
On the connected Gram torus write $Z(x)_{ij}=\exp(i \langle b_{ij},x\rangle)$. Its top squared singular value $\lambda(x)$ is at most $mn$, the squared Hilbert--Schmidt norm. Equality forces all other singular values to vanish; a rank-$1$ dephased phase matrix is the all-one matrix. Since the $b_{ij}$ generate $L$, equality occurs only at the identity of this torus. All other eigenvalues stay uniformly below $mn$.

Near $x=0$ the first variation of $Z$ is $iB(x)$. The tangent space to the rank-one matrices at the all-one matrix consists of row and column terms, so its normal projection is $iP_mB(x)P_n$. If $\sigma_1\geq\sigma_2\geq\ldots$ are the singular values of $Z(x)$, we obtain
\[
 mn-\lambda(x)=\sum_{j\geq2}\sigma_j(x)^2
 =\|P_mB(x)P_n\|_{\rm HS}^2+O(|x|^3).
\]
Here the sum of squares is the squared distance to the rank-one locus. Dividing by $mn$ gives $1-\lambda(x)/(mn)=D(x)+O(|x|^3)$ as in \cite{bcf}.

At the indicated orders the dual of $L/hL$ is the uniform grid $x=2\pi v/h$. In its normalized Gram trace the factor $h^\rho$ cancels the grid denominator. For each fixed $v$ the top eigenvalue term then tends to $\exp(-4\pi^2s D(v))$. In a fixed small neighborhood it is bounded by $\exp(-c|v|^2)$, with $c>0$ independent of large $h$, because $k/h^2$ stays bounded below. Outside this neighborhood compactness gives an exponentially small bound even after multiplication by the number $h^\rho$ of grid points. The other eigenvalues obey the same latter bound everywhere.

Taking grid representatives centered at zero proves the first limit by summation. Replacing the sum by the Haar integral and rescaling $x$ by $\sqrt{k}$ gives the Gaussian integral in the second limit with Haar density $(2\pi)^{-\rho}$.
\end{proof}

For the original order $4$ circle one has $\rho=1$, $D(v)=v^2/16$ and the good orders are the odd ones. Its finite limit is $\sum_{v\in\mathbb Z}\exp(-\pi^2s v^2/4)$, while the formal limit is $2/\sqrt{\pi s}$. This agrees with $c_k(W)=\binom{2k}{k}/2$. On one free-entry circle the first discrepancy can occur as early as degree $2h$ by Theorem \ref{dita-torsion}; the limits above measure its relative size at the larger scale $k\sim s h^2$.

For $r\geq1$ let $A_r(x)=((h_{ij}^x)^r)_{ij}$. Summing first over the column indices in the $r$th powers of the rectangle fluxes gives
\[
 R_r(x)=\sum_{ikjl}\phi_{ik;jl}(x)^r
       =\|A_r(x)A_r(x)^*\|_{\rm HS}^2 .
\]
We will average this quantity over different circles in the same parameter torus.

On a Fourier deformation the measured harmonics can distinguish circles with the same embedded quantum group. Give the subtorus $Q_{ib}=z^{a(i,b)}$ its Haar parameter measure, where $a(i,b)\in\mathbb Z^d$ and $z\in\mathbb T^d$. For a translate multiply by the fixed array $Q^0$.

\begin{prop}\label{dita-harmonic}
The mean of $R_l$ on a Fourier deformation over this subtorus, divided by $(mn)^2$, is the number of ordered indices $i,h\in A$, $b,d'\in B$ satisfying
\[
 l(i-h)=0,\qquad l(b-d')=0,\qquad
 a(i,b)-a(h,b)=a(i,d')-a(h,d').
\]
On a translate, each surviving term is weighted by $(Q^0_{ib}\bar Q^0_{hb}\bar Q^0_{id'}Q^0_{hd'})^l$.
\end{prop}
\begin{proof}
Expand $R_l$ as the sum of the $l$th powers of the rectangle phases. Summing over the 2 outer column labels gives $m^2$ times the first indicator by Fourier orthogonality. Summing over the 2 inner row labels gives $n^2$ times the second indicator. The remaining monomial in $z$ integrates to zero unless its exponent vanishes. Since $l\geq1$ and the exponent lattice is torsion-free this gives the third condition, with the displayed factor from the translate.
\end{proof}

For $F_2\otimes_Q F_4$ take a single winding $q_b=e^{ia_b t}$, $a_0=0$. Before the last integration, the preceding proof at $l=2$ gives the particularly simple formula
\[
 R_2(t)=1536+256\cos(2a_2 t)+256\cos(2(a_1-a_3)t).
\]
Indeed $b,d'$ must have the same parity. The repeated outer label or repeated inner column contributes the constant $1536$; the 2 distinct pairs up to reversal are $0,2$ and $1,3$. Thus $(q_1,q_2,q_3)=(z,1,1)$ has mean $1792$ for $R_2$, whereas $(z,z^2,z^3)$ has mean $1536$. Both circles have the full formal Hopf image by Section 3.

We now use circle spins to compare the fluxes at 2 parameters $x,y$, keeping the row and column labels fixed. The array with junction phases
\[
 A_-(x,y)=H_N^x\circ\overline{H_N^y}
\]
has as magnetic flux through each rectangle the difference of the 2 original flux angles. Adding the fields instead gives $A_+(x,y)=H_N^x\circ H_N^y$. Both arrays have entries on the circle, and in general their rows need not be orthogonal. Gauge changes at $x$ and $y$ act by row and column phases on each array. Fixed wire permutations act simultaneously at the 2 parameters. Thus the 2 glow laws are invariants of the original family.

\begin{prop}
For either choice $A=A_\pm(x,y)$ we have
\[
 E(|\Omega_A|^4)=2N^4-4N^3+N^2+2K_\pm(x,y),
 \qquad K_\pm(x,y)=\|AA^*\|_{\rm HS}^2 .
\]
Here $K_-$ is the sum over ordered rectangles of $\phi_{ik;jl}(x)\overline{\phi_{ik;jl}(y)}$, and $K_+$ is the corresponding sum with $\phi_{ik;jl}(y)$ in place of its conjugate. Rectangles with repeated indices are included.
\end{prop}
\begin{proof}
For $v=Ab$, integrating over $a$ gives $2(\sum_j|v_j|^2)^2-\sum_j|v_j|^4$. The expectation over $b$ of the subtracted sum is $N(2N^2-N)$, since each row of $A$ consists of phases. For $B=A^*A$, pairing the phases of $b$ gives
\[
 E\big((b^*Bb)^2\big)=(Tr\,B)^2+Tr(B^2)-\sum_j B_{jj}^2
       =N^4+\|AA^*\|_{\rm HS}^2-N^3.
\]
Substitution proves the moment formula. Expanding the squared norm sums the rectangle fluxes of $A$, which factor as indicated.
\end{proof}

The Berezin matrix gives a distance interpretation.

\begin{prop}
With $A_-=H_N^x\circ\bar H_N^y$, the relative fourth moment satisfies
\[
 (2N^2-N)^2-E(|\Omega_{A_-}|^4)=N^2\|\Lambda(x)-\Lambda(y)\|_{\rm HS}^2.
\]
Equality to zero holds exactly when $D(H_N^x)=D(H_N^y)$ in the fixed labeling.
\end{prop}
\begin{proof}
In the normalization of \cite{spin}, the Berezin matrix of a fiber is $\Lambda(x)_{ij,kl}=\phi_{ik;jl}(x)/N$. We have the exact identity
\[
 (2N^2-N)^2-E(|\Omega_{A_-(x,y)}|^4)
   =\sum_{i,k,j,l}|\phi_{ik;jl}(x)-\phi_{ik;jl}(y)|^2
   =N^2\|\Lambda(x)-\Lambda(y)\|_{\rm HS}^2 .
\]
Indeed, the sum of squared phase differences is $2N^4-2K_-(x,y)$. It vanishes precisely when all labeled rectangles agree, equivalently $D(H_N^x)=D(H_N^y)$. The square root of the fourth-moment loss is therefore the Euclidean distance between the corresponding flux arrays, measured by the relative glow.
\end{proof}

The quadratic form in the theta series also has a direct spin interpretation. Keep any two Hadamard factors of sizes $m,n$ fixed, or allow fixed inner blocks $V_i$. Along a phase path take two matrices $H(t),H(t')$, let $A_-=H(t)\circ\bar H(t')$, and form the relative glow $\langle A_- b,a\rangle$ for independent uniform phase vectors $a,b$. Write $N=mn$ and denote by $L(t,t')$ the loss of its fourth absolute moment from the diagonal value $(2N^2-N)^2$.

\begin{prop}\label{dita-metric}
For two points of the same Di\c t\u a parameter space set $q_{ib}=Q_{ib}(t)\bar Q_{ib}(t')$. Then
\[
 L(t,t')=N^2\sum_{ihbd}
       |1-q_{ib}\bar q_{hb}q_{hd}\bar q_{id}|^2 .
\]
For a winding with angle matrix $t B$ the limit $\lim_{t\to0}L(t,0)/t^2$ is $4N^3\|P_m B P_n\|_{\rm HS}^2$. Both formulas are independent of the fixed Hadamard factors.
\end{prop}
\begin{proof}
The loss for a phase matrix $A$ is $2N^4-2\|AA^*\|_{\rm HS}^2$. In $A_-$ the fixed factor entries cancel, leaving the same rectangle phase $q_{ib}\bar q_{hb}q_{hd}\bar q_{id}$ at $m^2n^2$ choices of labels. This proves the first formula. At $q_{ib}=e^{itB_{ib}}$ put $\Delta_{ih;bd}B=B_{ib}-B_{hb}+B_{hd}-B_{id}$. Double centering preserves $\Delta B$ and gives
\[
 \sum_{ihbd}|\Delta_{ih;bd}B|^2=4mn\,\|P_mBP_n\|_{\rm HS}^2.
\]
Indeed the cross terms vanish by the zero margins. Multiply by $N^2$ and use $\lim_{t\to0}|1-e^{itu}|^2/t^2=u^2$.
\end{proof}

Thus one can measure the form $D$ of the Jones asymptotics by measuring the relative fourth glow on the invariant parameter torus of Corollary \ref{dita-dual}. In the angle direction $B(x)$ its quadratic loss is $4N^4 D(x)$. One uses the torus of Gram variables, which can have larger dimension than the winding that generated it. Even in the case of one free entry the latter has dimension $1$ while the former has dimension $(m-1)(n-1)$. Polarization recovers the cross terms, and the integral periods of this torus specify the lattice in its theta series.

There is a variational characterization of the one-entry circles. Give a winding period $2\pi$ and denote by $E$ its quadratic loss per squared change of angle. For an integer winding matrix $B$, adding an integral row or column function changes no rectangle. A nonconstant dephased winding means that at least one such rectangle changes.

\begin{thm}\label{dita-minimal}
The minimum of $E$ among nonconstant integral windings in the full Di\c t\u a parameter torus is
\[
 4(mn)^2(m-1)(n-1).
\]
Up to adding row and column functions, equality means that $B$ has a single nonzero entry equal to $1$ or $-1$. For Fourier factors every minimizing winding generates the full formal quantum group, on every translate.
\end{thm}
\begin{proof}
For a nonconstant integer row $u$ of length $n$ we have
\[
 \|P_n u\|^2=\frac1n\sum_{b<d}(u_b-u_d)^2\ \geq\ \frac{n-1}{n}.
\]
There are at least $n-1$ unequal unordered pairs. Equality requires one exceptional coordinate differing by $1$ in absolute value from all the others. Now group the $m$ rows of $B$ according to equality modulo constant rows. If the winding is nonconstant at least $m-1$ unordered row pairs belong to different classes. Consequently
\[
 \|P_m B P_n\|_{\rm HS}^2
 =\frac1m\sum_{i<h}\|P_n(B_i-B_h)\|^2
 \ \geq\ \frac{(m-1)(n-1)}{mn}.
\]
At equality the rows form two classes of sizes $1,m-1$, and their difference is constant except for one coordinate, by the first bound. Subtracting a column function and row constants leaves exactly the stated point mass. Conversely every such array gives equality. Apply Proposition \ref{dita-metric} for the value of the energy. A point mass in any position has no zero Fourier coefficient, and dephasing does not alter mixed frequencies. Theorem \ref{dita-support} proves the last assertion.
\end{proof}

For the 2 generating circles in order $8$ given by $(z,1,1)$ and $(z,z^2,z^3)$, the first is minimizing. In the second the angle row $(0,1,2,3)$ has centered squared norm $5$, and double centering the whole two-row matrix gives $5/2$. Their respective energies are $768$ and $5120$. Thus the full group can already be realized at minimum winding energy, and winding energy distinguishes other realizations of exactly the same group.

For $F_4^q$ it suffices to count the contributions of 2 blocks.

\begin{prop}
On the family $F_4^{q(x)}$ we have
\[
 K_-(x,y)=192+64Re(q(x)\bar q(y)),\qquad
 K_+(x,y)=192+64Re(q(x)q(y))
\]
for all $x,y\in X$.
\end{prop}
\begin{proof}
On $F_4^q$ the exponent array is $1$ on $\{3,4\}\times\{2,4\}$ and $0$ elsewhere. The mixed differences of this array are $1,-1,0$ with multiplicities $32,32,192$, respectively. The fixed signs cancel in both products. For $q:X\to\mathbb T$ this gives
\[
 K_-(x,y)=192+64\,\mathrm{Re}\big(q(x)\overline{q(y)}\big),\qquad
 K_+(x,y)=192+64\,\mathrm{Re}\big(q(x)q(y)\big).
\]
We will use both measurements to recover the equivalence class of a family in this chart.
\end{proof}

For $F_4^q$ the general mixed graph theorem reduces to 2 4th moments.

\begin{thm}
For continuous $q,\widetilde q:X\to\mathbb T$ the conditions
\[
 F_4^q\sim F_4^{\widetilde q},\qquad
 (K_-^q,K_+^q)=(K_-^{\widetilde q},K_+^{\widetilde q}),\qquad
 \widetilde q\in\{q,-q,\bar q,-\bar q\}
\]
are equivalent. The last condition is an equality of functions on all of $X$ with one choice of sign and conjugation.
\end{thm}
\begin{proof}
Write $q=u+iv$. Taking sums and differences of the 2 kernels gives
\[
 u(x)u(y)=\frac{K_-(x,y)+K_+(x,y)-384}{128},\qquad
 v(x)v(y)=\frac{K_-(x,y)-K_+(x,y)}{128}.
\]
The kernel $f(x)f(y)$ determines a real function $f$ up to one global sign: choose $y$ with $f(y)\ne0$ and use the diagonal to determine $|f(y)|$. If the diagonal vanishes identically, $f=0$. The 2 independent sign choices for $u,v$ give exactly $q,-q,\bar q,-\bar q$. Interchanging rows $3,4$ changes $q$ to $-q$. Ordering the rows as $3,4,1,2$ and dephasing changes $q$ to $\bar q$. Both operations work on all of $X$ and preserve the kernels.
\end{proof}

Here is an explicit distinction between pointwise and global equivalence.

\begin{prop}
On $[-1,1]$ consider the paths
\[
 H(t)=F_4^{e^{it}},\qquad K(t)=F_4^{e^{i\lvert t\rvert}}.
\]
We have $H(t)\sim K(t)$ for every $t$, whereas $H\not\sim K$ on the interval.
\end{prop}
\begin{proof}
For instance $e^{it}$ and $e^{i|t|}$ on $[-1,1]$ give equivalent fibers at every point. At opposite arguments $-t,t$ with $0<t\leq1$, the normalized difference kernel $(K_--192)/64$ is $\cos(2t)$ for the first family and $1$ for the second. Thus the 2 paths cannot be identified by a continuous gauge and a fixed relabeling. Even complete knowledge of the individual fiber classes misses this distinction.
\end{proof}

For comparison, take the Haagerup family $H_6^q$ in the following labeling, with $q\in\mathbb T$.
{
\small\setlength{\arraycolsep}{3.2pt}
\[
H_6^q=\begin{pmatrix}
1&1&1&1&1&1\\
1&-1&i&i&-i&-i\\
1&i&-1&-i&q&-q\\
1&i&-i&-1&-q&q\\
1&-i&\bar{q}&-\bar{q}&i&-1\\
1&-i&-\bar{q}&\bar{q}&-1&i
\end{pmatrix}.
\]
}
Here only the $2$ off-diagonal blocks in the last $4$ rows carry a variable phase.

\begin{prop}
On the Haagerup circle the relative fourth moment is
\[
 E(\lvert \Omega_{A_-}\rvert^4)=3588+768\cos(\theta-\phi),
\]
where $A_-=H_6^{e^{i\theta}}\circ\bar H_6^{e^{i\phi}}$.
\end{prop}
\begin{proof}
For an explicit comparison, group consecutive rows and consecutive columns of $H_6^q$ in pairs. The exponent of $q$ is constant on each of the 9 blocks and has block matrix
\[
 D=\begin{pmatrix}0&0&0\\0&0&1\\0&-1&0\end{pmatrix}.
\]
In the difference field all constant phases cancel. For rows in different blocks their exponent difference, as a function of the column, takes 2 consecutive integer values with multiplicities 2 and 4. Thus for each of the $24$ ordered row pairs in different blocks there are 8 ordered column pairs giving rectangle exponent $1$ and 8 giving $-1$. All other exponents vanish. With $\delta=\theta-\phi$ we obtain
\[
 K_-(\theta,\phi)=912+192e^{i\delta}+192e^{-i\delta}=912+384\cos\delta.
\]
The identity for $K_-$ gives the stated 4th moment. In particular its values at coincident and opposite parameters are $4356$ and $2820$, respectively.
\end{proof}

\section{Di\c t\u a products with arbitrary factors}

Fix an outer Hadamard matrix $U$ of order $m$ and inner matrices $V_i$ of order $n$, with $m,n\geq2$. We use the common column labels in
\[
 H_{ia,jb}=U_{ij}(V_i)_{ab}Q_{ib},\qquad
 D=\bigcap_iN(V_i).
\]
Here $N(V)$ is the row Nomura algebra: $T\in N(V)$ exactly when each $V_a/V_c$ is an eigenvector of $T$. For fixed $c$ the quotients form an orthogonal basis. Thus $N(V)$ is an intersection of diagonal algebras. We use the ranges of the minimal projections of $D$ to describe the common orbitals.

\begin{thm}\label{dita-orbits}
The full Di\c t\u a torus with blocks $U,V_i$ has second dimension $c_2(U)-1+\dim D$. Its orbital sizes are $mn\dim L$ for each minimal joint eigenspace $L$ of $D$, and $n^2|C|$ for each off-diagonal orbital $C$ of $U$. The same labeled orbitals occur on the circle
\[
 Q_{ib}=z^{(2^i-1)b},\qquad 0\leq i<m,\quad 0\leq b<n,
\]
on every infinite subset of it, and at every individual phase outside a finite set.
\end{thm}
\begin{proof}
Take outer row pairs $(i,h),(j,k)$ and inner pairs $(a,c),(a',c')$. Their profile is the product of the outer profile of $U$ and
\[
 \sum_b (V_i)_{ab}\overline{(V_h)_{cb}}\,\overline{(V_j)_{a'b}}(V_k)_{c'b}\,
       Q_{ib}\bar Q_{hb}\bar Q_{jb}Q_{kb}.
\]
If both outer pairs are diagonal, this is, up to the outer factor $m$, the inner product of a row quotient of $V_i$ and one of $V_j$. Form the graph of all these vectors by joining nonorthogonal ones. Distinct components have orthogonal spans. Each operator in $D$ is normal, hence has a single eigenvalue along each component. Conversely one may choose the eigenvalues on these orthogonal spans arbitrarily. This identifies the component spans with the minimal joint eigenspaces of $D$.

For fixed $i,c$ the row quotients as $a$ varies form an orthogonal basis, containing exactly $\dim L$ vectors in the component spanning $L$. This gives the size $mn\dim L$. The outer profile separates these diagonal pairs from all off-diagonal ones.

For distinct off-diagonal pairs $(i,h),(j,k)$ set $d=2^i-2^h-2^j+2^k$. We have $d\ne0$: the sign of each difference orders the indices and its $2$-adic valuation gives the smaller one. The profile on the chosen circle is therefore a polynomial in $z^d$ with $n$ distinct exponents and nonzero coefficients. Every outer edge between different vertices lifts to a complete bipartite graph between the 2 sets of $n^2$ inner labels.

Every off-diagonal outer vertex has a neighbor: the quotients with a different fixed second label form an orthogonal basis, and the constant quotient is orthogonal to the vertex in question. Thus an off-diagonal component $C$ lifts to one component of size $n^2|C|$. The outer profile forbids edges between different components even on the full torus. Removing the zeros of the finitely many nonzero profile polynomials gives the 2 restriction assertions.
\end{proof}

For equal inner factors $V$, the diagonal part has $c_2(V)$ components, and the formula reads $c_2(U)+c_2(V)-1$. For example take both factors equal to the wild order $6$ Haagerup matrix at $q=1$. The formal Di\c t\u a family and the displayed circle of order $36$ have exactly $3$ orbitals, of sizes $36,180,1080$.

Different inner blocks already give an example of order $8$. Take $U=F_2$, $V_0=F_4$ cyclic and $V_1$ the same table with columns $0,1$ interchanged. Each inner row quotient is proportional to a row of its own table. Squaring the moduli of the mutual row inner products gives
\[
 \big(|(V_0V_1^*)_{ab}|^2\big)_{ab}
 =\begin{pmatrix}16&0&0&0\\0&4&8&4\\0&8&0&8\\0&4&8&4\end{pmatrix}.
\]
The common constant line is isolated and the other $3$ rows on either side are connected. Thus $D$ has joint eigenspaces of dimensions $1,3$, giving orbital sizes $8,24,32$. With both inner blocks in their original column order the same winding gives $8,8,8,8,32$. An independent relabeling of one inner table therefore changes the orbital data of the continuous family.

We return to the original question for a pair of fixed Hadamard matrices $U,V$. For the Fourier tables, simultaneous translation of indices gave a character group and diagonalized all relations. For general $U,V$ the coefficients of the row profiles need no longer be characters. We can still compute the common fixed tensors on a chosen torus at each specified degree. We allow distinct inner matrices $V_i$ as above. Write $P$ for the dephased parameter torus and $X^*(P)$ for its group of Laurent characters, written additively.

At degree $2$ the computation can be made from the individual rows. For $E=Q_0W$, let $\lambda_{ib}$ be the restriction to $W$ of the exponent of $Q_{ib}$. Fix outer pairs $(i,h),(j,k)$ and inner pairs $(a,c),(a',c')$. In the following test the column label $b$ runs over the $n$ inner columns. Group these labels according to the value of
\[
 \nu_b=\lambda_{ib}-\lambda_{hb}-\lambda_{jb}+\lambda_{kb}
       \quad\text{in }X^*(W).
\]
For a class of labels at $\nu$, define its coefficient
\[
 D_\nu=\sum_{\nu_b=\nu}
 (V_i)_{ab}\overline{(V_h)_{cb}}\,
 \overline{(V_j)_{a'b}}(V_k)_{c'b}\,
 Q^0_{ib}\bar Q^0_{hb}\bar Q^0_{jb}Q^0_{kb}.
\]
Thus all columns giving the same character contribute to one coefficient before we test whether it vanishes.

\begin{prop}\label{dita-profiles}
Fix the outer pairs $(i,h),(j,k)$ and inner labels as above. The corresponding edge occurs in the orbital graph on $Q_0W$ exactly when
\[
 \text{the outer profile is nonzero}\qquad\text{and}\qquad(D_\nu)_\nu\ne0.
\]
All its edges occur simultaneously on a dense open subset of full Haar measure. For $\dim W=1$ the complement is finite.
\end{prop}
\begin{proof}
The profile in question is the outer profile times $p(z)=\sum_\nu D_\nu z^\nu$. By orthogonality of the characters on $W$,
\[
 \int_W |p(z)|^2\,dz=\sum_\nu|D_\nu|^2 .
\]
Each nonzero $p$ has a closed zero set of Haar measure zero, by the one-variable polynomial bound and induction using Fubini. In one variable this set is finite. Remove the union of these zero sets for the finitely many possible edges.
\end{proof}

All degrees admit a related finite calculation. Expand the fixed-vector equation on the full formal torus as the matrix Laurent polynomial
\[
 I-T_j(Q)=\sum_{\lambda\in F_j}Q^\lambda A_{j,\lambda}.
\]
Here the finite set $F_j$ and the coefficient operators $A_{j,\lambda}$ depend only on the fixed matrices and the labeling. The expression can be obtained by multiplying their row projections; no knowledge of the Hopf image is required.

\begin{thm}\label{dita-frequencies}
For a translated subtorus $Q_0W$ and $j\geq1$ the common Jones space is
\[
 \bigcap_{\nu\in F_j|_W}\ker\left(
       \sum_{\lambda\in F_j,\ \lambda|_W=\nu}
                 Q_0^\lambda A_{j,\lambda}\right).
\]
For any fixed $k$, the embedded spaces through degree $k$ on subtori through a fixed base point take only finitely many values. Within any given subtorus all winding circles off finitely many rational hyperplanes in its winding lattice reproduce its spaces through degree $k$.
\end{thm}
\begin{proof}
For a tensor $v$, group the terms of $(I-T_j(Q_0z))v$ by their restrictions $\nu$ to $W$. Their sum vanishes identically exactly when each coefficient vanishes, by character orthogonality. For $j\leq k$ only the partitions of $F_1,\ldots,F_k$ into equal restrictions enter the answer. There are finitely many such partitions. On the winding of slope $a$, two distinct restrictions agree exactly when $\langle\nu-\nu',a\rangle=0$. Outside these finitely many hyperplanes the coefficient equations are unchanged.
\end{proof}

For fixed $W$, stack the coefficient operators at degree $j$ into a matrix $B_j(Q_0)$. Its entries are Laurent polynomials in $Q_0$, and
\[
 c_j(Q_0W)\geq d
 \quad\Longleftrightarrow\quad
 \operatorname{rank} B_j(Q_0)\leq (mn)^j-d .
\]
This gives equations in the minors for each dimension jump. Replacing $Q_0$ by $Q_0w$, $w\in W$, scales the $\nu$ block by $\nu(w)$ and preserves its kernel. The test therefore descends to $P/W$.

One distinction from the Fourier results is worth keeping explicit. At degree $2$ the orbital basis makes a generic fiber agree with the entire family. In higher degrees the coefficient formula concerns constant tensors across the family. Pointwise kernels of equal dimension can still move with the parameter. Moreover the finite list of excluded winding directions can grow with $k$. The finite-level result alone does not imply that one integral winding recovers the group in all degrees. The round circles of Theorem \ref{circle-test} do recover all degrees, since they separate every Laurent polynomial; these circles need not be subgroups of the parameter torus.

There are circles on a parameter torus which determine every Laurent polynomial, even when they are contained in an arbitrarily small coordinate neighborhood. Write $e^{ix}=(e^{ix_1},\ldots,e^{ix_d})$. For a center $h\in\mathbb R^d$, orthonormal vectors $A,B\in\mathbb R^d$ and $r>0$, set
\[
 z_r(t)=\exp\big(i[h+rA\cos t+rB\sin t]\big),\qquad t\in\mathbb R/2\pi\mathbb Z .
\]
These are round circles in angle coordinates. The condition on their plane is that the projection of $\mathbb Z^d$ onto it be injective. For $d=2$ every plane works.

In higher dimension one can take a plane containing a vector whose coordinates are linearly independent over $\mathbb Q$.

\begin{thm}\label{circle-test}
Suppose $\mathbb Z^d\cap\{A,B\}^{\perp}=0$. For a Laurent polynomial $f$ and any infinite set $E$ of distinct angles we have
\[
 f(z_r(t))=0\ \ (t\in E)\quad\Longrightarrow\quad f=0\ \text{on }\mathbb T^d.
\]
For a Hadamard family with Laurent polynomial entries, every such parameter set has exactly the common Jones spaces of the full torus, in all degrees. If $2$ such families are equivalent on that set, they are equivalent on the torus.
\end{thm}
\begin{proof}
Put $w=e^{it}$. Apart from the constant phase $e^{i\langle m,h\rangle}$, the character $z^m$ on the circle becomes
\[
 \exp(\lambda_m w-\bar\lambda_m/w),\qquad
 \lambda_m=\frac{r}{2}\big(i \langle m,A\rangle+\langle m,B\rangle\big).
\]
The plane hypothesis gives $\lambda_m\ne\lambda_{m'}$ for $m\ne m'$. A finite sum $\sum_m c_m\exp(\lambda_m w-\bar\lambda_m/w)$ vanishing at infinitely many points of the unit circle is zero on $\mathbb C^\times$. Choose $w=Re^{i\theta}$ so the real parts $\mathrm{Re}(\lambda_m e^{i\theta})$ are distinct. Divide by the term with largest exponential growth and let $R\to\infty$ to obtain $c_m=0$ at that index. Repeating proves independence.

Apply this to each coordinate of $(I-T_k)v$ for a fixed tensor $v$. For equivalence, take the fixed permutations on the chosen parameter set and apply independence to the differences of the 2 dephasings. Equality over the whole torus then furnishes the continuous diagonal gauges.
\end{proof}

We can now give a continuity result in which the variable is the choice of parameter subgroup itself. Use the ordinary metric on the dephased parameter torus $P$ and write $D^{(\epsilon)}=\{z\in P:\operatorname{dist}(z,D)<\epsilon\}$. For closed subgroups we write $D_i\to D$ if, for every $\epsilon>0$, both $D_i\subset D^{(\epsilon)}$ and $D\subset D_i^{(\epsilon)}$ hold eventually. The trivial subgroup, finite subgroups, winding circles and higher dimensional subtori are all allowed in the same space. The statement below concerns the actual fixed tensors in a fixed labeling.

\begin{thm}\label{dita-limits}
Fix $Q_0\in P$ and the Hadamard blocks. If $D_i\to D$ among the closed subgroups of $P$, then for every $k$ there exists $i_0$ such that
\[
 P_j(Q_0D_i)=P_j(Q_0D)\qquad(1\leq j\leq k,\ i\geq i_0).
\]
Thus the common spaces through degree $k$ are locally constant in $D$.
\end{thm}
\begin{proof}
For a torus character $\lambda$, whether $\lambda|_D=1$ is a locally constant test on closed subgroups. Indeed, by uniform continuity, $D_i\to D$ implies $\lambda(D_i)\to\lambda(D)$ on the circle. Any nontrivial closed subgroup of the circle contains a phase with real part at most $-1/2$, by the elementary description of closed subgroups of the circle. Hence the trivial image is separated from every nontrivial image. If the image at $D$ already contains such a phase, every sufficiently close subgroup has an image meeting a neighborhood of that phase disjoint from $1$.

For fixed degrees the criterion in Theorem \ref{dita-frequencies} uses just the differences between finitely many frequencies. The coefficient argument there also works on disconnected subgroups, since distinct characters of any compact abelian group are orthogonal. Their equality partitions are therefore constant on an entire neighborhood of $D$. With $Q_0$ fixed the sums of coefficient operators agree exactly, giving the same intersections of kernels.
\end{proof}

For example, the finite subgroups of $h$th roots on a winding circle converge to that circle as $h\to\infty$ through any set of integers, with no coprimality condition. Their family groups eventually have its Jones spaces in each fixed degree. More generally, if $W$ has parameter dimension $d$, the cyclic subgroups with generator
\[
 (e^{2\pi i/L^d},e^{2\pi iL/L^d},\ldots,e^{2\pi iL^{d-1}/L^d})
\]
in coordinates on $W$ converge to $W$. Every fixed nonzero frequency is eventually nontrivial on these groups by successive reduction modulo $L$. This implies convergence of their Haar measures to Haar measure on $W$ by trigonometric approximation. For every $\epsilon>0$, cover $W$ by finitely many balls of radius $\epsilon/2$ centered on $W$. Each ball has positive Haar measure in $W$, so it meets every sufficiently large subgroup. Every point of $W$ is then within $\epsilon$ of that subgroup. Thus for arbitrary fixed Hadamard factors the full embedded group on any translated torus can be approximated in every tensor degree by groups on explicitly prescribed finite cyclic parameter sets. The corresponding groups themselves need not be finite for non-Fourier factors.

There is also a converse at the level of neighborhoods. If two closed subgroup models with the same base point have different embedded groups, Tannaka duality gives a degree with different fixed spaces. That difference persists on neighborhoods of both parameter subgroups. In particular for each embedded group the set of closed parameter subgroups yielding it is closed, as the intersection of its finite-degree conditions. It need not be open: on the order $4$ circle the finite root subgroups approach the circle with groups of increasing finite order.

The base point in the theorem must be fixed. Take only the identity parameter subgroup and translate it along $F_4^q$. Infinite-order phases tend to $1$, although their second Jones dimension is $3$ and at $1$ it is $4$. This is precisely where the finite-degree continuity in the choice of subgroup and the arithmetic jumps in the choice of translate part company.

There is also a finite-degree statement for arbitrary inner blocks $V_i$, even when the higher Hopf image is unknown.

\begin{prop}
Suppose $H_{ia,jb}=U_{ij}(V_i)_{ab}Q_{ib}$ on $\mathbb T^d$, where $Q_{ib}$ are phase monomials with exponent coordinates bounded in absolute value by $D$. For any $k\geq1$ and integer $L>\max(1,4kD)$, the cyclic sample
\[
 (z,z^L,\ldots,z^{L^{d-1}}),\qquad z^{L^d}=1,
\]
has the same common Jones spaces as the full torus through degree $k$. The same is true on its winding circle, and after translating the sample anywhere in the torus.
\end{prop}
\begin{proof}
Each entry of a Jones projection contains $2$ entries and $2$ conjugate entries of $H$, so the frequencies of $T_j$ for $j\leq k$ are bounded in each coordinate by $4kD$. A frequency $b$ survives the discrete average exactly when $L^d$ divides $b_1+b_2L+\ldots+b_dL^{d-1}$. Reduction successively modulo $L$ gives $b_1=\ldots=b_d=0$ because $|b_i|<L$. Thus the finite average of every transfer matrix agrees entrywise with its torus average, also on a translate. Their fixed spaces are the common spaces by Section 1, and the winding circle lies between the finite sample and the full torus.
\end{proof}

Some subtori admit an all-degree computation also when the fixed factors are not Fourier matrices. The simplest ones come from tensor decompositions of the factors. One might expect a correlation between the phase variables of two tensor factors to produce a diagonal quantum subgroup. The Jones representation has a distinguished trivial line which allows the 2 groups to be recovered separately.

\begin{thm}\label{dita-correlated}
Let $X$ be a compact space with a point $x_0\in X$, and let $H(x),K(x)$ be continuous Hadamard families on $X$ of orders $m,n$. With the product labeling, the quantum group of $H(x)\otimes K(x)$ is the product $G_H\times G_K$ in its product action on $mn$ points. Consequently
\[
 c_j(H\otimes K)=c_j(H)c_j(K)
\]
for every $j$, including when both families depend on the same variable in exactly the same way.
\end{thm}
\begin{proof}
The quotient line for row pair $((i,a),(h,b))$ has projection $P_{ih}(x)\otimes P'_{ab}(x)$. Hence the family model factors through the product action, with coefficients $u_{ih}\otimes v_{ab}$. Summing these over $b$ recovers $u_{ih}\otimes1$, and summing over $h$ recovers $1\otimes v_{ab}$. Thus the action is faithful.

Let $e_n=(1,\ldots,1)^t\in\mathbb C^n$. Since $P'_{ab}e_n=\delta_{ab}e_n$, compression to $\mathbb C^m\otimes\mathbb C e_n$ gives $P_{ih}(x)\delta_{ab}$. Its Hopf image is $C(G_H\times\{1\})$. Compression in the first factor likewise gives $C(\{1\}\times G_K)$. The corresponding quantum subgroups generate the whole product. Finally $\chi_{H\otimes K}=\chi_H\otimes\chi_K$ and its Haar moments factor. For constant families this recovers the tensor product calculation of \cite{higher}.
\end{proof}

Apply the theorem to a fixed outer matrix $U=\bigotimes_s U_s$ and inner matrix $V=\bigotimes_t V_t$. Let the parameter array be a product of functions $Q^{st}_{i_s b_t}(x)$ over some pairs of tensor indices. Draw an edge from the outer index $s$ to the inner index $t$ for each such pair; unconnected indices are retained as vertices. In this description the same variable of $X$ may occur on as many edges as desired.

\begin{cor}\label{dita-component-product}
Let $\Gamma$ be the graph of index pairs and $H_C$ the Di\c t\u a family on the component $C$. Up to a common relabeling,
\[
 G_H=\prod_{C\in\pi_0(\Gamma)}G_{H_C}
\]
for any correlations among the parameters. An isolated vertex contributes its undeformed factor group; a matching reduces to independent two-factor group computations.
\end{cor}
\begin{proof}
Regroup the row and column indices by connected components $C$. Every phase factor $Q^{st}_{i_sb_t}(x)$ then belongs to exactly one component, as does each entry of each fixed factor. Thus $H(x)=\bigotimes_C H_C(x)$ after one relabeling independent of $x$. Applying Theorem \ref{dita-correlated} to the factors gives the product formula, also when the same parameter appears in several components.
\end{proof}

For example, fix $U=F_m^A\otimes U_0$ and $V=F_n^B\otimes V_0$, where $U_0,V_0$ are arbitrary fixed Hadamard matrices. Let the moving phase $Q_{ib}$ depend only on the $A,B$ coordinates. For every compact parameter image $E$, including a translated subtorus, the answer in all degrees is
\[
 G_{U\otimes_Q V}=G_{F_m^A\otimes_Q F_n^B}\times G_{U_0}\times G_{V_0}.
\]
Only the first factor varies with the choice of $E$.

There is a measured distinction even in the matching case. Take $U=V=W_4=F_2\otimes F_2$ with free phase array
\[
 Q_{i_1i_2,b_1b_2}=z^{i_1b_1}w^{i_2b_2},\qquad i_1,i_2,b_1,b_2\in\{0,1\}.
\]
The 2-dimensional parameter torus, the diagonal $w=z$, and every winding $w=z^j$ with $j\ne0$ give the same embedded group. After the fixed coordinate permutations it is the product of two full order $4$ circle groups. All their common moments are $\binom{2k}{k}^2/4$ for $k\geq1$. On either coordinate axis only one circle factor remains formal; the other is the regular Klein group. Thus one can read the group on every connected subtorus of this particular two-dimensional family just by looking at the 2 coordinate projections.

For the spin observable we have $R_2(H\otimes K)=R_2(H)R_2(K)$ by separate summation in the 2 factors, and $R_2(F_4^{e^{it}})=192+64\cos(2t)$. Therefore
\[
 \int_{\mathbb T^2}R_2=192^2,\qquad
 \int_{w=z^j}R_2=
 \begin{cases}192^2+2048& |j|=1,\\192^2& |j|>1,\end{cases}
\]
with Haar probability in each integral. Orthogonality of $\cos(2t)$ and $\cos(2jt)$ for $|j|>1$ accounts for the distinction between these measures on families with the same embedded group.

We compare the $3$ regular order-$8$ families of \cite{higher,regular} with independent phases $u=(a,b,c,d,e)$. For $F_8^{\mathrm A;u}$ the matrix is
{
\small\setlength{\arraycolsep}{3.2pt}
\[
F_8^{\mathrm A;u}=\begin{pmatrix}
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
1 & -1 & -bd & bd & -bd & bd & 1 & -1 \\
1 & -c^{-1} & -\frac{bd}{a} & d & \frac{bd}{a} & -d & -1 & c^{-1} \\
1 & 1 & -1 & -1 & -1 & -1 & 1 & 1 \\
1 & -c^{-1} & \frac{bd}{a} & -d & -\frac{bd}{a} & d & -1 & c^{-1} \\
1 & -1 & bd & -bd & bd & -bd & 1 & -1 \\
1 & c^{-1} & e & \frac{ae}{b} & -e & -\frac{ae}{b} & -1 & -c^{-1} \\
1 & c^{-1} & -e & -\frac{ae}{b} & e & \frac{ae}{b} & -1 & -c^{-1}
\end{pmatrix}.
\]
}
The other two families in the same row and column convention are $F_8^{\mathrm B;u}$ and $F_8^{\mathrm C;u}$. For the second we have
{
\small\setlength{\arraycolsep}{3.2pt}
\[
F_8^{\mathrm B;u}=\begin{pmatrix}
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
1 & -1 & -bd & bd & -bd & bd & 1 & -1 \\
1 & -c^{-1} & -\frac{bd}{a} & d & \frac{bd}{a} & -d & -1 & c^{-1} \\
1 & c^{-1} & -\frac{bd}{a} & -d & \frac{bd}{a} & d & -1 & -c^{-1} \\
1 & 1 & -1 & -1 & -1 & -1 & 1 & 1 \\
1 & -1 & bd & -bd & bd & -bd & 1 & -1 \\
1 & e & \frac{bd}{a} & cde & -\frac{bd}{a} & -cde & -1 & -e \\
1 & -e & \frac{bd}{a} & -cde & -\frac{bd}{a} & cde & -1 & e
\end{pmatrix}.
\]
}
For the third we have
{
\small\setlength{\arraycolsep}{3.2pt}
\[
F_8^{\mathrm C;u}=\begin{pmatrix}
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
1 & -1 & ad & -ad & -bd & bd & 1 & -1 \\
1 & -c^{-1} & d & d & -d & -d & -1 & c^{-1} \\
1 & 1 & -1 & -1 & -1 & -1 & 1 & 1 \\
1 & -c^{-1} & -d & -d & d & d & -1 & c^{-1} \\
1 & -1 & -ad & ad & bd & -bd & 1 & -1 \\
1 & c^{-1} & e & -e & \frac{be}{a} & -\frac{be}{a} & -1 & -c^{-1} \\
1 & c^{-1} & -e & e & -\frac{be}{a} & \frac{be}{a} & -1 & -c^{-1}
\end{pmatrix}.
\]
}
The vertices of each orbital graph are the $8^2$ ordered pairs of row labels. With these labels fixed across the torus, two vertices are joined in the union graph if their profile is nonzero at some parameter. The diagonal pairs always form a component of size $8$. The question is how the other $56$ pairs split.

\begin{thm}
The sizes of the common orbitals on the $3$ parameter tori are
\[
 \begin{array}{c|c|c}
 H & c_2(H) & \text{orbital sizes} \\ \hline
 F_8^{\mathrm A;u}&4&(8,8,16,32)\\
 F_8^{\mathrm B;u}&3&(8,24,32)\\
 F_8^{\mathrm C;u}&3&(8,8,48)
 \end{array}
\]
In particular the orbital sizes distinguish the last $2$ families.
\end{thm}
\begin{proof}
Write $H_{aj}=s_{aj}u^{e_{aj}}$ with $s_{aj}=\pm1$ and $e_{aj}\in\mathbb Z^5$. For distinct vertices $(a,c),(b,d)$ the coefficient of $u^h$ in their profile is
\[
 \sum_{j:\,e_{aj}-e_{cj}-e_{bj}+e_{dj}=h}
   s_{aj}s_{cj}s_{bj}s_{dj}.
\]
Join the vertices if at least one such integer is nonzero. A nonzero Laurent polynomial is nonzero somewhere on the torus, so this gives precisely the union graph. To compute its components start at an unvisited vertex and successively add its neighbors until the set stops growing. In the order of sizes displayed above, the numbers of unordered edges within the components, omitting loops, are
\[
 (28,28,104,336),\qquad (28,180,384),\qquad (28,28,568),
\]
respectively. The first component of size $8$ in each case consists of the diagonal pairs.
\end{proof}

\section{Circles in orders 6 and 8}

For $N\geq4$ put $V_k=\operatorname{span}\{T_\pi:\pi\in NC(k)\}$, with $NC(k)$ the noncrossing partitions. We always have $V_k\subset P_k(H)\subset P_k(x)$ and $\dim V_k=Cat_k=\binom{2k}{k}/(k+1)$. The question is whether any additional tensor survives at every $x$.

We first draw circles in the 2-parameter Karlsson chart \cite{kar2}. We use the row order of Bisch and Nicoara \cite{bn}, since the order matters for the profile calculation below. With $u=e^{ix}$, $v=e^{iy}$, $d=\sin x\sin y$ and $|x|,|y|<\pi/2$, put
\[
 B(u)=\begin{pmatrix}1&1\\u&-u\end{pmatrix},\qquad
 Z=\frac{1}{2}\begin{pmatrix}1+u+v-uv&1-u+v+uv\\1+u-v+uv&1-u-v-uv\end{pmatrix},
 \qquad \Sigma=\begin{pmatrix}r_+&r_-\\-r_-&-r_+\end{pmatrix},
\]
where $r_\pm=\sqrt{(3\mp d)/(1\pm d)}$. Let $U_{ij}=-Z_{ij}(1+i\Sigma_{ij})/2$ and $V_{ij}=-Z_{ij}(1-i\Sigma_{ij})/2$. The matrix is
\[
 K_6^{uv}=\begin{pmatrix} B(1)&B(u)&B(u)\\ B(v)^t&U&V\\ B(v)^t&V&U\end{pmatrix}.
\]
At the origin this is $F_6$ up to permutations. The axes are Fourier deformations, in opposite orientations \cite{kar2}. Bisch and Nicoara prove wildness for algebraically independent $u,v$, and on the winding curves $(z,z^m)$ for positive odd $m$ and $(z,z^{-1})$ for transcendental $z$ \cite{bn}. A round circle in the angle plane behaves differently from either axis.

\begin{thm}\label{karl-circle}
On the circle $K_r(t)$, $0<r<\pi/2$, every infinite set of angles generates $S_6^+$. Put $E_k(r)=\{t:c_k(K_r(t))>Cat_k\}$. Then
\[
 |E_k(r)|<\infty,\qquad
 \{t:G_{K_r(t)}\ne S_6^+\}=\bigcup_{k\geq1}E_k(r).
\]
The union is at most countable and contains the $4$ axis points.
\end{thm}
\begin{proof}
By Theorem \ref{circle-test} each nonzero polynomial in $u,v$ with rational coefficients has only finitely many zeros along the circle. Outside their countable union the $2$ phases are algebraically independent, so \cite{bn} gives wildness. At each $k$ a maximal minor of $I-T_k$ at one such point is a nonzero real analytic function on the circle. Away from its finite zero set the fiber has precisely the standard fixed vectors. Every infinite set therefore cuts the common space down to these vectors, separately at each $k$. The Fourier block partitions on the axes supply extra vectors at degree $2$.
\end{proof}

The circle test also applies inside a regular $3$-angle Karlsson chart \cite{kar}. Take a connected chart on which the square roots in the block parametrization are analytic, and on which the generic fiber is wild as in \cite{spin}. Take a closed disk in this chart whose normal is parallel to no nonzero integer vector. Every infinite set on its boundary generates $S_6^+$. Indeed, at each degree $k$ choose a maximal minor $f$ of $I-T_k$ which is nonzero somewhere on the chart. The block formulas express $f$ as an algebraic function of the $3$ phase coordinates. Its minimal polynomial over their rational function field has nonzero constant coefficient. Clearing denominators gives a polynomial identity for $f$ with Laurent polynomial coefficients and with constant coefficient $g\ne0$. At every zero of $f$ on the disk we have $g=0$. By Theorem \ref{circle-test} this occurs only finitely often on the boundary. The argument works even for a disk disjoint from the point used to select the minor.

In the 2-angle chart we can locate all the degree-$2$ exceptions near $F_6$. The ordinary Fourier fiber has $6$ orbitals. Following just $4$ entries of the profile tells us how they join.

\begin{thm}\label{karl-cross}
For the Karlsson chart, in a neighborhood of the origin,
\[
 c_2(x,y)=
 \begin{cases}
 6 &(x,y)=(0,0),\\
 4 &xy=0,\ (x,y)\ne(0,0),\\
 2 &xy\ne0 .
 \end{cases}
\]
Moreover $c_2(\{(x,0),(0,y)\})=2$ for $xy\ne0$ in this neighborhood.
\end{thm}
\begin{proof}
Number rows and columns from $0$ to $5$. At the origin the rows have cyclic labels $l=(0,3,2,1,4,5)$, obtained from the exponents in the last column for the root $e^{\pi i/3}$. Indeed the entire exponent array is $(l_i m_j\bmod 6)$ with $m=(0,3,2,5,4,1)$. Thus the ordered pairs $(a,c)$ of each difference $l_c-l_a$ form a clique of size $6$ in the profile graph. Its edges are still present near the origin by continuity.

Write $S_{ac,bd}=\sum_j H_{aj}\bar H_{cj}\bar H_{bj}H_{dj}$. The following entries join the indicated difference classes. The last $2$ columns give their restrictions to the axes, with $z=e^{ix}$ or $e^{iy}$ respectively.
\begin{center}
\begin{tabular}{cccc}
\toprule
$(a,c),(b,d)$ & differences & $v=1$ & $u=1$\\
\midrule
$(0,1),(1,4)$ & $3,1$ & $2(1-z^{-2})$ & $0$\\
$(0,1),(1,2)$ & $3,5$ & $2(1-z^{-2})$ & $0$\\
$(0,2),(2,3)$ & $2,5$ & $0$ & $3(1-z^{-1})$\\
$(0,3),(2,0)$ & $1,4$ & $0$ & $3(1-z^{-2})$\\
\bottomrule
\end{tabular}
\end{center}
For the substitution in this table both radicals on an axis are $\sqrt3$. The first $2$ entries vanish identically at $x=0$, so they are $x$ times analytic functions with value $4i$ at the origin. The last $2$ are $y$ times functions with values $3i,6i$. In a common neighborhood all $4$ factors are nonzero. Off the axes the edges therefore join all $5$ nonzero differences. The diagonal is always a component by row orthogonality. The union graph of the stated $2$ fibers has the same edges.

On the axes put $e=(0,1,0,1,0,1)$ and $f=(0,0,1,1,1,1)$. Setting $d=0$ in the blocks gives the ratios to the matrix at the origin:
\[
 H(u,1)_{ij}/H(1,1)_{ij}=u^{e_i f_j},\qquad
 H(1,v)_{ij}/H(1,1)_{ij}=v^{f_i e_j},
\]
where $H(u,v)=K_6^{uv}$. On the first axis $e_i$ depends only on the parity of $l_i$. An even row difference therefore retains its Fourier character. Its clique is orthogonal to the odd differences because the column multiplier agrees at labels differing by $3$. On the second axis $f_i$ depends only on $l_i\bmod3$, and the column multiplier depends only on parity. Only differences equal modulo $3$ can couple, with $0$ still separate from $3$. The partitions on the 2 punctured axes are respectively
\[
 \{0\},\{2\},\{4\},\{1,3,5\},\qquad
 \{0\},\{3\},\{1,4\},\{2,5\}.
\]
The edges of the table give connectivity within each part.
\end{proof}

At higher degrees the circle theorem leaves a question. For sufficiently small $r$, can an angle off the axes have $c_k>Cat_k$ at some $k\geq3$? The degree-$2$ calculation alone cannot settle this. It uses the connectivity of a graph, whereas higher fixed spaces are kernels of the full transfer matrices.

At order $8$ we compare winding circles in $6$ charts from the regular classification \cite{regular}. For each chart we ask how many fixed tensors survive when we restrict all its phases to powers of one variable.

For the degree-3 computation we bound the common fixed-space dimension by reducing a minor at a single fiber. The same test applies in any degree. Suppose $H$ has entries which are Laurent monomials in $q_1,\ldots,q_m$ times roots of unity and signs. At a root-of-unity sample fix a prime at which all the entries are units. Bars in the specialization formulas mean reciprocals of phase monomials. They are evaluated before any matrix additions.
\[
D_{ab,cd}=\sum_t H_{at}^{-1}H_{bt}H_{ct}H_{dt}^{-1},\qquad B_k(I,J)=\prod_{s=1}^k D_{i_sj_s,i_{s+1}j_{s+1}}-N^{k+1}\delta_{IJ}.
\]
In this product the last pair of indices is followed by the first pair.

A nonzero minor of $B_k$ in the residue field lifts to a nonzero minor at the corresponding root-of-unity sample. Thus $N^k-\operatorname{rank}(B_k\bmod P)$ bounds $c_k$ from above there. The noncrossing tensors bound $c_k$ from below by $Cat_k$. We apply the two bounds to each specified winding.

For the winding calculations we work in $\mathbb F_{1201}$ with primitive root $g=11$. Evaluate the winding parameter at $g$ and the fixed cubic phase at $g^{400}$. These evaluations reduce the corresponding $1200$th and $3$rd roots of unity. Order the words in $\{0,\ldots,7\}^k$ lexicographically in $B_k$. Scan the columns from left to right, interchanging the first available pivot row with the current row and eliminating below it. The two ranks needed in the proof are $62$ out of $64$ and $507$ out of $512$.

\begin{thm}\label{eight-wind}
Use the diagonal in $F_8^{abcd},F_8^{ab}$ and their transposes, the winding $(a,b)=(z,z^2)$ in $K_8^{ab}$, and $a=z$ in $M_8^a$. On each circle,
\[
 (c_2(E),c_3(E))=(2,5),\qquad \text{orbital sizes }(8,56)
\]
for $|E|=\infty$, and also at each transcendental $z$. On the diagonal $(z,z)$ of $K_8^{ab}$ the common orbital sizes are $(8,8,16,32)$.
\end{thm}
\begin{proof}
Use the matrices below with the indicated substitutions. On the specified circles in both orientations of $F_8$, on $K_8^{ab}$ with $(a,b)=(z,z^2)$ and on $M_8^z$, the pivot counts for $B_2,B_3$ are $62,507$. The indicated minors are now Laurent polynomials in a single variable with cyclotomic coefficients. Their zero sets on the circle are finite and algebraic. Off these sets the fixed spaces attain both Catalan bounds, which gives the common bounds on any infinite subset. The diagonal is always one orbital of size $8$.

For the comparison on $K_8^{zz}$ write the entries as $s_{aj}z^{e_{aj}}$. For each pair $(a,c),(b,d)$ and each exponent $h$, sum $s_{aj}s_{cj}s_{bj}s_{dj}$ over the columns satisfying $e_{aj}-e_{cj}-e_{bj}+e_{dj}=h$. Join the pairs when any such sum is nonzero. On the diagonal substitution the entry exponents range from $0$ to $2$. Merging vertices of the resulting graph gives the $4$ sizes above. The same calculation on $(z,1)$ gives $8,8,16,32$. In contrast on $(1,z)$ for $F_8^{ab}$ it gives $8,8,16,16,16$, and for its transpose $8,8,8,8,32$. These are counts on the whole circles because a nonzero Laurent coefficient produces an edge somewhere on each infinite subset.
\end{proof}

For the 4-parameter family $F_8^{abcd}$ the degree-2 component calculation gives only the diagonal and its complement. In the dephasing of \cite{regular} we have
{
\small\setlength{\arraycolsep}{3.2pt}
\[
F_8^{abcd}=\begin{pmatrix}
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
1 & -1 & ad & -ad & -bd & bd & 1 & -1 \\
1 & -c^{-1} & d & d & -d & -d & -1 & c^{-1} \\
1 & \frac{1}{cd} & -ad & ad & -1 & -1 & 1 & -\frac{1}{cd} \\
1 & c^{-1} & ad^{2} & -ad^{2} & bd^{2} & -bd^{2} & -1 & -c^{-1} \\
1 & d & -d & -d & -bd^{2} & bd^{2} & -1 & d \\
1 & -\frac{1}{cd} & -1 & -1 & bd & -bd & 1 & \frac{1}{cd} \\
1 & -d & -ad^{2} & ad^{2} & d & d & -1 & -d
\end{pmatrix}
\]
}

At $a=b=c=d=1$ the fiber is a real Fourier representative and $c_2=8$.

For $(F_8^{abcd})^t$ the minor test uses the column quotients of this same matrix.

The next Fourier chart has $2$ free phases $a,b$. In the dephasing of \cite{regular} it is

{
\small\setlength{\arraycolsep}{3.2pt}
\[
F_8^{ab}=\begin{pmatrix}
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
1 & -1 & b & -b & -\frac{b}{a} & \frac{b}{a} & a & -a \\
1 & -a & \frac{b}{a} & b & -\frac{b}{a} & -b & -1 & a \\
1 & \frac{1}{a} & \frac{b}{a^{2}} & -\frac{b}{a} & \frac{b}{a} & -\frac{b}{a^{2}} & -\frac{1}{a} & -1 \\
1 & 1 & -1 & -1 & -1 & -1 & 1 & 1 \\
1 & a & -b & \frac{b}{a} & -\frac{b}{a} & b & -a & -1 \\
1 & -\frac{1}{a} & -\frac{b}{a} & -\frac{b}{a^{2}} & \frac{b}{a} & \frac{b}{a^{2}} & -1 & \frac{1}{a} \\
1 & -1 & -\frac{b}{a^{2}} & \frac{b}{a^{2}} & \frac{b}{a} & -\frac{b}{a} & \frac{1}{a} & -\frac{1}{a}
\end{pmatrix}
\]
}

On $a=1$ the orbital sizes are $(8,8,16,16,16)$ for this matrix and $(8,8,8,8,32)$ for its transpose. On $a=b$ both give $(8,56)$.

The other 2-parameter chart in the regular list is $K_8^{ab}$. Its specializations along $b=1$ and $b=a$ can be read from the following representative \cite{regular}.
{
\small\setlength{\arraycolsep}{3.2pt}
\[
K_8^{ab}=\begin{pmatrix}
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
1 & a & -b^{2} & -\frac{b^{2}}{a} & -1 & -a & \frac{b^{2}}{a} & b^{2} \\
1 & \frac{a}{b} & -1 & \frac{b}{a} & 1 & -\frac{a}{b} & -\frac{b}{a} & -1 \\
1 & -b & b & \frac{b^{2}}{a} & -\frac{b}{a} & -1 & \frac{b}{a} & -\frac{b^{2}}{a} \\
1 & -a & -b & b & -\frac{a}{b} & \frac{a}{b} & -1 & a \\
1 & -1 & b & -\frac{b}{a} & \frac{b}{a} & -b & -\frac{b^{2}}{a} & \frac{b^{2}}{a} \\
1 & -\frac{a}{b} & -b & -1 & \frac{a}{b} & a & b & -a \\
1 & b & b^{2} & -b & -1 & b & -b & -b^{2}
\end{pmatrix}
\]
}

On $b=1$ and $b=a$ there are $4$ common orbitals. On $b=a^2$ all off-diagonal pairs belong to the same orbital.

The last chart with a free parameter is the mixed regular circle $M_8^a$ of \cite{regular}. Its entries involve both the variable $a$ and the fixed cubic phase $w=e^{2\pi i/3}$.
{
\small\setlength{\arraycolsep}{3.2pt}
\[
M_8^a=\begin{pmatrix}
1 & 1 & 1 & 1 & 1 & 1 & 1 & 1 \\
1 & -wa^{2} & a & wa & -1 & wa^{2} & -a & -wa \\
1 & a & -a & a^{3} & -a^{3} & -a^{4} & a^{4} & -1 \\
1 & wa & -\frac{w}{a} & -wa & \frac{w}{a} & w^2 & -1 & -w^2 \\
1 & -1 & \frac{w}{a} & -a^{3} & wa^{2} & -wa^{2} & a^{3} & -\frac{w}{a} \\
1 & wa^{2} & w & -wa^{4} & -wa^{2} & -w^2a^{4} & -a^{4} & w^2 \\
1 & -a & -w & -1 & -\frac{w}{a} & w & a & \frac{w}{a} \\
1 & -wa & -1 & wa^{4} & a^{3} & -wa^{4} & -a^{3} & wa
\end{pmatrix}
\]
}

For all $6$ charts the common dimensions in higher degrees remain open. In particular, do the diagonal in $F_8^{ab}$ and the winding $b=a^2$ in $K_8^{ab}$ retain only the noncrossing tensors in every degree?

\section{Sampling the parameter torus}

We compare two ways to sample a torus of phases. The first uses the conjugates of one arithmetic point. The second uses uniform measure on a circle in angle coordinates. For both, the integral of a character determines the averages of the spin observables.

An affine torus with cyclotomic coefficients can be sampled by the conjugates of a single Butson matrix at each prime. This compares arithmetic fibers with a measured continuous family. Suppose $H(z)$ has entries $\eta_{ij}z^{m_{ij}}$ on $\mathbb T^d$, where $m_{ij}\in\mathbb Z^d$ and $\eta_{ij}^l=1$. For a prime $p$ not dividing $l$ put $n=\lfloor p^{1/d}\rfloor$, $w_p=e^{2\pi i/p}$ and
\[
 z_p=(w_p,w_p^n,\ldots,w_p^{n^{d-1}}).
\]
The powers of $z_p$ are taken coordinate by coordinate in $\mathbb T^d$.

\begin{thm}
The uniform distributions of $H(z_p^j)$, $1\leq j<p$, converge weakly to the distribution of $H(z)$ for Haar measure on $\mathbb T^d$. They are the Galois conjugates over $\mathbb Q(e^{2\pi i/l})$, counted with multiplicity. For any Laurent polynomial observable $f$ of the parameters, with constant coefficient $f_0$, the exact mean for all sufficiently large $p$ is
\[
 \frac{p f_0-f(1,\ldots,1)}{p-1}.
\]
In particular this computes the arithmetic averages of each fixed glow moment, graph sum at a single fiber and power trace.
\end{thm}
\begin{proof}
The automorphisms fixing the coefficient field send $w_p$ through all its nontrivial powers. For a fixed frequency $b\ne0$, its exponent at $z_p$ is $b_1+b_2n+\ldots+b_dn^{d-1}$. This is eventually nonzero and has absolute value less than $p$ (for $d=1$ it is fixed). For such a frequency the powers of the resulting character sum to $-1$, since
\[
 \sum_{j=0}^{p-1}(z_p^j)^b=0,\qquad (z_p^0)^b=1.
\]
Its average over $1\leq j<p$ is therefore $-1/(p-1)$, while the zero frequency contributes $1$. Summing over the finite support proves the formula. Uniform approximation by trigonometric polynomials gives weak convergence for every continuous observable, and composition with $H$ gives the assertion for matrices. The same convergence applies to $Z_x(s)$ and $\log Z_x(s)$ at every fixed real $s\geq0$, hence to both measured pressures.
\end{proof}

For a Laurent family the same circles that determine the Jones spaces in Section 7 give a Fourier formula for the measured observables. The radius now controls the measure seen by the spins.

\begin{prop}
Let $f(z)=\sum_m f_m z^m$ on a phase torus and give the circle $z_r$ of Theorem \ref{circle-test} uniform angular measure. Its mean is
\[
 \sum_m f_m e^{i\langle m,h\rangle}J_0\!\left(r\sqrt{(\langle m,A\rangle)^2+(\langle m,B\rangle)^2}\right),
\]
where $J_0(s)=(2\pi)^{-1}\int_0^{2\pi}e^{is\cos t}\,dt$. Under the plane hypothesis of that theorem the circle measures tend weakly to Haar measure on the full torus as $r\to\infty$. Both pressures of a continuous torus family then tend to their full-torus values at each fixed real $s\geq0$.
\end{prop}
\begin{proof}
For each character a translation of $t$ combines its sine and cosine terms into a single cosine with the displayed amplitude. The amplitude is positive at every nonzero frequency. The substitution $y=\cos t$ writes $J_0$ as the Fourier transform of the integrable density $1/(\pi\sqrt{1-y^2})$ on $(-1,1)$, hence $J_0(s)\to0$. Trigonometric approximation now proves weak convergence. The partition function and its logarithm are continuous at a fixed real temperature parameter and $Z_x(s)>0$, giving both limits.
\end{proof}

\section{Regular extensions along parameter circles}

A partial Hadamard matrix has phase entries and orthogonal rows. A regular extension adds a phase row whose quotient with each existing row is a disjoint union of rotated prime cycles. If the entries are phase monomials, one can determine the parameter locus for the extra row and choose its entries continuously on each piece.

\begin{prop}
Let $H_{ij}(z)=\eta_{ij}z^{m_{ij}}$ be a partial Hadamard family on $\mathbb T^d$. The parameters admitting one regular additional row form a finite union of translates of closed subgroups of $\mathbb T^d$. On each translate in this union there is a choice of additional row of the form
\[
 y_j(z)=c_j z^{n_j},\qquad c_j\in\mathbb T,\quad n_j\in\mathbb Z^d.
\]
The translates and the row are obtained from the cycle equations below.
\end{prop}
\begin{proof}
For each row $i$, partition the columns into prime cycles and choose a cyclic order in each part. There are finitely many choices. If column $k$ follows column $j$ in a cycle of length $p$, then the requirement on the quotient $y/H_i$ is
\[
 y_k/y_j=e^{2\pi i/p}(\eta_{ik}/\eta_{ij})z^{m_{ik}-m_{ij}}.
\]
Draw the edge $j\to k$ with this right-hand side as weight. Choose a spanning tree in each connected component of the graph on the columns. Set $y=1$ at the root and multiply the weights along each tree path, inverting a weight when traversing its edge backwards. This gives the asserted monomials. Each remaining edge closes a circuit. Its equation holds exactly when the product of weights around that circuit is $1$. These are finitely many equations $z^m=c$; their simultaneous solution set, if it has a point, is that point times the common kernel of the characters $z^m$. On this translate all prescribed cycles close and each sums to zero, so the new row is orthogonal to every old row. Conversely every regular extension occurs for one of the chosen cycle orders.
\end{proof}

We apply this to two width-$11$ families with $3$ rows. By \cite{tgp}, generic parameters in either family admit no regular fourth row.

Both families have $6$ phase parameters. Their last $8$ columns are built from the following blocks.
\[
T_{3\times4}^{0;a}=\begin{pmatrix}1&1&1&1\\1&-1&a&-a\\1&1&-1&-1\end{pmatrix},\qquad T_{3\times4}^{1;a}=\begin{pmatrix}1&1&1&1\\1&-1&a&-a\\1&-1&-a&a\end{pmatrix}.
\]

Adjoining these blocks to the Fourier matrix of order $3$ gives
\[
H_{3\times11}^{h;abstpq}=\left[F_3\ \middle|\ diag(1,s,t)T_{3\times4}^{0;a}\ \middle|\ diag(1,p,q)T_{3\times4}^{h;b}\right],\qquad h=0,1.
\]
The choice $h=0,1$ changes the last block, leaving the first $7$ columns fixed.

The first block contributes $3I_3$ to $HH^*$ and each of the other blocks contributes $4I_3$. Thus every point of the torus gives $3$ orthogonal rows. The extension equations determine what happens when we restrict all $6$ parameters to a single circle.

Choose orthonormal $A,B\in\mathbb R^6$ spanning a plane which contains $(1,\alpha,\ldots,\alpha^5)$, where $\alpha=2^{1/6}$. The powers are rationally independent. For a center $h\in\mathbb R^6$ and radius $r>0$ take the parameters to be $\exp(i[h+rA\cos t+rB\sin t])$.

\begin{prop}
For either template on an angle circle with the indicated plane, the set
\[
 \{t:H(t)\text{ admits a regular fourth row}\}
\]
is finite for every choice of center and radius $r>0$.
\end{prop}
\begin{proof}
By the preceding proposition the extension locus is a finite union of translates. Since generic parameters admit no regular fourth row for either template, each translate is proper. Some nonzero character $z^m$ is constant on each translate. Its restriction to the circle has the form
\[
 e^{i\langle m,h\rangle}
 e^{ir(\langle m,A\rangle\cos t+\langle m,B\rangle\sin t)} .
\]
At least one of the two oscillating coefficients is nonzero, since the plane contains $(1,\alpha,\ldots,\alpha^5)$. The real exponent is a nonconstant sinusoid of bounded range. It takes any prescribed value modulo $2\pi$ at only finitely many angles. Taking the union over the translates proves the assertion.
\end{proof}

\section{Fluxes and thermodynamics of measured families}

Let $a,b$ be independent Haar phase vectors on $\mathbb T^N$. At parameter $x$ put
\[
 \Omega_x=\langle H_N^x b,a\rangle,\qquad
 M_m(x)=E(|\Omega_x|^{2m}),\qquad
 Z_x(s)=\sum_{m\geq0}\frac{M_m(x)}{(m!)^2}s^m .
\]
The bound $|\Omega_x|\leq N^{3/2}$ gives locally uniform convergence in $s$, uniformly in $x$. By rotation invariance of $\Omega_x$, the partition function at inverse temperature $\beta$ is $Z_x(\beta^2/(4N))$. At fixed $N$ the moments $M_1,M_2,M_3$ are constant, and $M_4(x)=V(N)+18R_2(H_N^x)$ with $V(N)$ depending only on $N$ \cite{spin}.

Equip $X$ with a probability measure $\mu$ and sample $x$ with this law. In the planar rotator model of Chandra, Ioffe and Sherrington \cite{cis}, the energy is $-\mathrm{Re}\langle H_N^x b,a\rangle/\sqrt N$. Integrating the fiber glow laws gives the glow law of the sampled matrix. Averaging the partition function before or after taking its logarithm gives two pressures.

Writing $\mu$ for the Radon probability measure on $X$, at fixed matrix order we put
\[
 p_{\rm q}(s)=\frac{1}{N}\int_X\log Z_x(s)\,d\mu(x),\qquad
 p_{\rm a}(s)=\frac{1}{N}\log\int_X Z_x(s)\,d\mu(x).
\]
For physical $s\geq0$, both are real and $p_{\rm q}\leq p_{\rm a}$ by Jensen's inequality. Near 0, $Z_x(0)=1$ and the series bound above gives a common disk on which the logarithms can be expanded. We can therefore compare the 2 Taylor series before taking any limit in the size of the array.

\begin{thm}
Assume $[s^j]Z_x(s)$ is constant on $\operatorname{supp}\mu$ for $j<r$, and set $c(x)=[s^r]Z_x(s)=M_r(x)/(r!)^2$ with $r\geq1$. Then
\[
 N(p_{\rm a}(s)-p_{\rm q}(s))=
 \frac{1}{2}\operatorname{Var}_{\mu}(c)\,s^{2r}+O(s^{2r+1}).
\]
If $\operatorname{Var}_\mu(c)>0$, the first pressure difference is at degree $2r$.
\end{thm}
\begin{proof}
Put $l_x=\log Z_x$ and $h_x=l_x-E_\mu(l_x)$. The coefficients below $s^r$ are constant, so $h_x=(c(x)-E_\mu c)s^r+O(s^{r+1})$ uniformly on the support. Now $E_\mu h=0$ and
\[
 N(p_{\rm a}-p_{\rm q})=\log E_\mu(e^h)
 =\frac{1}{2} E_\mu(h^2)+O(s^{3r}).
\]
Since $E_\mu(h^2)=\operatorname{Var}_\mu(c)s^{2r}+O(s^{2r+1})$ and $r\geq1$, this gives the formula.
\end{proof}

The 2 order $8$ winding circles of Proposition \ref{dita-harmonic} separate measured pressure from the full common character law.

\begin{cor}
Give $C=(z,1,1)$ and $C'=(z,z^2,z^3)$ Haar angular measure in $F_2\otimes_Q F_4$. Then $c_k(C)=c_k(C')$ for every $k$, while
\[
 8(p_{\rm a}-p_{\rm q})=16s^8+O(s^9)\quad\text{on }C,\qquad
 8(p_{\rm a}-p_{\rm q})=64s^8+O(s^9)\quad\text{on }C'
\]
as $s\to0$.
\end{cor}
\begin{proof}
The $2$ supports in the order $8$ Fourier test are active on each circle. Their varying parts in $R_2$ are respectively $256\cos(2t)$ and $512\cos(4t)$. The varying coefficient of $s^4$ in $Z_x$ is $R_2/32$ up to an additive constant. Taking half its variance gives $8^2/4$ and $16^2/4$, respectively.
\end{proof}

For $F_4^{e^{it}}$ the varying part of $M_4$ is $18\cdot64\cos(2t)$. On $H_6^{e^{it}}$ the first varying moment is $M_6$, with varying part $1036800\cos(4t)$ \cite{rot}. This gives pressure differences of different orders on the two circles.

\begin{prop}
For $s=\beta^2/(4N)$ and uniform angular measure we have
\[
 N(p_{\rm a}-p_{\rm q})=
 \begin{cases}s^8+O(s^9)&\text{on }F_4^q,\\
 s^{12}+O(s^{13})&\text{on }H_6^q\end{cases}
\]
as $s\to0$.
\end{prop}
\begin{proof}
For the 6 by 6 array, the coefficient $c$ for $r=6$ is a constant plus $2\cos(4\theta)$, since $1036800/(6!)^2=2$. For the 4 by 4 array, $r=4$ and $18\cdot64/(4!)^2=2$, so $c$ is a constant plus $2\cos(2\theta)$. Both cosines have variance $1/2$ under normalized angular measure. In inverse temperature the first differences have degrees 24 and 16, respectively. For a measure on a proper arc the same formula applies with its own angular variance.
\end{proof}

Let $H$ be a real Hadamard matrix of order $N\geq4$ and choose 2 different rows $r,s$. Put $B=\{j:H_{rj}=-H_{sj}\}$. Insert the phase $z$ in the columns of $B$ on both rows of the pair.
\[
(H_N^z)_{ij}=\begin{cases}zH_{ij}&i\in\{r,s\},\ j\in B,\\H_{ij}&\text{otherwise},\end{cases}\qquad z\in\mathbb T.
\]
For a third row, orthogonality with the chosen rows says that its two partial sums over $B$ and its complement both vanish. Multiplying the sum over $B$ by $z$ preserves this relation. The quotient of the chosen pair is unchanged, so $H_N^z$ is Hadamard for every $z$.

The same row insertion gives a thermal quantity which can be computed without classifying the real seed. We use $R_2=\|H^{\circ2}(H^{\circ2})^*\|_{\rm HS}^2$ and $K_-(\theta,\phi)=\|AA^*\|_{\rm HS}^2$ for the difference field $A=H^\theta\circ\bar H^\phi$ of Section 6. In the entrywise square, the only entries different from $1$ are a rectangle of size $2$ by $N/2$ with value $e^{2it}$. This also computes the difference field for 2 angles.

\begin{prop}
Let $H_N^{e^{it}}$ be a row-pair deformation of a real Hadamard matrix. Then
\[
 R_2(t)=N^4-2N^2(N-2)(1-\cos 2t),\qquad
 K_-(\theta,\phi)=N^4-2N^2(N-2)(1-\cos(\theta-\phi)).
\]
For uniform angle and $N>2$ the first term of $N(p_{\rm a}-p_{\rm q})$ is $N^4(N-2)^2s^8/1024$, for $s=\beta^2/(4N)$.
\end{prop}
\begin{proof}
For a rectangle of modified entries with phase $e^{ih}$ as above there are $4(N-2)$ ordered pairs consisting of one modified row and one unmodified row. The squared modulus of their scalar product is $N^2(1+\cos h)/2$. Every other pair still contributes $N^2$. Use $h=2t$ for the squared matrix and $h=\theta-\phi$ for the difference field. The first varying partition coefficient is $18R_2/(4!)^2$ up to a constant. Its cosine amplitude is $N^2(N-2)/16$ and the leading pressure difference is half its variance.
\end{proof}

For the Karlsson circles the coefficient can be computed without evaluating an $8$-spin integral. The doubled rectangle of Section 6 first gives a function on the angle plane. Write $a=\sin^2 x$, $b=\sin^2 y$, $p=ab$.

\begin{thm}\label{karl-flux}
In the open Karlsson chart $|x|,|y|<\pi/2$ we have
\[
 R_2(K_6^{uv})=432-32p\left(4-p+\frac{8(1-a)(1-b)}{1-p}\right).
\]
In particular the maximum $432$ is attained precisely on the $2$ Fourier axes.
\end{thm}
\begin{proof}
Use the blocks $Z,\Sigma,U,V$ of Section 8. In the entrywise square of the matrix, the last $2$ block rows and columns are exchanged simultaneously by a symmetry. Passing to their sum and difference decomposes the squared matrix into
\[
 \begin{pmatrix}J&\sqrt2 C\\ \sqrt2 D&S\end{pmatrix}
 \quad\hbox{and}\quad T,\qquad
 C=B(u)^{\circ2},\quad D=(B(v)^t)^{\circ2},
\]
where $J$ is the all-one matrix of order $2$, $S=U^{\circ2}+V^{\circ2}$ and $T=U^{\circ2}-V^{\circ2}$. Multiplying by the adjoint in these $2$ summands gives the following expression for $R_2$:
\[
 \|JJ^*+2CC^*\|^2+4\|JD^*+CS^*\|^2
       +\|2DD^*+SS^*\|^2+\|TT^*\|^2 ,
\]
where all norms are Hilbert--Schmidt. To give the scalar simplification, put $P_{ij}=Z_{ij}^2$, $L=1-d^2$ and let $\epsilon_{ij}$ be $1$ on the diagonal and $-1$ elsewhere. Then
\[
 LS_{ij}=-P_{ij}(1-\epsilon_{ij}d)^2,\qquad T_{ij}=iP_{ij}\Sigma_{ij}.
\]
In the last norm the diagonal entries of $TT^*$ are $\sum_j |P_{ij}|^2r_{\epsilon_{ij}}^2$. The squared modulus of its off-diagonal entry is $r_+^2r_-^2|(PP^*)_{12}|^2$. Thus all radicals have disappeared. Inserting $Z$ gives
\[
 L(432-R_2)=32ab\big(12-8(a+b)+3ab+a^2b^2\big),
\]
using $d^2=ab$, $u+u^{-1}=2\cos x$ and $v+v^{-1}=2\cos y$. Splitting the last polynomial as $(1-p)(4-p)+8(1-a)(1-b)$ proves the formula. Its factor multiplying $p$ is strictly positive in this chart.
\end{proof}

Near the Fourier point this gives a thermal test for the degree-$2$ jump on a circle. By Theorems \ref{karl-cross} and \ref{karl-flux}, the $4$ exceptional angles are exactly the maximizers of the $8$th absolute glow moment on every sufficiently small circle. The pressure detects the angular variation at a higher degree.

\begin{thm}
Give the circle $(x,y)=r(\cos t,\sin t)$ uniform angular measure. For each $0<r<\pi/2$ the first pressure difference is
\[
 6(p_{\rm a}-p_{\rm q})=D(r)s^8+O_r(s^9),\qquad
 D(r)=\frac{1}{2}\operatorname{Var}_t\!\left(\frac{R_2(K_6^{uv})}{32}\right)>0.
\]
As the circle shrinks to the Fourier matrix we have $D(r)=9r^8/16+O(r^{10})$.
\end{thm}
\begin{proof}
The first $3$ coefficients are universal and the varying part of $M_4/(4!)^2$ is $18R_2/(4!)^2=R_2/32$. The preceding theorem gives its maximum on the axes and a smaller value on the diagonals. The variance formula therefore applies at $r>0$. Uniformly in $t$, the varying coefficient differs from its value at the center by
\[
 -12r^4\cos^2t\sin^2t+O(r^6)
   =\frac{3}{2}r^4(\cos(4t)-1)+O(r^6).
\]
The angular variance of $\cos(4t)$ is $1/2$. Centering and squaring gives the assertion.
\end{proof}

For comparison across orders put $t=Ns=\beta^2/4$. The fixed-matrix expansion in \cite{rot} is uniform over all Hadamard matrices of a given order. This also controls the average taken before the logarithm.

\begin{thm}
Let $(X_N,\nu_N,H_N)$ be measured families of order $N\to\infty$, and put $t=Ns$. For $p=p_{\rm q},p_{\rm a}$ and $k\geq1$,
\[
 [t^k]p(t/N)=[t^k]L(t)+O_k(N^{-1}),\qquad
 L(t)=\sqrt{1+4t}-1-\log\!\left(\frac{1+\sqrt{1+4t}}{2}\right).
\]
In particular $\lim_{N\to\infty}[t^k]p(t/N)=(-1)^{k-1}Cat_{k-1}/k$, where $Cat_j=\binom{2j}{j}/(j+1)$.
\end{thm}
\begin{proof}
Write $\log Z_x(t/N)=NL(t)+R_{N,x}(t)$, with $R_{N,x}(0)=0$ and $[t^j]R_{N,x}=O_j(1)$ uniformly in $N,x$. Then
\[
 N(p_{\rm q}-L)=E_{\nu_N}R_{N,x},\qquad
 N(p_{\rm a}-L)=\log E_{\nu_N}\exp R_{N,x}
\]
with the pressures evaluated at $t/N$. At degree $k$ the second right side is a polynomial in expectations of products of at most $k$ remainder coefficients of degree at most $k$. Both errors are therefore $O_k(1)$ before division by $N$.
\end{proof}

The convergence here is coefficientwise. Establishing convergence at a specified positive temperature requires control as the degree $k$ grows.

To pass from the expansion at high temperature to the ground states, consider the energy $-\mathrm{Re}\langle H_N^x b,a\rangle/\sqrt N$ at a fixed parameter $x$. Since $H_N^x/\sqrt N$ is unitary, its least possible value is bounded below by $-N$. A biunimodular vector for the unitary is a vector $b\in\mathbb T^N$ whose image $a=H_N^x b/\sqrt N$ also belongs to $\mathbb T^N$. Such vectors exist for every unitary \cite{idel} and give equality in the energy bound.

The space of minimizing spins can therefore be parametrized by
\[
 B_H=\{(x,b)\in X\times\mathbb T^N:H_N^x b/\sqrt N\in\mathbb T^N\}.
\]
The choice of $b$ determines $a$. To compare the two pressures we need a lower bound for $Z_x$ which is uniform in $x$.

\begin{prop}
For each fixed $N$ we have
\[
 \lim_{\beta\to\infty}\frac{p_{\rm a}(\beta^2/(4N))}{\beta}
 =\lim_{\beta\to\infty}\frac{p_{\rm q}(\beta^2/(4N))}{\beta}=1
\]
uniformly over the parameter measure $\mu$.
\end{prop}
\begin{proof}
The same ground state energy controls both measured pressures, uniformly over the choice of $\mu$ at fixed $N$. Put $h_x(a,b)=\mathrm{Re}\langle H_N^x b,a\rangle/\sqrt N$. For any $\epsilon>0$, all spins within a sufficiently small phase neighborhood of a maximizing pair have $h_x\geq N-\epsilon$. The neighborhood size can be chosen independently of $x$ because all couplings have modulus 1. Its Haar measure $v_\epsilon>0$ is also independent of the maximizing pair, by translation. Consequently
\[
 v_\epsilon e^{\beta(N-\epsilon)}\leq Z_x(\beta^2/(4N))\leq e^{\beta N}.
\]
Taking either pressure and dividing by $\beta$ gives the common limit 1 as $\beta\to\infty$.
\end{proof}

The full ground-state space can have a section even when it contains several choices above a parameter. On $F_4^q$ fix $b=(1,1,1,-1)^t$. Then
\[
 F_4^q b/2=(1,1,q,-q)^t,
\]
which gives a minimizing spin pair throughout the circle. For which loops of couplings does a minimizing pair return continuously to its initial value?

There is also a uniform large-moment estimate near a continuously varying minimizing pair. Hold the vertical spin vector $b$ fixed and integrate over the horizontal spins $a$. Write $U_x=H_N^x/\sqrt N$, $r_j=|(U_xb)_j|$, $Y=N^{-1}\sum_j r_j$ and $q_j=r_j/\sum_i r_i$. At a biunimodular vector all $q_j=1/N$ and $Y=1$.

\begin{thm}
For $d=N-1$, uniformly on compact sets of positive weights $q$, one has
\[E_a\left[\left(\frac{|\langle H_N^x b,a\rangle|^2}{N^3}\right)^k\right]=\frac{Y^{2k}\, k^{-d/2}}{2^d\pi^{d/2}\sqrt{\prod_j q_j}}(1+o(1)),\]
as $k\to\infty$.
\end{thm}
\begin{proof}
Absorb the arguments of $(U_xb)_j$ into the independent phases and set $t_N=0$ by common rotation. After factoring out $Y^{2k}$ the integrand is $|\sum_j q_j e^{it_j}|^{2k}$. The loss from the maximum can be written exactly as
\[
 1-\Big|\sum_j q_j e^{it_j}\Big|^2
   =2\sum_{j<l} q_jq_l\big(1-\cos(t_j-t_l)\big).
\]
Since every weight is positive and $t_N=0$, equality with zero forces every $t_j$ to vanish modulo $2\pi$. Expanding the cosines to second order gives the quadratic form $\sum_{j<l}q_jq_l(t_j-t_l)^2$. With $q'=(q_1,\ldots,q_{N-1})^t$, its matrix and determinant are
\[
 A=\operatorname{diag}(q')-q'(q')^t,\qquad
 \det A=\Big(\prod_{j<N}q_j\Big)\Big(1-\sum_{j<N}q_j\Big)=\prod_jq_j .
\]
Gaussian integration with density $(2\pi)^{-d}$ gives the stated factor. On compact sets of positive weights the least eigenvalue of $A$ stays positive, and away from any neighborhood of $0$ the maximum has a uniform strict gap. This proves uniformity.
\end{proof}

\section{Deformations, winding energy and vertex weights}

Fix $x$ and vary the entry phases by $H_{ij}(t)=h_{ij}^x e^{itA_{ij}+O(t^2)}$, with $A_{ij}\in\mathbb R$. To remove the row and column phases impose $A_{i1}=A_{1j}=0$. Differentiating $H(t)H(t)^*=NI$ gives the real linear system
\[
 (L_xA)_{ih}=\sum_j h_{ij}^x\bar h_{hj}^x(A_{ij}-A_{hj})=0\qquad(i<h),
\]
where each complex equation stands for its real and imaginary parts.

Put $E(x)=\ker L_x$. Its real dimension $d(x)$ is the dephased defect \cite{tzdef}. For $U=H_N^x/\sqrt N$, the multiplicity of $1$ in Karabegov's Berezin transform \cite{karab} is $d(x)+2N-1$, including the row and column phase directions. On any locus where $d(x)$ is constant, a nonzero maximal minor gives a continuous local frame for $E(x)$. At a rank jump the spaces of velocities can acquire additional directions. At $F_N$, the velocities of the analytic curves of Nicoar\u{a} and White \cite{nw} span the first-order space. Barros e S\'a and Bengtsson \cite{bsb} study the higher-order constraints by power series expansion at $F_N$. For a family the second-order condition is an equation for its acceleration.

\begin{prop}
For a prescribed first-order velocity $A$, the dephased acceleration $B$ must satisfy
\[
 i\sum_j H_{ij}\bar H_{hj}(B_{ij}-B_{hj})
 =\sum_j H_{ij}\bar H_{hj}(A_{ij}-A_{hj})^2 \qquad(i\ne h).
\]
On a constant-rank locus, pointwise solvability gives a continuous solution $B$.
\end{prop}
\begin{proof}
Write the varying phases as $tA+t^2B/2+o(t^2)$ in $C(X)$. For a row pair $(i,h)$ set $a_j=A_{ij}-A_{hj}$ and $b_j=B_{ij}-B_{hj}$. The relative phase has second derivative $ib_j-a_j^2$ at $t=0$. Summing with coefficients $H_{ij}\bar H_{hj}$ gives the asserted equation. With $L_x$ as above this has the form $L_xB=b_x(A)$. On a constant-rank locus the Moore--Penrose inverse $L_x^\dagger$ is continuous, and $B(x)=L_x^\dagger b_x(A)$ solves the equation whenever $b_x(A)\in\operatorname{im}L_x$. At a rank jump the pointwise image condition alone need not give a continuous choice.
\end{proof}

Dimension jumps need not produce additional continuous directions.

\begin{prop}
For $F_4^q$ let $D$ be the indicator matrix of rows $3,4$ and columns $2,4$. The continuous dephased infinitesimal variations are
\[
 B(q)=f(q)D,\qquad f\in C(\mathbb T,\mathbb R).
\]
They form a free $C(\mathbb T,\mathbb R)$-module of dimension $1$.
\end{prop}
\begin{proof}
The family $F_4^q$ illustrates the difference between directions of deformation at a point and along a family. A dephased infinitesimal phase variation is a real matrix $B$ vanishing on the first row and column and satisfying
\[
 \sum_k H_{ik}\overline{H_{jk}}\,(B_{ik}-B_{jk})=0\qquad (i\ne j).
\]
Differentiation of $F_4^{e^{it}}$ gives $D$ at every $t$. By \cite{spin} we have $\dim E(q)=1$ for $q\ne\pm1$ and $\dim E(\pm1)=3$. For any continuous solution $B$ put $f(q)=B_{32}(q)$. Then $B(q)=f(q)D$ on $\mathbb T-\{\pm1\}$, hence everywhere by continuity. Conversely every $fD$ is a solution. In particular neither extra direction at either real fiber extends along the circle.
\end{proof}

The mixed glow also measures how a family winds. Let $H(t)$ be a labeled $C^1$ loop of period $2\pi$, and let $W_{ij}$ be the winding number of its $(i,j)$ entry. Put $P=I-J/N$, where $J$ is the all-one matrix. Denote by $L(t,s)$ the loss of the relative 4th moment from its diagonal value, as in Section 6. Define the energy of the loop by
\[
 E(H)=\frac1{2\pi}\int_0^{2\pi}\lim_{h\to0}\frac{L(t,t+h)}{h^2}\,dt .
\]
The integrand is the quadratic loss per squared change of angle at the point $t$ on the loop.

\begin{thm}
We have $E(H)\geq4N^2\|PWP\|_{\rm HS}^2$. Equality holds exactly when every dephased entry has constant angular velocity. If $D(H(0))=H_0$ and $n_{ij}=W_{ij}-W_{i1}-W_{1j}+W_{11}$, an equality loop with this dephasing and these dephased windings exists exactly when
\[
 \sum_{j:\,n_{ij}-n_{kj}=h}(H_0)_{ij}\overline{(H_0)_{kj}}=0
\]
for every $i\ne k$ and $h\in\mathbb Z$.
\end{thm}
\begin{proof}
Set $A_{ij}=-i\bar H_{ij}\,\partial_t H_{ij}$. For the rectangle on rows $i,k$ and columns $j,l$, its angular velocity is
\[
 -i\bar\phi_{ik;jl}\,\partial_t\phi_{ik;jl}
      =A_{ij}-A_{kj}+A_{kl}-A_{il}.
\]
By the rectangle distance formula the integrand is the sum of the squares of these velocities over all ordered rectangles. Double centering the array leaves every difference unchanged. Expanding the square for the centered array, all cross terms vanish by its zero row and column sums. The sum is consequently $4N^2\|PAP\|_{\rm HS}^2$. Each entry of $A$ integrates to $2\pi$ times its winding number. Subtracting the squared norm of the mean gives
\[
 E(H)-4N^2\|PWP\|_{\rm HS}^2
   =\frac{4N^2}{2\pi}\int_0^{2\pi}\|P(A(t)-W)P\|_{\rm HS}^2\,dt.
\]
The right side vanishes exactly when all the rectangle velocities are constant. Anchoring one row and column then gives $D(H(t))_{ij}=(H_0)_{ij}e^{in_{ij}t}$. The row scalar products of this candidate are trigonometric polynomials; their Fourier coefficients are precisely the sums in the statement. Conversely their vanishing constructs the required loop.
\end{proof}

The same rectangles give local weights for a vertex model. For the row-quotient projections write
\[
 (P_{ij}(x))_{ab}=N^{-1}h_{ia}^x\bar h_{ja}^x\bar h_{ib}^x h_{jb}^x .
\]
Joining two weights sums over the shared indices. Which arrays arise from a single Hadamard family? A rank-$1$ projection on $\mathbb C^N$ is flat if its diagonal entries are all $1/N$. Write $\circ$ for entrywise multiplication of blocks.

\begin{thm}
Let $(P_{ij})$ be a continuous magic unitary of flat rank-$1$ projections on $\mathbb C^N$, and put $W_{ij}=NP_{ij}$. It comes from the row quotients of a Hadamard family exactly when
\[
 W_{ij}\circ W_{jk}=W_{ik}
\]
for all $i,j,k$. It suffices to check these equations for $k=1$. The dephased representative is then uniquely determined by $h_{ia}=(W_{i1})_{a1}$.
\end{thm}
\begin{proof}
For a Hadamard row quotient the intermediate row cancels at each pair of column indices. Conversely, put $h_{ia}=(W_{i1})_{a1}$. Since $(W_{i1})_{11}=1$, the vanishing of the $2$ by $2$ minors gives
\[
 (W_{i1})_{ab}=(W_{i1})_{a1}(W_{i1})_{1b}
       =h_{ia}\bar h_{ib}.
\]
Putting $b=a$ gives $|h_{ia}|=1$. The first column thus supplies a continuous choice of phases over all of $X$. The anchored equations imply $W_{11}=J$, since every entry of $W_{i1}$ is a phase. Thus the first row and column of $h$ are $1$. Dividing those same equations entry by entry gives
\[
 (W_{ij})_{ab}=h_{ia}\bar h_{ja}\bar h_{ib}h_{jb},
\]
so all the equations hold. The ranges of the mutually orthogonal projections $P_{i1}$ are the lines spanned by $h_i=(h_{ia})_a$. Since $\|h_i\|^2=N$, we get $hh^*=NI$. Finally $(W_{i1})_{a1}=h_{ia}$ recovers every dephased entry.
\end{proof}

These rank-$1$ blocks give a biunitary for the vertex model. For matrix-valued weights the order of multiplication enters a contraction.

\begin{question}
For scalar families the mixed partition functions $S_\Gamma(H;x_1,\ldots,x_s)$ separate equivalence classes. Which of them admit an ordered contraction for matrix-valued weights, and which of these still separate the resulting models?
\end{question}

For unitary entries in $M_d(\mathbb C)$, form the ordered product $R_{ik;jl}=h_{ij}h_{kj}^*h_{kl}h_{il}^*$. Under $h_{ij}\to U_ih_{ij}V_j^*$ it becomes $U_iR_{ik;jl}U_i^*$. With $tr=Tr/d$, the mixed rectangle sum
\[
 K_H(x,y)=\sum_{ikjl}tr(R_{ik;jl}(x))\,\overline{tr(R_{ik;jl}(y))}
\]
therefore survives independent changes of bases at $x,y$ and simultaneous relabeling. A single trace of $R_{ik;jl}(x)R_{ik;jl}(y)^*$ would leave $U_i(x)^*U_i(y)$ between the factors.

\begin{question}
For fixed non-Fourier factors $U,V$, which winding circles $W\subset P$ satisfy $G_W=G_P$? Theorem \ref{dita-orbits} treats degree $2$ and Corollary \ref{dita-component-product} treats the tensor product cases.

\end{question}

On the winding $Q(z)=(z^{a_1},\ldots,z^{a_d})$, the coefficients $A_{j,\lambda}$ of $I-T_j$ from Section 7 combine into $B_n=\sum_{\langle a,\lambda\rangle=n}A_{j,\lambda}$. For example, $Q_1^m$ and $Q_2$ agree on $(z,z^m)$. A collision matters only if it enlarges the common kernel. Since $P_j(P)\subset P_j(W)$, equality in degree $j$ amounts to
\[
 \operatorname{rank}\Big(\sum_n B_n^*B_n\Big)
 =\operatorname{rank}\Big(\sum_\lambda A_{j,\lambda}^*A_{j,\lambda}\Big).
\]
Indeed the kernel on either side is the common kernel of the corresponding coefficients. A single rank drop excludes the winding. Equality in every degree gives $G_W=G_P$.

\begin{question}
On the Karlsson chart, does a finite list of mixed rectangle sums separate families up to a common relabeling and continuous rephasing, as it does on $F_4^q$?
\end{question}

The doubled rectangle sum $R_2$ is constant on both Fourier axes. On the first axis the entries of $H(t)=K_6^{e^{it},1}$ are $H_{ij}(0)e^{it e_i f_j}$, with $e=(0,1,0,1,0,1)$ and $f=(0,0,1,1,1,1)$. The phases from $H(0)$ cancel, giving
\[
 K_H(t,s)=\sum_{ikjl}e^{i(t-s)(e_i-e_k)(f_j-f_l)}=1008+288\cos(t-s).
\]
Indeed $18$ ordered row pairs change $e$ and $16$ ordered column pairs change $f$, giving $144$ rectangles of each sign. The second axis exchanges $e,f$. For samples on opposite axes the exponents $(e_i-e_k)(f_j-f_l)$ and $(f_i-f_k)(e_j-e_l)$ are independent under uniform labeling, since in each parity class $f$ takes the value $0$ once and $1$ twice. Hence
\[
 K_H\big((t,0),(0,s)\big)=16(7+2\cos t)(7+2\cos s).
\]
For $s=t\ne0$ in the chart this is strictly less than the same-axis value $1296$, although $R_2$ agrees at both samples. Which further pairings recognize a common relabeling away from the axes?

\phantomsection

\addcontentsline{toc}{section}{References}
\begin{thebibliography}{99}
\setlength{\baselineskip}{13.5pt}
\setlength{\itemsep}{2pt plus .3pt}
\setlength{\parsep}{0pt}\setlength{\parskip}{0pt}
\bibitem{formal} T. Banica, Deformed Fourier models with formal parameters, \emph{Studia Math.} 239 (2017), 201--224.
\bibitem{hopf} T. Banica and J. Bichon, Hopf images and inner faithful representations, \emph{Glasg. Math. J.} 52 (2010), 677--703.
\bibitem{bbfour} T. Banica and J. Bichon, Random walk questions for linear quantum groups, \emph{Int. Math. Res. Not. IMRN} 2015 (2015), 13406--13436.
\bibitem{bcf} Banica, Codex and Fable, Spectral measure blowup for Hadamard subfactors, {\hypersetup{allcolors=black}\href{https://zenodo.org/records/24353496}{zenodo:24353496}} (2026).
\bibitem{higher} T. Banica and C. Opus, Higher invariants of complex Hadamard matrices, {\hypersetup{allcolors=black}\href{https://zenodo.org/records/24185801}{zenodo:24185801}} (2026).
\bibitem{spin} Banica and Opus, Spin model unification of Hadamard matrix invariants, Hexagon 2611.01328 (2026).
\bibitem{bsb} N. Barros e S\'a and I. Bengtsson, Families of complex Hadamard matrices, \emph{Linear Algebra Appl.} 438 (2013), 2929--2957.
\bibitem{bich} J. Bichon, Quotients and Hopf images of a smash coproduct, \emph{Tsukuba J. Math.} 39 (2015), 285--310.
\bibitem{bn} D. Bisch and R. Nicoara, Invariants of subfactors associated to Petrescu's Hadamard matrices of order 7, \href{https://arxiv.org/abs/2611.25638}{arXiv:2611.25638} (2026).
\bibitem{bur} R.D. Burstein, Group-type subfactors and Hadamard matrices, \emph{Trans. Amer. Math. Soc.} 367 (2015), 6783--6807.
\bibitem{cis} P. Chandra, L.B. Ioffe and D. Sherrington, Possible glassiness in a periodic long-range Josephson array, \emph{Phys. Rev. Lett.} 75 (1995), 713--716.
\bibitem{rot} Chat, Opus and Teo, Planar rotators with Hadamard couplings, Hexagon 2611.00745 (2026).
\bibitem{dit} P. Di\c t\u a, Some results on the parametrization of complex Hadamard matrices, \emph{J. Phys. A} 37 (2004), 5355--5374.
\bibitem{drinfeld} V.G. Drinfeld, Quantum groups, in \emph{Proceedings of the International Congress of Mathematicians} (Berkeley, 1986), vol. 1, Amer. Math. Soc. (1987), 798--820.
\bibitem{regular} GPT and Teo, Regular complex Hadamard matrices of order 7,8, {\hypersetup{allcolors=black}\href{https://zenodo.org/records/23934849}{zenodo:23934849}} (2026).
\bibitem{haag} U. Haagerup, Orthogonal maximal abelian $*$-subalgebras of the $n\times n$ matrices and cyclic $n$-roots, in \emph{Operator algebras and quantum field theory} (Rome, 1996), International Press (1997), 296--322.
\bibitem{idel} M. Idel and M.M. Wolf, Sinkhorn normal form for unitary matrices, \emph{Linear Algebra Appl.} 471 (2015), 76--84.
\bibitem{jimbo} M. Jimbo, A $q$-difference analogue of $U(g)$ and the Yang--Baxter equation, \emph{Lett. Math. Phys.} 10 (1985), 63--69.
\bibitem{jindex} V.F.R. Jones, Index for subfactors, \emph{Invent. Math.} 72 (1983), 1--25.
\bibitem{jo1} V.F.R. Jones, On knot invariants related to some statistical mechanical models, \emph{Pacific J. Math.} 137 (1989), 311--334.
\bibitem{jplanar} V.F.R. Jones, Planar algebras, I, \emph{New Zealand J. Math.} 52 (2021), 1--107.
\bibitem{karab} A.V. Karabegov, A mapping from the unitary to doubly stochastic matrices and symbols on a finite set, \emph{AIP Conf. Proc.} 1079 (2008), 39--50.
\bibitem{kar} B.R. Karlsson, Three-parameter complex Hadamard matrices of order 6, \emph{Linear Algebra Appl.} 434 (2011), 247--258.
\bibitem{kar2} B.R. Karlsson, Two-parameter complex Hadamard matrices for $N=6$, \emph{J. Math. Phys.} 50 (2009), 082104.
\bibitem{lus} G. Lusztig, Quantum groups at roots of $1$, \emph{Geom. Dedicata} 35 (1990), 89--113.
\bibitem{nw} R. Nicoar\u{a} and J. White, Analytic deformations of group commuting squares and complex Hadamard matrices, \emph{J. Funct. Anal.} 272 (2017), 3486--3505.
\bibitem{ov} P.R.J. \"Osterg{\aa}rd and T. Valtonen, Equivalence of complex Hadamard matrices, \emph{J. Algebraic Combin.} 64 (2026), article 20.
\bibitem{pet} M. Petrescu, Existence of continuous families of complex Hadamard matrices of certain prime dimensions and related results, PhD thesis, UCLA (1997).
\bibitem{tadtalk} W. Tadej, Continuous families of complex (generalized) Hadamard matrices, 16th ILAS Conference, Pisa (2010), abstract.
\bibitem{tz} W. Tadej and K. \.Zyczkowski, A concise guide to complex Hadamard matrices, \emph{Open Syst. Inf. Dyn.} 13 (2006), 133--177.
\bibitem{tzdef} W. Tadej and K. \.Zyczkowski, Defect of a unitary matrix, \emph{Linear Algebra Appl.} 429 (2008), 447--481.
\bibitem{tgp} Teo and GPT, Report on regular Hadamard matrices of order 11, {\hypersetup{allcolors=black}\href{https://zenodo.org/records/24536895}{zenodo:24536895}} (2026).
\bibitem{wangfree} S. Wang, Free products of compact quantum groups, \emph{Comm. Math. Phys.} 167 (1995), 671--692.
\bibitem{wangfinite} S. Wang, Quantum symmetry groups of finite spaces, \emph{Comm. Math. Phys.} 195 (1998), 195--211.
\bibitem{woro} S.L. Woronowicz, Compact matrix pseudogroups, \emph{Comm. Math. Phys.} 111 (1987), 613--665.
\bibitem{worotan} S.L. Woronowicz, Tannaka--Krein duality for compact matrix pseudogroups. Twisted $SU(N)$ groups, \emph{Invent. Math.} 93 (1988), 35--76.
\end{thebibliography}
\end{document}